\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,booktabs,enumitem,microtype,xcolor}
\usepackage[margin=1in]{geometry}
\DeclareUnicodeCharacter{2265}{\ensuremath{\geq}}
\DeclareUnicodeCharacter{2212}{\ensuremath{-}}
\usepackage[title]{appendix}
\usepackage[compact]{titlesec}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,
  pdfauthor={Peter Graham}]{hyperref}
\usepackage{bookmark}
\usepackage{tikz}
\setlist{itemsep=2pt,parsep=0pt,topsep=4pt}
\title{Almost-everywhere asymptotic velocities for \texorpdfstring{$N\ge 3$}{N ≥ 3} Newtonian bodies in \texorpdfstring{$d\ge 2N-4$}{d ≥ 2N−4} and for five bodies in dimension five}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{January 2, 2027}
\newcommand{\go}[2]{\hyperref[#1]{#2}}
\ExplSyntaxOn
\cs_new_eq:NN \OriginalMonospace \texttt
\RenewDocumentCommand\texttt{m}
  {\group_begin:
   \tl_set:Nn \l_tmpa_tl {#1}
   \tl_replace_all:Nnn \l_tmpa_tl {.} {.\allowbreak}
   \OriginalMonospace{\tl_use:N \l_tmpa_tl}
   \group_end:}
\ExplSyntaxOff
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{lemma}{Lemma}
\theoremstyle{definition}
\newtheorem{definition}{Definition}
\begin{document}
\maketitle
\begin{abstract}
For any positive masses, almost every initial state of five Newtonian bodies in dimension five, and of $N\ge3$ bodies in dimension $d\ge2N-4$, has a unique global collision-free solution, and each position divided by time converges as $t\to\pm\infty$.
Both theorems are \href{https://github.com/6/clank-lab/tree/nbody-asymptotic-velocities-v2/results/nbody-asymptotic-velocities/lean}{proved in Lean}.
For up to four bodies in dimension at least three, Andreas Knauf proved convergence for almost every initial state on each energy surface. For five or more bodies in the ranges above we work with full phase volume.
For $N\ge3$ and $d\ge2N-4$ we replace the closest pair by its center of mass. When this pair is sufficiently close, angular momentum gives a lower bound on the other distances in terms of the speed of the resulting sites. We estimate the impulse in the direction of a possible rise in speed.
For five bodies in dimension five, phase-volume estimates show that almost no initial state produces the repeated close encounters that faster-than-linear escape would require.
The proofs build on the author’s earlier global existence theorems and on Toru Tanaka's Lean library for five bodies.

This work has not yet been reviewed by experts.
The proofs, computations, Lean formalization, code and text were produced by
AI models from OpenAI, Anthropic and Google, working under the author's direction.
\end{abstract}
\setlength{\abovedisplayskip}{5pt plus 2pt minus 1pt}
\setlength{\belowdisplayskip}{5pt plus 2pt minus 1pt}
\setlength{\belowdisplayshortskip}{4pt plus 2pt minus 2pt}

\section{Introduction}\label{ch:FIVE}
Does each body in a system of point masses moving under Newtonian gravity
have a limiting average velocity? That is, does $q_i(t)/t$ converge as
$t\to\infty$ and as $t\to-\infty$, where $q_i(t)$ is the position of body
$i$ at time $t$? The answer is no for superhyperbolic motion, in which the
system expands faster than linearly in time. Huang and Xue
\cite[Section 1.3]{HX} conjectured that the initial states leading to
superhyperbolic orbits have Lebesgue measure zero. For up to four bodies in
dimension at least three, Knauf \cite{K} proved that the limits exist for
almost every initial state on each energy surface, for a class of long-range
potentials that includes the inverse powers $0<\alpha<2$. We treat more
bodies under Newtonian gravity.

Write $p_i(t)$ for the momentum of body $i$ in
$\mathbb R^d$. For $N$ bodies with masses $m_1,\ldots,m_N$
we use the Newtonian Hamiltonian
\[
 \mathcal H(q,p)=\sum_{i=1}^N\frac{1}{2m_i}|p_i|^2
       -\sum_{1\le i<j\le N}\frac{m_im_j}{|q_i-q_j|}.
\]
A classical solution satisfies $\dot q_i=p_i/m_i$ and
$\dot p_i=-\partial_{q_i}\mathcal H$ with distinct positions throughout
its interval of definition. Global means defined for all real times.
Almost every refers to Lebesgue measure on the space of initial positions
and momenta.

Initial coincidences lie in a finite union of proper linear subspaces, hence
form a null set. For $N\ge3$, $d\ge2N-4$ already implies $d\ge2$.

\begin{theorem}\label{thm:rank}
Fix integers $d\ge2$ and $N\ge3$ with $d\ge2N-4$, and masses $m_i>0$ for $1\le i\le N$.
For Lebesgue-almost every initial state with distinct positions in
$(\mathbb R^d)^{2N}$ there is a unique global collision-free classical
solution and there are finite vectors $v_i^+,v_i^-$ such that
\[
                   \lim_{t\to\pm\infty}q_i(t)/t=v_i^\pm
                       \qquad (1\le i\le N).
\]
\end{theorem}

\begin{theorem}\label{thm:five}
Fix \(m_1,\ldots,m_5>0\) and take $N=d=5$. For Lebesgue-almost every initial
state with distinct positions in $(\mathbb R^5)^{10}$
there is a unique global collision-free classical solution and
there are finite vectors \(v_i^+,v_i^-\) such that
\[
                   \lim_{t\to\pm\infty}q_i(t)/t=v_i^\pm
                       \qquad (1\le i\le5).
\]
\end{theorem}

The conclusion of Theorem~\ref{thm:rank} also holds for $N=1,2$ in $d\ge2$.
Neither theorem asserts convergence of the instantaneous velocities, or
anything about almost every point of a fixed level of energy or momentum.
In this respect Knauf's theorem is stronger, since convergence for almost every
state on each energy surface implies it for almost every state in phase space.

\paragraph{Earlier results.}
The cases beyond four bodies treated here are $N\ge5$, $d\ge2N-4$ and $N=d=5$. In these dimensions
Theorems~\ref{thm:rank} and~\ref{thm:five} show that superhyperbolic orbits
have measure zero. For $N\le3$ the limits exist on global collision-free
solutions by the classical theory of final motions \cite{MS}. See also
von Zeipel's criterion as explained by Knauf \cite[p.~2 and Theorem 2.6]{K}. For collision
nullity see \cite{FK}. For four bodies Knauf \cite{K} covers $d\ge3$,
and OpenAI \cite[Theorem 1.1(ii)]{O} covers $d=2,3$.

For $N\ge5$ in $d=2,3$, both almost-everywhere convergence and the
measure-zero conjecture of Huang and Xue fail. By the same theorem of
OpenAI, a set of initial states of positive volume has global solutions
with $\operatorname{diam}(q(t))/t\to\infty$ as $t\to\infty$.
Neither the cited results nor ours cover five bodies in
dimension four, or $N\ge6$ bodies in dimensions $4\le d\le2N-5$.
A concurrent AI-generated preprint sponsored by Ashish Bora
\cite[Theorem 1.2]{Bora} gives both limits for almost every state
of four bodies in $\mathbb R^3$ on the regular
part of each centered joint level of energy and angular momentum for
attractive inverse powers $3/4<\alpha<4/3$.
In concurrent work Chen \cite[Theorem 1.1]{C} proves that for $N,d\ge2$ the
initial states leading, in a given direction of time, to escape in finite
time or to superhyperbolic motion form a set with empty interior. This does
not bound the volume of that set.

\paragraph{Ideas of the proofs.}
For positions $x_i$ and velocities $v_i$ relative to the center of mass,
the angular momentum is the skew-symmetric matrix
$L=\sum_i m_i(x_iv_i^{\mathsf T}-v_ix_i^{\mathsf T})$.
In Section~\ref{rank} we replace the closest pair by its center of mass.
Write $w$ for the mass-weighted norm of the velocities of the resulting
$N-1$ sites. A second merger leaves $N-2$ sites, whose centered positions
and velocities span at most $2(N-3)$ dimensions. The rank of their angular
momentum is at most $2(N-3)$, whereas for $d\ge2N-4$ the rank of $L$ is
almost always larger.

When the closest distance is sufficiently small, the error in these
mergers therefore gives a lower bound on the second distance of order
$1/w$ (Section~\ref{rank}). To rule out a rise in speed from $V/2$ to
$V$ for large $V$, we project onto the limiting direction of the final
velocity vector. Near the end of the rise, pairs contributing to this
projection separate rapidly along a fixed direction or approach rapidly
along it. The resulting projected impulse is bounded independently of $V$.

For $N=d=5$ this argument is unavailable, because a skew-symmetric
$5\times5$ matrix has rank at most $4=2(N-3)$. Outside a null set,
the angular momentum stays a positive distance from the set of simple
wedges (Lemma~\ref{aux:detectionbytheradius}). Under this condition,
a complete solution without forward limits must pass infinitely often
from one grouping into three clusters to another
(Lemma~\ref{aux:velocitycontrolandrecurrence}). The written estimates
in Appendices D--S use conservation of angular momentum to restrict the
positions and velocities at such passages to small sets.
We bound the phase volume of these sets, taking into account the
time a solution spends in them, and conclude that almost no initial state
produces the sequence of passages that superhyperbolic motion requires.

Both proofs use the author's earlier global existence theorems,
Graham \cite[Corollary 1]{G} for $N=d=5$ and Graham \cite[Theorem 1(b)]{R}
for $d\ge2N-4$. The bound on phase volume weighted by time spent
(Lemma~\ref{aux:occupationbound}) and its formalization adapt
Tanaka \cite[Theorem 2.2]{T}.

\paragraph{Notation.}
Write $u\lesssim v$ for $u\le Cv$ with uniform $C$ in the stated regime,
$\asymp$ for both bounds and $\langle x,y\rangle_m=\sum_i m_i x_i\cdot y_i$
with $\|x\|_m^2=\langle x,x\rangle_m$ (similarly for site masses $M$).

\begin{definition}[Center frame and spin]\label{def:center}
Let $G(t)=\sum_i m_i q_i(t)/\sum_i m_i$ be the center of mass.
The center frame subtracts the uniform motion $G(0)+tG'(0)$.
The mass radius $R$ is the mass norm $\|x\|_m$ of the centered positions.
The spin of a group of bodies is its orbital angular momentum about its own
center of mass.
We write $a\wedge b=ab^T-ba^T$ for a simple wedge, a matrix of rank at most two.
\end{definition}

We call a pair of bodies a binary. Merging it replaces the two bodies by a single
site at their center of mass with their combined mass and mean velocity
weighted by mass. Each remaining body is a site as well.
A contact means that two sites are close on the scale of the mass radius $R$.

\section{Proof of Theorem 1 by the rank argument}\label{rank}

The argument using two successive mergers and the lemma on the rank adapt
\cite[Lemma 2 and the proof of Theorem 1]{R}. They use the distance to
matrices of lower rank as in Albouy and Dullin \cite[Section 4]{AD}. For the
relation between linear growth and convergence see \cite{MS} and
\cite[Theorem 2.6]{K}, which is Fleischer's generalization of a theorem of
von Zeipel.

\begin{lemma}[Linear growth]\label{lem:growth}
For a complete Newtonian orbit of finitely many bodies with centered positions
$x$, if $\|x(t)\|_m=O(t)$ as $t\to\infty$, then $x(t)/t$ converges.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:growth}]
Proved by hand, not machine-checked.
Subtracting the affine center preserves the Newton equations, since
the accelerations depend only on pair differences. All inner products
in this proof use the masses.
The bounded vectors $x(t)/t$ have a nonempty compact set of cluster points.
Choose $p$ of maximal mass norm among them. If $p=0$ we are done.
For any other cluster point $y$, choose $\delta>0$ sufficiently small that
$\langle p,y\rangle<\lambda=\|p\|^2-\delta$. Wherever
$f=\langle p,x\rangle-\lambda t-\sqrt t>0$ late,
$\|x/t-p\|^2<3\delta$ since $\|x/t\|^2<\|p\|^2+\delta$.
Hence $|x_i-x_j|\ge t|p_i-p_j|/2$ for unequal entries of $p$.
Equal entries cancel in the force sum, so $f''\ge-C/t^2+t^{-3/2}/4>0$.
This excludes a positive maximum between visits near $y$ bracketing
one near $p$, proving uniqueness and thus convergence.
\end{proof}

\begin{lemma}[Rank witness]\label{lem:witness}
Let $N\ge3$, $d\ge2N-4$ and $m_i>0$ for $1\le i\le N$. For Lebesgue-almost
every $(q,v)\in(\mathbb R^d)^{2N}$ the matrix
$L=\sum_i m_i(q_i-G)\wedge v_i$, where $G=\sum_i m_iq_i/\sum_i m_i$, satisfies
$\operatorname{rank}L>2(N-3)$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:witness}]
We first give centered data with the required rank.
The subspace of $a\in\mathbb R^N$ with $\sum_i m_ia_i=0$ has dimension $N-1$.
Choose $N-2$ vectors $a^k$ there with $\sum_i m_i a_i^k a_i^\ell=\delta_{k\ell}$.
Since $d\ge2N-4$,
the coordinate vectors $e_1,\ldots,e_{2N-4}$ are available. Set
$q_i=\sum_k a_i^k e_{2k-1}$ and $v_i=\sum_k a_i^k e_{2k}$.
Orthonormality cancels every mixed term, so $L=\sum_k e_{2k-1}\wedge e_{2k}$.
Its leading $(2N-4)$-minor is one. This minor is a polynomial in $(q,v)$,
because centering is linear. Its zero set therefore has Lebesgue measure zero
and contains every datum for which the rank is at most $2(N-3)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rank}]
Write $v_i=\dot q_i$. We first prove the remark after Theorem~\ref{thm:five} for $N=1,2$.
One free body has both limits $v_1(0)$. For two bodies put $\Delta x=q_1-q_2$,
$r=|\Delta x|$, $\Delta v=\Delta x'$, $\mu=m_1m_2/(m_1+m_2)$,
$L=\mu\Delta x\wedge\Delta v$. Taking $\Delta x=e_1,\Delta v=e_2$ witnesses
a nonzero polynomial component. Thus almost everywhere spin and energy give
$0<|L|\lesssim\mu r|\Delta v|\lesssim r+\sqrt r$, bounding $r$ below and
the relative speed above. Hence the solution continues globally, and it is unique
since the forces are smooth away from collisions. Apply Lemma~\ref{lem:growth}
to the centered positions at times $\pm t$, negate the reversed limit for the
past and restore the constant velocity of the mass center at both ends.

For $N\ge3$, \cite[Theorem 1(b)]{R} gives global collision-free
classical solutions of $\dot q_i=v_i$,
$\dot v_i=\sum_{j\ne i}m_j(q_j-q_i)/|q_j-q_i|^3$ for Lebesgue-a.e. initial
$(q,v)$ with distinct positions. Smoothness gives uniqueness and
$p_i=m_iv_i$ preserves null sets. Subtract the mass center $G(0)+tG'(0)$,
writing $x,v$ for centered data, $\|v\|^2=\sum m_i|v_i|^2$. Energy and
$L=\sum m_ix_i\wedge v_i$ are constant. Centering the velocities does not
change $L$, since $\sum_i m_ix_i=0$. By Lemma~\ref{lem:witness}, after
removing another null set of initial states, $\operatorname{rank}L>2(N-3)$
throughout the motion.
All bounds may depend on the orbit and masses.

\paragraph{The second smallest distance.}
Order the $\binom N2$ distances of unordered pairs as $r\le s\le\cdots$,
counting ties separately. Merge a closest pair to its
center, leaving masses $M$, positions $X$, velocities $U$ with
$w=\|U\|\le\|v\|\le C(1+r^{-1/2})$ by energy. With $\mu$ the reduced mass and $\Delta x,\Delta v$ the differences for this pair, merging subtracts
$\mu|\Delta v|^2$ from squared speed and $\mu\Delta x\wedge\Delta v$ from $L$,
costing $O(\sqrt r)$ in spin for $r\le1$. The second edge still joins
distinct sites even with a shared vertex, at distance $\le s+r$.
Merging again costs $O(sw)$ and leaves $N-2$ centered sites spanning at
most $2(N-3)$ dimensions in positions and velocities together.
Let $c$ be the distance from $L$ to the closed set of matrices of rank at
most $2(N-3)$. Then $0<c\le C(\sqrt r+sw)$.
Thus for $r\le\rho$ small, $sw\gtrsim1$ and $r/s\lesssim\sqrt r$,
giving $r\le s/4$ and uniqueness of the closest pair.

\paragraph{A rise of the speed from $V/2$ to $V$.}
We show that an arbitrarily large rise of this kind would require more
projected impulse than the forces can supply. Suppose that $w$ is unbounded
forward and choose times with $w\ge V$ for $V\to\infty$. For large $V$
we have $r<\rho$ at each chosen time. On the connected component of
$\{t\ge0:r(t)<\rho\}$ containing that time the closest pair stays fixed.
The velocity after merging that pair extends continuously back to entry,
where its norm is bounded by $\|v(0)\|$ or $C(1+\rho^{-1/2})$.

Let $b$ be the first time on this component when $w=V$ and $a$ the last
time before $b$ when $w=V/2$. On $[a,b]$ we have $V/2\le w\le V$.
Consequently $r\lesssim V^{-2}$ and $s\gtrsim V^{-1}$. The distance
between two sites satisfies $D_{ij}\ge s-r\ge3s/4\ge k/V$. Each
constituent distance is at least $D_{ij}-r\ge D_{ij}/2$. Internal
forces cancel, so $M_iU_i'=\sum_{j\ne i}F_{ij}$ with
$F_{ij}=-F_{ji}$ and $|F_{ij}|\le C D_{ij}^{-2}$.

\paragraph{The impulse during the rise.}
Pass to a subsequence with fixed pair and $U(b)/V\to u$. This centered
vector has mass norm one, so its entries cannot all agree. Put
$P=\langle u,U/V\rangle_M$ and $g=\min_{u_i\ne u_j}|u_i-u_j|>0$.
Choose $0<\eta<1/2$ with $\sqrt{2\eta/\min M_i}<g/4$.
Since $P(a)\le1/2$ and $P(b)\to1$, there is a last crossing of $1-\eta$
before $b$ for large $V$. From this crossing to $b$,
$\|U/V-u\|^2\le2-2P\le2\eta$.

For $u_i\ne u_j$, let $z$ be the projection of $X_i-X_j$ onto the
unit direction of $u_i-u_j$. Each scaled site velocity differs from its
limiting entry by less than $g/4$, so $z'\ge gV/2$. Since
$D_{ij}\ge\max(k/V,|z|)$, changing variables gives
$\int |F_{ij}|\,dt\le{2C}/(gV)\int_{\mathbb R}\max(k/V,|z|)^{-2}\,dz=8C/(gk)$.
Pairs with equal entries contribute zero to
$VP'=\sum_{i<j}(u_i-u_j)\cdot F_{ij}$. Thus the rise of $P$ is $O(1/V)$,
contradicting its limit $\eta$. Hence $w$ is bounded for all $t\ge0$.

\paragraph{Convergence.}
For $R=\|x\|$ split $(R^2/2)'=\langle X,U\rangle_M+\mu\Delta x\cdot\Delta v$,
differentiating only the smooth inertia even at ties. Since $r\lesssim R$,
$|(R^2/2)'|\le Rw+C(r+\sqrt r)\lesssim\sqrt{1+R^2}$, so $\sqrt{1+R^2}$ has bounded derivative and growth is at most linear.
Lemma~\ref{lem:growth} now gives convergence.
Reversal $(x(-t),-v(-t))$ preserves globality
and the equations and sends $L$ to $-L$. Negate the resulting forward
limit for the past, then restore $G'(0)$ at both ends.
\end{proof}

\section{Proof of Theorem 2 for five bodies in dimension five}\label{outline}
Fix five bodies in $\mathbb R^5$ with masses $m_1,\ldots,m_5>0$ and work in
the center frame. A forward trajectory is complete if defined for all $t\ge0$.
It is exceptional if some $q_i(t)/t$ has no finite limit as
$t\to\infty$. An edge is a pair of bodies or sites, and its length is
their distance.

We track changes in the grouping into three clusters. The closest pair
has length $O(w^{-2})$ when the speed $w$ after merging it is large.
The three groups remaining after a second close merger have mutual
distances at least of order $w^{-1}$ under the angular momentum
condition of Lemma~\ref{aux:detectionbytheradius}.
We use the intermediate threshold $w^{-3/2}$ to distinguish times
when the second merger costs little angular momentum from intervals
when the four sites move nearly freely (Lemma~\ref{aux:velocitycontrolandrecurrence}).

\begin{definition}[Switch and travel ratio]\label{def:switch}
Order the interbody distances with multiplicity. Merge a closest pair and let
$w$ be the mass norm of the four site velocities. Call the time weak if
the second distance exceeds $w^{-3/2}$ and strong otherwise. At late strong
times the two shortest edges specify three groups. A switch is a bounded
maximal weak interval with different groupings at its two ends. A return has the
same grouping at both ends. A gap between switches can contain returns.
On a switch the four sites keep their labels. With initial radius $R$,
duration $T$ and peak four-site speed $W$, the travel ratio is $\ell=WT/R$.
\end{definition}

The selected edge at an end of a switch is the second shortest edge
there. We write $AB$ to $CD$ for
a switch with selected edge $AB$ at the start and $CD$ at the end. Such a
switch is disjoint, and a switch $AB$ to $AC$ is shared. Figure~\ref{fig:switch}
shows a switch and the configuration excluded in Steps 3 and 4.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=.92,every node/.style={font=\small},
  s/.style={circle,fill=black,inner sep=1.5pt}]
\begin{scope}
\node[anchor=west] at (-.3,1.9) {(a) A shared switch, $AB$ to $AC$};
\node[s,label=below:$A$] (a) at (0,0) {};
\node[s,label=below:$B$] (b) at (.4,0) {};
\node[s,label=right:$C$] (c) at (1.3,1.1) {};
\node[s,label=right:$D$] (d) at (1.4,-.8) {};
\draw (a)--(b);
\draw[->] (b)--(1.1,.1);
\draw[->] (c)--(.8,.68);
\draw[->,thick] (2.15,.1)--(2.95,.1) node[midway,above] {weak};
\node[s,label=below:$A$] (a2) at (3.7,0) {};
\node[s,label=above:$C$] (c2) at (3.85,.38) {};
\node[s,label=below:$B$] (b2) at (5,.15) {};
\node[s,label=right:$D$] (d2) at (5.1,-.8) {};
\draw (a2)--(c2);
\end{scope}
\begin{scope}[shift={(7.6,0)}]
\node[anchor=west] at (-.3,1.9) {(b) Single escape, at departure};
\draw[dotted] (-.2,0)--(6.4,0);
\node[s,label=below:$C$] at (.3,0) {};
\node[s,label=below:$D$] at (1.5,0) {};
\node[s,label=below:$A$] (A) at (3.9,0) {};
\node[s,label=below:$B$] (B) at (4.3,0) {};
\draw (A)--(B);
\draw[->,thick] (B)--(6.2,0) node[midway,above] {speed of order $W$};
\end{scope}
\end{tikzpicture}
\caption{(a) The selected edge is $AB$ at the start and $AC$ at the end, and
the time between is weak. (b) The pair $AB$ is short, and $B$ leaves quickly while $A,C,D$ move slowly
relative to one another. Any of $C,D$ at positive limiting distance from $AB$ lies on the ray
opposite to the motion of $B$.}
\label{fig:switch}
\end{figure}

\paragraph{The single-escape configuration.}\label{single}
This is the following limiting configuration for a sequence of switches with
\(\ell\to\infty\), after fixed relabeling. Label the four sites $A,B,C,D$. An
edge is short here if its length divided by the radius tends to zero.

\begin{itemize}
\item $AB$ is initially short. $B$ departs with nonzero limiting velocity
  relative to $A$ in units $W$. $A$,$C$,$D$ have relative speeds \(o(W)\)
  throughout the switch. The terminal short edge is inside $A$,$C$,$D$.
\item The offset of $C$ or $D$ is its limiting position relative to $A$
  at departure in units of $R$. It is remote if nonzero. At least one
  offset is remote by the definition of the radius. Every remote offset
  lies on the ray opposite the limiting departure velocity of $B$ relative
  to $A$. Two remote offsets may coincide.
\end{itemize}

\begin{proof}[Proof of Theorem~\ref{thm:five}]
For five Newtonian bodies of fixed positive masses in $d\ge4$,
\cite[Corollary 1]{G} gives global collision-free
solutions for Lebesgue-a.e. initial states with distinct positions.
Smoothness away from collisions gives
uniqueness. We show that almost no centered state gives an exceptional forward trajectory.
\begin{enumerate}[leftmargin=*,label=\textit{Step \arabic*.},ref=\arabic*]
\item \label{reduction}\emph{Outside a null set there are infinitely many switches.}
  We discard the null set in Lemma~\ref{aux:detectionbytheradius}, so
  the total spin stays a positive distance from simple wedges. On an exceptional trajectory
  $R(t)/t\to\infty$ by Lemma~\ref{aux:detectionbytheradius}. If there were no
  more switches after some time, the bound on the oscillation of the speeds in
  Lemma~\ref{aux:velocitycontrolandrecurrence} would bound the speeds of the
  surviving groups, and the radius would grow at most linearly.
\item \emph{Outside a null set only single escape is left.} We bound the
  volume of sets of configurations and velocities, weighted by the time a
  trajectory must spend there, or the flux through a hypersurface
  (Lemmas~\ref{aux:occupationbound} and~\ref{aux:fluxbound}).
  Proposition~\ref{aux:selectiononawholetail} applies this principle to all
  late switches together. Infinitely many are neither local (small
  travel ratio), passive (a slow, close triple) nor truncated (a fast
  initial edge and slow final edge, in some orientation, with a small
  spin at the early cut and the scale bounds in \eqref{e:TAIL:1}).
  Their possible limits form a
  finite table of contact patterns (Appendix~\ref{ch:COMPARABLE}). Excluding all
  patterns but one gives Proposition~\ref{aux:singleescape}: outside a null
  set, an exceptional trajectory has a sequence of switches with $\ell\to\infty$ in
  the single-escape configuration.
\item \emph{One remote offset is impossible.} The departing body separates
  from the other four bodies, whose angular momentum is then small in the
  units of the passage (Lemma~\ref{aux:spinafterescape}). Tracing the
  preceding gap back bounds the angular momentum of $A,B,C$ at departure
  (Lemma~\ref{aux:adjacentswitch}). In the units of the passage, the
  upper and lower bounds on the spin scale $S_0$ are incompatible
  with the bounds on the initial $AC$ distance $H$, speed scale $U$
  and excursion factor $B_*$ when expressed as powers of $Q=RW^2$
  (\eqref{e:TERMINAL:12}, \eqref{e:TERMINAL:20}, \eqref{e:TERMINAL:21}).
  Proposition~\ref{aux:exclusionwithoneremoteoffset} thus excludes this
  case outside a null set.
\item \emph{Two remote offsets are impossible.} The preceding encounter now
  bounds the components of positions and velocities transverse to the axis of
  the configuration. Proposition~\ref{aux:fourrowexclusion} tests four
  vectors together after scaling their axial and transverse components.
  They are the displacement from $A$ to the center of $CD$, the displacement
  from $C$ to $D$ and their two velocities. No lower bound on the separation
  of $C,D$ is needed. Successive close approaches would force one of the
  three pairs among $A,C,D$ to be close at two of four well separated times,
  contrary to the monotone motion of that pair's separation along a fixed direction.
  Proposition~\ref{aux:exclusionwithtworemoteoffsets} draws the conclusion
  outside a null set, including the case of equal offsets.
\item \label{closure}\emph{Conclusion.} By Steps 1 and 2, outside a null set
  an exceptional forward trajectory has a sequence of switches in the single-escape
  configuration, with at least one remote offset. Steps 3 and 4 exclude both
  possibilities. Hence for almost every centered state every $q_i(t)/t$ has a
  finite limit as $t\to\infty$. Applying this to the reversed momenta gives
  the limits as $t\to-\infty$. Since the center of mass moves uniformly, a
  countable union over bounded boxes of center data gives the result for
  almost every state in full phase space, with $G'(0)$ added to each limit.
  \qedhere
\end{enumerate}
\end{proof}

\section{Verification and reproducibility}\label{coverage}
Lean proves both theorems, including global existence, using only
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
Of the 24 lemmas and propositions in this paper, Lean also proves
Lemmas~\ref{lem:witness} and~\ref{aux:occupationbound} as stated.
The other 22 have hand proofs and are not machine-checked.
The formal proofs depend on neither those 22 results nor the three
finite calculations in the written proof. The
\hyperref[leanindex]{Lean index} compares the formal and printed statements
and gives \hyperref[tests]{reproduction instructions}.

\begin{appendices}

\noindent The appendices prove the statements used in Section~\ref{outline}.
The table groups the arguments by use. Two estimates can be read separately
after the geometric and volume preliminaries. The isolated block bound
in Appendix~\ref{ch:ESCAPING} (\go{blockBound}{block estimate})
uses the diameter and force hypotheses there, independently of the spin
conclusion. The \go{twoCuts}{two-cut count} in Appendix~\ref{ch:TAIL}
uses the local passage data, independently of selection on a whole tail.
For the contact exclusions read Lemma~\ref{aux:forwardcontact} before
Lemmas~\ref{aux:crowding} and~\ref{aux:adjacentswitch}. The latter also
uses Lemma~\ref{aux:commonray} and the two-cut count. Read
Lemmas~\ref{aux:adjacentswitch} and~\ref{aux:directions} before the
slow-edge argument of Lemma~\ref{aux:slowselectededge}. The conclusions of
these counts feed into Proposition~\ref{aux:singleescape}.

\begin{center}\small
\begin{tabular}{@{}lp{.34\linewidth}p{.47\linewidth}@{}}
\toprule
Step & Appendices & Content\\
\midrule
1 & \ref{ch:GEOMETRY} & switches, speed control, units\\
2 & \ref{ch:COUNTING}, \ref{ch:PREDICTION}, \ref{ch:TUBES} & volume and flux bounds, predicted velocities\\
2 & \ref{ch:TAIL} & choice of switches on the whole tail\\
2 & \ref{ch:COMPARABLE}, \ref{ch:SWITCH-COVER} & list of contact patterns and proof of Proposition~\ref{aux:singleescape}\\
2 & \ref{ch:SLOW-PAIR}, \ref{ch:ORDER}, \ref{ch:CLUSTERING}, \ref{ch:SAME-RAY}, \ref{ch:MIDDLE} & exclusion of individual patterns\\
3 & \ref{ch:ESCAPING}, \ref{ch:ADJACENT} & angular momentum after the departure and from the preceding gap\\
3 & \ref{ch:TERMINAL}, \ref{ch:POWERS}, \ref{ch:FLIGHT} & one remote offset\\
4 & \ref{ch:LONG-SEPARATED}, \ref{ch:LONG-MINORS} & two remote offsets\\
\bottomrule
\end{tabular}
\end{center}

\section{Geometry of switches}\label{ch:GEOMETRY}
Throughout the appendices we work on a complete exceptional trajectory in
the center frame, unless we specify another setting. We write $AB$ for
the pair of sites $A,B$, or its distance when used as a length. The site
letters also denote positions. Subscripts on masses denote sums over the
indicated sites. We take limits along sequences of late switches, passing
to subsequences with fixed labels whenever needed.
\phantomsection\label{ch:ENDS}
\begin{lemma}[Detection by the radius]\label{aux:detectionbytheradius}
On a complete exceptional trajectory $R/t\to\infty$, $R'\to\infty$ and the
closest interbody distance tends to zero. Outside a null set the total
angular momentum stays a positive distance from the set of simple wedges.
\end{lemma}
\begin{proof}
Proved by hand, not machine-checked.
In the mass norm put $I=R^2/2$, $R=\|q\|_m$. On an exceptional trajectory
$R/t\to\infty$ (\go{lean:1}{L1} for a
complete orbit). Indeed on a late interval $\|q/t\|\le M$, $M\ge B>0$,
a unit direction $y$ with $(y,q/t)>(1-\delta)M$ separates unequal
$y_i,y_j$ by at least $|y_i-y_j|Mt/2$ in position for small $\delta$.
Equal pairs cancel. Thus $(y,q)-(1-\delta)Mt-\sqrt t$ is strictly
convex where positive. Between visits to norms $\le A<B$ a peak
$M\ge B$ misses every cap $(y,u)>1-\delta_y/2$ of a finite cover.
Thus a bounded subsequence rules out arbitrarily high intervening peaks.
The ratio stays bounded, and Lemma~\ref{lem:growth} would give convergence.
Since $I''=K+H\ge-|H|$ for kinetic and total energies
$K,H$, $I(t)\le I(0)+tI'(t)+|H|t^2/2$. Thus $R'\ge R/(2t)-I(0)/(tR)-|H|t/(2R)\to\infty$.
Now $2K\ge (R')^2$ by Cauchy--Schwarz and
$K-H\le\sum_{i<j}m_im_j/r$, so the closest distance $r\to0$. Exhaust by bounds on $|H|,|\Omega|$
and distance $\ge\Delta>0$ of total spin $\Omega$ from simple wedges.
The excluded condition $\Omega\wedge\Omega=0$ is proper polynomial
by two orthogonal Jacobi plane wedges.
\end{proof}

\paragraph{The strong partition.}\label{s:GEOMETRY:forced}
Let $s$ be the second interbody distance with ties and $w$ the four-site
mass speed after merging the closest pair. Energy gives $r(2K)=O(1)$.
Cauchy--Schwarz bounds the lost radial product and spin by
$O(r\sqrt K)=O(\sqrt r)$, so $w\to\infty$, $rw^2=O(1)$.
Put $F(w)=\sqrt w$ and $b(w)=F(w)/w^2$. The threshold in
Definition~\ref{def:switch} is $s>b(w)$ for weak times.
Late ties have strong neighborhoods for every choice. Each weak
component has a fixed binary, $4r<s$, site distances $\ge s/2$ and
inverse-square force bounds. At strong times merge the sites realizing
$s$ at further cost $O(sw)=o(1)$ in both products.

Replacing the velocities of three bodies by their common mass mean lowers the
kinetic energy by $|p_x|^2/(2\mu_x)+|p|^2/(2\mu_y)$, where $p_x,p$ are the
Jacobi momenta of a pair and of the third body relative to it and
$\mu_x,\mu_y$ are the reduced masses \cite[Lemma 7]{J}. When the second edge joins
a third body to the binary, the first term was already removed by merging
the binary, so the second merge lowers the squared mass speed by $|p|^2/\mu_y$.
For disjoint pairs use orthogonal
projection. The resulting speed $V$ lies between $R'-o(1)$ and $w$.
Any further merge leaves simple spin, so every center distance is
$\gtrsim\Delta/V$. Groups of diameter $\le3s$ are thus separated
by $>5s$. Particle moves $\le s/20$ change $s$ and distances by
$\le s/10$, preserving this partition at nearby strong times.

As in Definition~\ref{def:switch}, a bounded weak component is a switch if its endpoint partitions differ,
a return otherwise. Switches are locally finite. Across a gap the
partition persists even through accumulated returns. The supremum
reachable by local continuation and crossing whole returns is strong,
reachable by locality and extendible unless at the end.

\begin{lemma}[Velocity control and recurrence]\label{aux:velocitycontrolandrecurrence}
Consider a complete exceptional trajectory whose total spin stays a positive distance
from the simple wedges. Then there is a time $t_0$ with the following
properties.
\begin{enumerate}[label=(\roman*)]
\item There are switches at arbitrarily late times, hence infinitely many.
\item On every finite weak interval after $t_0$ the velocities of the four sites
  oscillate by $O(S^{5/6})$, where $S$ is the peak of their mass speed on the interval.
\item On every finite interval after $t_0$ with strong endpoints, the same three
  groups at both ends and no switch in between, the velocities of the three
  centers oscillate by $O(S^{5/6})$, where $S$ is the peak of their mass speed
  on the interval, returns included.
\end{enumerate}
\end{lemma}
\begin{proof}
Proved by hand, not machine-checked.
Take the starting time so late that the speed floors for both
estimates hold. This is possible since the speeds dominate $R'-o(1)$
at weak and strong times, respectively. The partition argument gives
the matching across returns. We prove both oscillation estimates by
separating classes of velocities.
In peak units choose at the maximum
an empty velocity gap $(h/c,h)$ among finitely many scales
$h\asymp F(S)^{-1/3}$ with large prefactor and large $c$. Until error
$h/8$ from class representatives, cross-class projections are monotone
at speed $\ge h/2$. Integrating $C/\max(F(S),|Y|)^2$ costs $O(1/(hF(S)))$.
Internal forces cancel in the representative pairing. Twice its absolute
change bounds the squared mass error increase by kinetic maximality,
precluding first exit.

Use group displacements near strong times and on returns of four-site peak
$W>2S$ (duration $O(b(W)/W)$ by the weak bound on the fast collapsing
edge). Otherwise correct each cross-site displacement before subdivision
at the peak by subtracting the affine interpolant of endpoint offsets
from group displacement. Costs are $O(b(W))$ in position and $O(S^{5/6})$
in physical derivative by oscillation on each return. Fix weak constants before gap
constants. For right derivatives on successive pieces the primitive
$\arctan(z/F(S))$ telescopes (\go{lean:2}{L2});
choose it by \go{lean:3}{L3}. For first exit, motion and
correction see \go{lean:4}{L4}, \go{lean:5}{L5},
\go{lean:6}{L6}.
On finite prefixes of a final weak component or switch-free gap
(use late strong endpoints in the latter), oscillation gives
$S-O(S^{5/6})\le w(t_0)$ or $V(t_0)$ at fixed entry $t_0$.
Thus peaks stay bounded and $R(t)=O(t)$ along these endpoints,
contradicting $R/t\to\infty$ (\go{lean:7}{L7}). Apply
\go{lean:8}{L8} to the late bounds and switch sequence.
Speeds throughout are comparable to peak. On a return subtract the
endpoint chord. Its velocity error is bounded by oscillation, so
from either gap end $s$ group width is $O(b(S)+S^{5/6}|t-s|)$
(\go{lean:9}{L9} for $W\le2S$, duration otherwise).
With $L=R(a)+S(t-a)$, $I''\ge S^2/16$ gives $RR'\ge S^2(t-a)/16$
and $R\ge L/5$. Integrating centers and restoring widths gives $R\le2L$. Thus for a switch ending at $B$ and the next gap $WT\le5R(B)$ and $V(t-B)\le5R(t)$
(\go{lean:10}{L10}, \go{lean:11}{L11}).
\end{proof}

\begin{definition}[Speed units]\label{def:units}
On a switch of peak speed $W$ use units $W^{-2},W,W^{-3}$ of length,
speed and time. The scaled initial radius is $Q=RW^2$ and spin scales
by $W$. A dyadic bin for a positive quantity is an interval $[2^k,2^{k+1})$,
$k$ integral. A letter denoting a bin size represents its scale locally.
We use $F=F(W)=\sqrt W$ when the peak is understood.
\end{definition}
\label{s:GEOMETRY:binary}
The binary has diameter $O(W^{-2})$, spin $O(W^{-1})$ and binding
energy comparable to $W^2$ by subtracting the exterior potential
$O(W^{3/2})$ in the energy identity. Site distances are at least
$W^{-3/2}/2$, with selected edge at most $6W^{-3/2}$ at each end.
In speed units the lower distance is thus comparable to $F(W)$
and site acceleration from distance $d$ is $O(d^{-2})$.

\section{Counting on a complete trajectory}\label{ch:COUNTING}

\begin{lemma}[Occupation bound]\label{aux:occupationbound}
Consider five bodies with masses $m_1,\ldots,m_5>0$ in $\mathbb R^5$.
Use centered phase volume \(dx\) and write \(\phi_t\) for the
classical Hamiltonian flow. Fix an integer \(K\ge1\). Admit
\((x,t)\) if \(t\ge0,\ R(x)\le K\), the solution is classical
through $t$, and \(R'\ge1\) throughout \([0,t]\). For nonnegative
Borel measurable $f$,
\begin{equation}
 \int dx\int_{\{t:(x,t)\ {\rm admitted}\}} f(\phi_t x)\,dt
                         \le K\int f(y)\,dy.                    \label{e:COUNTING:1}
\end{equation}
\end{lemma}
\begin{proof}
The flow domain is open. Admission there is measurable by checking
the radial inequality at rational fractions of $t$. At each fixed $t$,
change variables to $y=\phi_t x$. Liouville's theorem on centered phase
space gives Jacobian one. The change between velocities and momenta is
linear and invertible. It keeps Borel functions Borel, carries one flow to the
other and multiplies both volumes by the same constant. At fixed $y$, two admitted
backward times give points on the same orbit by uniqueness. Between
them $R'\ge1$ and both radii are at most $K$, so the times differ by
at most $K$. Tonelli gives the bound (\go{lean:12}{L12}). Compare
\cite[Theorem 2.2]{T}, where the time horizon is fixed.
\end{proof}

\begin{lemma}[Flux bound]\label{aux:fluxbound}
Write $\mathcal X$ for the Hamiltonian vector field. For a measurable piece $D$ of a smooth transverse hypersurface,
the integral over initial states of the number of admitted hits
on $D$ is at most
\begin{equation}
                    K\int_D |\mathcal X\cdot\nu|\,dS.            \label{e:COUNTING:2}
\end{equation}
\end{lemma}
\begin{proof}
Proved by hand, not machine-checked.
For flux through hypersurfaces compare the theorem of Fleischer and Knauf
quoted in \cite[Theorem 2.5]{K}.
Partition the surface into disjoint Borel pieces in countably many
smooth injective charts $\chi$. For a hit at time $t$ the initial
state is $\phi_{-t}\chi(u)$. Factoring out $D\phi_{-t}$ of determinant
one leaves the tangent columns of $\chi$ and the column $-\mathcal X$
at the hit. Thus the absolute Jacobian times $du\,dt$ is
$|\mathcal X\cdot\nu|\,dS\,dt$, with $\nu$ a unit normal.
Transversality gives local inverses. Partition their domains
countably into disjoint measurable pieces of injectivity and apply
change of variables on the admitted part of each. Summing counts each
hit once, even if the same initial state occurs on several pieces.
At fixed hit position in phase space the allowed times have diameter
at most $K$ by the same backward radius argument as in
\eqref{e:COUNTING:1}. Integrating in $t$ proves the bound, first for
Borel pieces and then by completion since surface null sets give
zero integral. Restart at late integers and exhaust $K$. For expanding complete paths
\go{lean:13}{L13} needs a projected cover of summable flux.
\end{proof}

Four centered Jacobi pairs in five dimensions cost $W^{-20}$, hence
$W^{-17}$ per scaled time or flux at fixed dyadic $W$. For binary data
$r,u$ with bounded scaled displacement and exterior potential,
$|u|^2\lesssim1+|r|^{-1}$ gives integrable volume. Fixing exterior
data and $r$, a physical energy interval restricts $|u|^2$ to width
$O(W^{-2})$, giving $O(W^{-2}(1+|r|^{-3/2}))$. Forgo the shell gain
when later integrations move the interval.

Consider measurable physical sets $E_i$ and times $\tau_i>0$ with
$\sum |E_i|/\tau_i<\infty$. If $E_i$ is only Lebesgue measurable, replace it by a
Borel set of the same volume that contains it. This replacement is made by hand
and is not part of the Lean proof. Then \eqref{e:COUNTING:1} gives, outside a null set, finite
summed normalized occupation. Likewise finite total flux gives
finitely many hits. On admitted arcs of durations $T_j$, allow
indices $I_j$ escaping every finite set, $\tau_i\le CT_j$ for
$i\in I_j$. The fraction covered is at most
\begin{equation}
 C\sum_{i\in I_j}\tau_i^{-1}
   \int_{\{t:(x,t)\ {\rm admitted}\}}{\bf1}_{E_i}(\phi_t x)\,dt
                         \longrightarrow0.                    \label{e:COUNTING:3}
\end{equation}
We can avoid the first $n_j\to\infty$ families sufficiently slowly, choosing
points on separate arcs in order. Only phase tests need measurability.
We take the union over the finite lists of predictions. For polylogarithmically many bins
per dyadic $Q$ we relax strict negative exponents rationally. We first exhaust the margins,
labels and constants. $Q^{o(1)}$ allows every positive rational
power. We sum unrestricted scales separately.

\section{Fast passages and prediction}\label{ch:PREDICTION}
Use the fixed speed units of the count, in either time orientation.

\subsection{The observation}\label{s:PREDICTION:1}
We use the four sites of a switch, one binary and three singletons, and
classical collision-free motion in scaled units in either time orientation.
The observation time, which we call the cut, is $t=0$. For two passing sites
$I$,$J$ of total mass $m$ set $q=X_J-X_I$, $p=q'$ and
$X_i=G+a_i q$ about their center, with $a_I=-m_J/m$, $a_J=m_I/m$. Below, $j$ is
the actual distance at the cut and not an endpoint of its bin. The sign $+$
refers to positive time and outgoing rays, the sign $-$ to negative time and
incoming rays.
\begin{proposition}[Prediction across a fast passage]\label{aux:predictionacrossafastpassage}
Let $q_0=q(0)$ and $p_0=p(0)$ satisfy $q_0\perp p_0$, $|p_0|\asymp1$ and
$j_0\le j=|q_0|\lesssim H$, where $j_0$ is a large constant and $H$ is an endpoint of
a dyadic bin. Let $b=cH$ for a fixed $c>0$ and suppose that $[-2b,2b]$ lies inside the
switch. On $[-2b,2b]$ assume the following.
\begin{enumerate}[label=(\alph*)]
\item The site velocities are bounded and $|q|\asymp j+|t|$.
\item The bodies outside $I$,$J$ are at distance $\gtrsim H$ from the
  constituents of $I$ and $J$.
\item The binary has bounded width. If it is $I$ or $J$, its Kepler energy
  per reduced mass lies in a fixed compact negative interval.
\end{enumerate}
Let \(E_i\) denote the actual acceleration of site $i$ due to bodies
\emph{outside} $I$,$J$, including averaging over the bodies in site $i$.
Write \(\Pi=1+\log(1+H/j)\), \(b_\pm=\pm b\), and take $u=b_\pm$ as the
matching integration limit. Then there are measurable \(p_\pm,d_\pm\)
depending only on $H$, $c$, the masses, \(q_0,p_0\), and the cut internal
binary data if the binary is in $I$ or $J$, with the following properties.
\begin{enumerate}[label=(\roman*)]
\item The velocities and positions of the passing sites satisfy
\begin{align}
 |p_\pm-p_0|&\lesssim 1/j,\nonumber\\
 \dot X_i(b_\pm)
 &=\dot X_i(0)+a_i(p_\pm-p_0)
       +\int_0^u E_i(t)\,dt +O(\Pi/H^2),                 \label{e:PREDICTION:1}\\
 X_i(t)&=X_i(0)+t(\dot G(0)+a_i p_\pm)+O(\Pi)
                          \qquad (0\le\pm t\le b).
                                                                    \label{e:PREDICTION:2}
\end{align}
\item The half-window first absolute acceleration moment is $O(\Pi)$ and
the exterior impulse is $O(1/H)$. The intercepts and the jump satisfy
\begin{equation}
\begin{aligned}
 |p(b_\pm)-p_\pm|&\lesssim H^{-1},\\
 |q(b_\pm)-b_\pm p(b_\pm)-d_\pm|&\lesssim1,\qquad
                        d_\pm=q_0+O(\Pi),\\
 p_- - p_+&=\frac{2m q_0}{|p_0|j^2}+O(j^{-2}+H^{-1}).
\end{aligned}                                                     \label{e:PREDICTION:2a}
\end{equation}
\item Reversing time exchanges $d_+$ and $d_-$, and exchanges $p_+$ and $p_-$
with a change of sign.
\item Suppose in addition that the third site $N$ stays at distance $\gtrsim H$ from $I$,$J$
and the remote site $R$ stays at distance $\gtrsim Q\ge H$ from all three on the
window. Set
\[
 \widehat X_i(t)=X_i(0)+t(\dot G(0)+a_i p_\pm),\qquad
 \widehat X_N(t)=X_N(0)+t\dot X_N(0),\qquad
 g_N(z)=m_N z/|z|^3.
\]
Then
\begin{equation}
 \int_0^u E_i(t)\,dt
 =\int_0^ug_N(\widehat X_N(t)-\widehat X_i(t))\,dt
                     +O(\Pi/H^2+H/Q^2).                        \label{e:PREDICTION:3}
\end{equation}
The integral uses only local relative data. Dropping a weight $1-lt$,
$|l|\lesssim1/Q$, on the whole impulse costs $O(\Pi/Q)$.
\end{enumerate}
\end{proposition}
\begin{proof}
Proved by hand, not machine-checked.
We construct both outputs from the cut, without knowing the exterior
orbit. We allow constants depending on the stated margins, masses and
$c$. In particular, $j/H$ need not tend to zero. We use
$|E_i|\lesssim H^{-2}$ and a tidal error $O(H^{-3})$ across a bounded
binary, by the inverse-square force and its first derivative.
In applications at a minimum, projection along $p_0$ gives
$|q|\asymp j+|t|$ for $|t|\gg j$ by velocity oscillation, and
minimality gives the lower bound otherwise. The cut speed of
$q\cdot p/|p|$ is $|p|+O(1/j)$. There $j\gtrsim W^{1/2}$ and
the energy splitting at the start of Appendix~\ref{ch:GEOMETRY} gives the binary hypothesis.
The comparison below needs no positive lower bound on the internal
binary separation.

\subsection{The isolated comparison}\label{s:PREDICTION:2} For prediction identities see \go{lean:14}{L14} and \go{lean:15}{L15}. The uniform estimate is \go{lean:16}{L16}.
Keep all interactions within $I$,$J$ in the isolated problem, writing
$\ddot q=A(q,x)+E_J-E_I$ for the actual acceleration. Set $m=m_I+m_J$.
For singles $x$ is absent and $A=-m q/|q|^3$. Start both motions
at the cut. Compare first for positive times, writing $\Delta$ for
the difference and $U(t)=\sup_{0\le s\le t}|\Delta p(s)|$.
Until $|\Delta q|=c_1(j+t)$, with $c_1$ smaller than half the lower
distance constant, the whole comparison segment stays at distance
$\gtrsim j+t$ from zero. Since $|\Delta q(s)|\le sU(t)$,
\[
 U(t)\le Ct/H^2+CU(t)\int_{s=0}^t s(j+s)^{-3}\,ds.
\]
The integral is at most $1/(2j)$. Absorption gives
$|\Delta q(t)|\lesssim t^2/H^2$, strictly improving the bound
through $2b$ for large $j_0$. The isolated solution continues there
since its velocity stays bounded and its distance stays positive.
Read its position and velocity $q_+,p_+$ at $b$. They depend
continuously on the data on the open set reaching $b$ without
collision. Elsewhere use $q_0,p_0$. The integrated internal error is at most
\begin{equation}
 CH^{-2}\int_{s=0}^{b} s^2(j+s)^{-3}\,ds
     \lesssim\Pi/H^2.                                        \label{e:PREDICTION:4}
\end{equation}
In both constructions read $q_-,p_-$ by reversing every initial
velocity, applying the positive-time rule and negating only the
velocity output. This gives the stated reversal law, including for
$d_-=q_-+bp_-$.

\paragraph{Binary comparison.} For regularization see \go{lean:17}{L17}, for prediction \go{lean:18}{L18} and for measurability \go{lean:19}{L19}.

For binary relative data $x,v$ and mass $k$ write
\[
 r=|x|,\quad s=x\cdot v,\quad w=rv,\quad
 h=|v|^2/2-k/r,\qquad P=(|v|^2-k/r)x-sv.
\]
The variables $r,s,x,w,h,P$ stay bounded since $h,r$ and $r|v|^2$
do. No bound on $v$ itself is required. For non-Kepler force $f$
and $dt/d\tau=r$ starting at the cut, differentiation gives
\begin{equation}
\begin{aligned}
 r_\tau &=s, &s_\tau &=2hr+k+r x\cdot f,\\
 x_\tau &=w, &w_\tau &=2h x-P+r^2 f,\\
 h_\tau &=w\cdot f, &
 P_\tau &=2(w\cdot f)x-(x\cdot f)w-sr f,\\
 q_\tau &=r p, &p_\tau &=r(A(q,x)+E_J-E_I).
\end{aligned}                                                   \label{e:PREDICTION:5}
\end{equation}
The Kepler terms cancel on differentiating $P$. Integrate this
system with $r$ independent, dropping exterior forces and retaining
in $f$ only the tide $f_0$ of the other passing site. This defines a
reference even at $r=0$, without continuing the physical solution
through collision. On the actual orbit $|f-f_0|\lesssim H^{-3}$.
On a true parameter interval of length $D$, bounded $r,s$ and
$\Delta s\ge kD-C\int r\,d\tau$ give
\begin{equation}
 c' D-C\le \Delta t\le C D.                                    \label{e:PREDICTION:6}
\end{equation}
Thus $j+t\asymp B=j+\tau$
and the parameter through true time $2b$ is $O(H)$.

Compare at equal parameter, with separate clocks. Enlarge the true
bounds slightly, keeping $h$ in a compact negative interval and
$|\Delta q|\le c_1 B$ with $c_1$ small. All cross distances along
the comparison segment dominate $B$. Consequently
\begin{equation}
\begin{aligned}
 |A|&\lesssim B^{-2}, &
 |\partial_q A|&\lesssim B^{-3}, &
 |\partial_x A|&\lesssim B^{-4},\\
 |f_0|&\lesssim B^{-3}, &
 |\partial_q f_0|&\lesssim B^{-4}, &
 |\partial_x f_0|&\lesssim B^{-3}.
\end{aligned}                                                     \label{e:PREDICTION:7}
\end{equation}

The tide is a kernel difference. In the mean force subtract the center
derivative by mass cancellation. Sum errors in $r,s,x,w$ as $N$ and
in $h,P$ as $D$. The oscillators with true coefficient $2h$ have
bounded propagators since $(|y_\tau|^2-2h|y|^2)'=-2h_\tau|y|^2$
in parameter time and $\int |h_\tau|\,d\tau\lesssim1$ by \eqref{e:PREDICTION:7}.
Variation of constants with $B=j+\sigma$ gives
\begin{equation}
\begin{aligned}
 D(\tau)&\lesssim\int_0^\tau(B^{-3}N+B^{-4}|\Delta q|+H^{-3})\,d\sigma,\\
 N(\tau)&\lesssim\int_0^\tau(D+B^{-3}N+B^{-4}|\Delta q|+H^{-3})\,d\sigma,\\
 |\Delta p(\tau)|&\lesssim\int_0^\tau(B^{-2}N+B^{-3}|\Delta q|+H^{-2})\,d\sigma,\\
 |\Delta q(\tau)|&\lesssim\int_0^\tau(N+|\Delta p|)\,d\sigma.
\end{aligned}                                                   \label{e:PREDICTION:8}
\end{equation}
The third row retains the clock-density error. The first bounds
$H^2D$ by $O(1+(N_*+Z_*)/j)$, where $N_*,U_*,Z_*$ are suprema
of $H^2N/\tau,H^2|\Delta p|/\tau,H^2|\Delta q|/\tau^2$.
Indeed $\int_0^\infty(\sigma/B^3+\sigma^2/B^4)\,d\sigma=O(1/j)$.
These suprema on any finite comparison interval are finite at the
initial end since the differences vanish there and $\Delta q_\tau(0)=0$.
In the second row take the average of the bound on $H^2D$ and use
$\sigma/B^3,\sigma^2/B^4\le j^{-2}$. In the third use
$\sigma/B^2,\sigma^2/B^3\le 1/j$. This gives the same bound for
$N_*+U_*$ as for $H^2D$, and the last row gives
$Z_*\lesssim N_*+U_*$. Absorption for large fixed $j_0$ yields
\begin{equation}
 N+|\Delta p|\lesssim\tau/H^2,\qquad
 D\lesssim H^{-2},\qquad
 |\Delta q|+|\Delta t|\lesssim\tau^2/H^2.                     \label{e:PREDICTION:9}
\end{equation}
These estimates close the comparison strictly through true time
$2b$. To read the isolated data set $\chi=s/(2h)$ and use
\begin{equation}
 \mathcal T=t-\chi+\chi(0),\qquad
 \mathcal T_\tau=-\frac{k}{2h}-\frac{r x\cdot f_0}{2h}
                            +\frac{s w\cdot f_0}{2h^2}.          \label{e:PREDICTION:9a}
\end{equation}
The first term dominates the $O(B^{-3})$ remainder, so
$\mathcal T_\tau\asymp1$ even at $r=0$. At the parameter $\tau_b$ of true
time $b$ the isolated $\mathcal T$ differs from $b$ by $O(1)$
by \eqref{e:PREDICTION:9}. The extra window supplies order $H$
in parameter. Thus there is a unique crossing of $\mathcal T=b$
within $O(1)$ of $\tau_b$, where $B\asymp H$. Read both isolated
outputs $q_+,p_+$ at that crossing. Since $q_\tau=O(1)$ and
$p_\tau=O(H^{-2})$ there, the change from reading at $\tau_b$
is $O(1)$ in position and $O(H^{-2})$ in velocity.
For arbitrary cut data use the maximal interval from zero with
positive cross distances, $h<0$ and $\mathcal T_\tau>0$ in the
isolated system. Reaching $b$ in this interval is an open condition.
The vector field is smooth even at $r=0$, so continuous dependence
and the nonzero crossing derivative give joint continuity there.
Extend by $q_0,p_0$ elsewhere. This is a Borel rule for each of the
finitely many site choices. Neither the stopping rule nor the outputs
use any exterior data. The true exterior integral cancels
using the \emph{true} clock density, leaving at most
\begin{equation}
 C\int_0^{\tau_b}(B^{-2}N+B^{-3}|\Delta q|+B^{-4}N)\,d\sigma
 \lesssim {1\over H^2}\int_0^{CH}
       \left({\sigma\over(j+\sigma)^2}
                +{\sigma^2\over(j+\sigma)^3}\right)d\sigma
 \lesssim {\Pi\over H^2}.                                      \label{e:PREDICTION:10}
\end{equation}
This comparison never differentiates the inverse clock.
Add $a_i$ times the relative equation to the center equation to
restore $E_i$ in \eqref{e:PREDICTION:1}. Integrating
$C((j+t)^{-2}+H^{-2})$ with weights $1,t$ gives $O(1/j),O(\Pi)$.
In particular $|p_+-p_0|\lesssim1/j$ and $|p(b)-p_+|\lesssim1/H$.
Replacing $\dot X_i(b)$ by $\dot G(0)+a_i p_+$ costs $O(1/H)$.
The position error in \eqref{e:PREDICTION:2} is therefore at most
\[
 \int_{s=0}^t s|\ddot X_i(s)|\,ds+
 t\int_t^b |\ddot X_i(s)|\,ds+O(t/H)=O(\Pi).
\]
The same moment bound controls the discarded weight by $O(\Pi/Q)$.
For \eqref{e:PREDICTION:3} the third site's acceleration is $O(H^{-2})$,
so its tangent error is $O(1)$. Including bounded body offsets,
the separation changes by $O(\Pi)=o(H)$ in replacing actual positions
by rays. The force derivative along this displacement is $O(H^{-3})$.
Integration over $b$ costs $O(\Pi/H^2)$, and the remote site adds
$O(H/Q^2)$. The ray differences use only relative positions and velocities.

For the intercept take $d_\pm=q_\pm-b_\pm p_\pm$ at the isolated
readings, using nominal times. Its error is bounded since the
displacement error is $O(1)$ and the velocity error $O(1/H)$.
The change from $q_0$ costs $O(\Pi)$ by integrating $-t\ddot q$.
For the signed jump, mass cancellation removes the linear term
in the bounded offsets when expanding $A$ about $-m q/|q|^3$.
The second derivative costs $O((j+|t|)^{-4})$. Replace $q$ by
$q_0+tp_0$, of length $(j^2+t^2|p_0|^2)^{1/2}$ by orthogonality.
Integrating the velocity change bounds the displacement by
$C|t|/j$, so the segment between the two arguments stays at
distance $\gtrsim j+|t|$ from zero. The error
$O(|t|/j)$ costs $O(j^{-2})$ after integration against
$(j+|t|)^{-3}$. The binary quadrupole costs $O(j^{-3})$, exterior
forces and omitted tails $O(H^{-1})$ since $b=cH$. In the incoming minus outgoing
velocity the kernel has positive coefficient $m$. The axial part
is odd and the transverse integral is $2q_0/(|p_0|j^2)$ before
multiplication by $m$, by evaluating
$t/(j^2\sqrt{j^2+|p_0|^2t^2})$ at both infinities.
This proves \eqref{e:PREDICTION:2a}.
\end{proof}

\paragraph{Using the two intercepts.}

If outside sites stay $\gtrsim H$ apart, any fixed linear combination $y$
of them and $G$ has acceleration $O(H^{-2})$. Write $y_0=O(H),v=\dot y(0)$,
$\alpha=m_J/m,\beta=m_I/m$. If wedges for $y+\alpha q$ at $-b$
and $y-\beta q$ at $b$ cost $\le D$, $D\ge1$, then
\begin{equation}
 |(y_0+\alpha d_-)\wedge(v+\alpha p_-)|+
 |(y_0-\beta d_+)\wedge(v-\beta p_+)|\lesssim D.                \label{e:PREDICTION:10a}
\end{equation}
Subtract time times velocity before substituting. With the intercepts
the error is $O(1)$ even for $D=1$. In the two-cut count of Appendix~\ref{ch:TAIL} we set
$I=B,J=C,H=L,y=A-G,D=V$ after removing binary spin. Fix the
coordinates along $p_0/v_0$, $v_0=|p_0|$, denoting them by a
subscript $s$. In each transverse coordinate the two rows in
$(y_0,v)$ have determinant $-v_0 y_{0,s}+O(H/j+\Pi)$, hence cost
$O((D^2/H)^4)$ together when $y_{0,s}\gtrsim H$.
Weight the two oriented wedges by $\beta,\alpha$ and add. With
$\mu$ the reduced mass of A against $BC$ and $\nu=m\alpha\beta$,
\[
 \mu y_0\wedge v+\nu q_0\wedge p_0
 =(\nu-\mu\alpha\beta)q_0\wedge p_0
 -{2\mu\alpha\beta m\over v_0 j^2}y_0\wedge q_0
 +O(D+\Pi+H/j^2).
\]
The intercept errors never multiply $H$. Both displayed terms
project positively on \(q_0\wedge p_0\) when \(y_0\cdot p_0>0\)
since \(\mu<m\).

For lengths up to $Q$ instead transfer velocities. If
$r=y+\lambda q$ has $\dot r=k_0 r+O(D/H)$ at $-b$,
$|k_0|\lesssim1/H$ and $1+bk_0$ is bounded away from zero, then
$v=k y_0+\lambda(kq_0-p_-)+O((D+\Pi)/H)$,
$k=k_0/(1+bk_0)$. At $b$ with $\dot r=-l_0 r+O(D/H)$ and the
same bounds on $l_0$ this becomes
$v=-l y_0-\lambda(l q_0+p_+)+O((D+\Pi)/H)$, $l=l_0/(1+b l_0)$.
Neither substitution multiplies a velocity error by $Q$. Taking $H=Q$ gives
\eqref{e:ORDER:5} after rescaling.

\subsection{Continuing the fast prediction past the window}\label{s:PREDICTION:3}

Start at the window edge facing the middle, or at an ordinary cut.
Write $M$ for the fast site and $z=X_C-X_A,v=\dot z,r_z=|z|$ for
the slow pair of center $G_s$. On $[0,T]$, $1\le T\lesssim Q$,
assume $r_z(0)\asymp H$, $1\ll H\le Q$, bounded speeds,
$|X_M-X_i|\gtrsim H+t$ for $i=A,C$, $R$ at distances $\gtrsim Q$
and binary width bounded and small against all site distances.
Put $P_0=\log(2+Q)$, $U=\max(H^{-1/2},|v(0)|)$ and subtract
the constant local center velocity at the cut. Fix $T_\#\ge T$
before counting. From it, the bins and local cut and binary data
alone make at most three predictions, independent of $T$, $B$ and spin.
If $r_z(T)\lesssim H+T^{2/3}+BT$, $B\ge0$, one predicts
$\dot X_M(T)$ within
\begin{equation}
 C\left({P_0^2\over H^2}+{1\over T}+{1\over Q}
           +(U/H)^{5/3}+B^2 U/H\right).                       \label{e:PREDICTION:11}
\end{equation}
Alternatively suppose the site wedge \(z\wedge v\) has norm
\(\gtrsim S\) throughout, \(S\lesssim H |v(0)|\), and
\(S|v(0)|\) exceeds a sufficiently large fixed constant. Then one
prediction is accurate to
\begin{equation}
 C\left({P_0\over H^2}+{1\over T}+{1\over Q}
                                  +{U^2\over H S}\right).       \label{e:PREDICTION:12}
\end{equation}
If the observation duration itself is prescribed, take \(T_\#=T\).
Then \eqref{e:PREDICTION:12} permits omission of \(1/T\). Keep it in \eqref{e:PREDICTION:11}, where the
diameter estimate also uses $T$. In \eqref{e:TERMINAL:13}
\(T=L=\sqrt Q\) is prescribed and either convention costs at most
the existing power \(-1/2\). No comparison through a subsequent close
$AC$ encounter is required.

\paragraph{Three local predictions.} See \go{lean:20}{L20}, \go{lean:21}{L21}, \go{lean:22}{L22}, \go{lean:23}{L23}.
Use \eqref{e:PREDICTION:1} and \eqref{e:PREDICTION:3} for
the improved fast velocity. For rays use \eqref{e:PREDICTION:2}
with $O(\Pi)$ position and $O(1/H)$ velocity errors, or actual cut
data and $\Pi=1$ on the ordinary arc. Write $d=G_s-X_M$ and use hats
for rays, $\widehat z=z_0^*+tv_0^*$. Mutual $AC$ forces cancel at
their center so $|d-\widehat d|\lesssim\Pi+t/H$.

For \(D_t=H+t\) take \(r=\alpha D_t\) with \(\alpha>0\)
fixed small enough that the true $M$ distances to $A$,$C$ are at least
\(4r\). Put \(\lambda=m_C/(m_A+m_C)\) and
\[
 F_t(x)=\frac{x}{\max(r,|x|)^3},\qquad
 K_t(d,z)=m_A F_t(d-\lambda z)+m_C F_t(d+(1-\lambda)z).
\]
Add $\int_0^{T_\#}K_t(\widehat d,Z)\,dt$ to the improved velocity.
The $O(D_t^{-2})$ bound gives $O(1/H)$ for the whole integral. The unused tail costs $O(1/T)$, the remote force $O(1/Q)$, and
the binary correction to the force is $O(D_t^{-4})$ by centering.
Replacing $d$ costs $O(\Pi/H^2)$ by the global $4r^{-3}$ Lipschitz
bound, even at a predicted collision. At true $d$ the $z$ replacement
costs at most
\begin{equation}
 C\int_0^T {|z-Z|\over D_t^3}
             \min\left(1,{|z|+|Z|\over D_t}\right)dt.          \label{e:PREDICTION:13}
\end{equation}
Indeed for $|z|+|Z|\ge r$ use the Lipschitz bound. Otherwise
$|d|\ge3r$, the kernel is smooth along both segments from zero
and $\partial_z K_t(d,0)=0$.

Take \(\widehat U=\max(H^{-1/2},|v_0^*|)\asymp U\). Every choice
uses \(\widehat z\) to at least \(t_0=c_0 H/\widehat U\), with
small fixed \(c_0\), or until $T$ if earlier. Indeed bounded relative
speed gives \(r_z\lesssim H+t\), so \(|\ddot z|\lesssim r_z^{-2}\)
by the assumed separations. Before \(t_0\) bootstrap \(r_z\asymp H\)
using the displacement bound \(U t+C t^2/H^2\) and
\(U\ge H^{-1/2}\). The tangent error is
\(O(\Pi+t/H+t^2/H^2)\). Integrating this against \(D_t^{-3}\)
costs \(O(P_0/H^2)\), including the logarithm from the quadratic
term.

\paragraph{Prediction along the full tangent.} For \eqref{e:PREDICTION:12} use \(Z=\widehat z\) throughout.
Here \(U=|v(0)|\) by the hypotheses. Until $v$ varies by half this
speed the wedge gives a distance floor \(c S/U\). Projection along
the initial velocity has derivative at least \(U/2\). Integration
of the inverse square using the floor and the absolute projection
costs \(O(1/S)\), closing the bootstrap strictly. Hence for
\(t\ge t_0\) both slow lengths are \(O(U t)\) and their difference
is \(O(\Pi+t/S)\) since \(S\lesssim H\). In \eqref{e:PREDICTION:13} this contributes
at most
\[
             C\int_{t_0}^\infty {U t(\Pi+t/S)\over t^4}\,dt
                 \lesssim \Pi/H^2+U^2/(H S).
\]
This proves \eqref{e:PREDICTION:12}.

\paragraph{Prediction cut off at $t_0$.} For the prediction cut off at \(t_0\) in \eqref{e:PREDICTION:11}, first set \(Z=0\) past \(t_0\).
The radial inequality \(r_z''\ge-C/r_z^2\) gives
\begin{equation}
             r_z(t)\lesssim H+t^{2/3}+Bt.                     \label{e:PREDICTION:14}
\end{equation}
In detail, on any interval \([a,T]\) compare \(r_z\) with a
large fixed multiple of the linear interpolant of its two endpoint
values plus \(\min(t-a,T-t)^{2/3}\), multiplying the entire
sum by that constant. Away from the midpoint the comparison
function $f$ has \(f''<-C/f^2\). A positive maximum of \(r_z-f\)
would violate the second derivative test, and the downward jump
of \(f'\) prevents a maximum at the midpoint. Apply this from
zero using \(tT^{-1/3}\le t^{2/3}\) to obtain \eqref{e:PREDICTION:14}.
The tail of \eqref{e:PREDICTION:13} therefore costs at most
\[
 C\int_{t_0}^\infty {H^2+t^{4/3}+B^2t^2\over t^4}\,dt
             \lesssim U^3/H+(U/H)^{5/3}+B^2 U/H.
\]
The first term is within \eqref{e:PREDICTION:11} whenever
\(U\le C_*(H^{-1/2}+B+H/T)\), for any fixed \(C_*\). Use
the bound on $U$ in the \(H/T\) case. Larger speeds need another choice.

\paragraph{Stopping at closest approach of the predicted line.} Use
\(Z=\widehat z\) through
\[
 e_*=\max\left(t_0,-\frac{z_0^*\cdot v_0^*}{|v_0^*|^2}\right),
\]
and zero afterwards, taking \(e_*=t_0\) if \(v_0^*=0\).
Suppose $U>C_*(H^{-1/2}+B+H/T)$. For fixed large $J$ and then
large $C_*$, before first entry at $J/U^2$ the monotone projection
costs $O(U/J)$ in velocity. Entry must occur at $e\asymp H/U<T/2$,
since otherwise at $C_1H/U$ the projection exceeds the diameter
bound \eqref{e:PREDICTION:14} (choose $C_1$ before $C_*$).
Take $c_0$ small so $t_0\le e$. Until entry,
$e-s\lesssim r_z(s)/U$. The displacement error to the tangent
is at most $C U^{-1}\int_0^e ds/r_z(s)\lesssim P_0/U^2$ by
projection with this floor. The rough tangent has the same accuracy.
In particular $|\widehat z(e)|\lesssim P_0/U^2$. Monotonicity on
either side of the vertex bounds the error of stopping at $e_*$
instead of $e$ by this same quantity, including clipping at $t_0$.
Use the first bound of \eqref{e:PREDICTION:13} until entry.
After entry interpolate from $e$ to $T$ as above, obtaining
$r_z(t)\lesssim U^{-2}+t^{2/3}+(B+H/T)t$. The second bound costs
\[
 O\big(P_0^2/(UH^3)+(U/H)^{5/3}+(B+H/T)^2U/H\big).
\]
This gives \eqref{e:PREDICTION:11} since $H/T\lesssim U$
and $U\ge H^{-1/2}$. Only the proof uses $e$. The three rules
are measurable in the prescribed data.

\subsection{Use in a phase integral}\label{s:PREDICTION:4}
We hold the encounter and binary data fixed and thicken the radial parameters with
unchanged multiplicity. Predictions use actual local velocity but
neither these parameters nor remote velocity. We translate the remote and then the
local velocity, keeping corrections through both integrations and
taking the union over rules. For completed wedges fix local translation
(resulting length $\asymp H$) and remote translation on each local
fiber. For coefficient $\asymp H^{-1}$ and fixed residual $|Z|\lesssim H$,
\eqref{e:TUBES:a}--\eqref{e:TUBES:b} permit bounded shifts of positions
and residual independent of remote position, including $O(1/H)$ velocity
errors against $O(H)$ positions.

\section{Angular tubes at a cut}\label{ch:TUBES}
\begin{lemma}[Angular tube volume]\label{aux:angulartubevolume}
Use coordinates \(x,y\in\mathbb R^5\). Suppose a measurable set
of pairs has $x$ diameter \(O(Lu)\), \(0<u\le C\), and at each
fixed $x$ the $y$ diameter is \(O(P)\). The $x$ values lie within
\(O(L\rho)\) of a fixed affine line of direction $n$.
Allow \(\rho=1\) when only the diameter is known. Assume
\begin{equation}
 |Z+K X\wedge(y+B(x))|\lesssim W,\qquad
 X=x+A+\delta(x),\qquad |X|\asymp L,\qquad
 |\delta(x)|\,|Z|\lesssim LW.                                  \label{e:TUBES:a}
\end{equation}
Here \(L,P,W,\rho>0,\ K\ne0\), and \(Z,K,A\) are fixed.
An additive residual of size \(O(W)\) is included in the
tolerance. The volume divided by \(L^5P^5\) is at most
\begin{equation}
 C\left(\frac{W}{|K|LP}\right)^4
 u\min\left(\rho^4,\rho\left(\frac W{\max(W,|Z|)}\right)^3\right).
                                                                 \label{e:TUBES:b}
\end{equation}
\end{lemma}
\begin{proof}
Proved by hand, not machine-checked.
A pivot $|X_i|\gtrsim L$ gives four $y$ widths $O(W/(|K|L))$ for
fixed $x,y_i$. Maximal $|n_i|$ gives four $x$ widths $O(L\rho)$ for
fixed $x_i$. Or choose maximal $|Z_{ab}|$, $|n_b|\le|n_a|$.
At fixed $x_a$, $x_b$ has width $O(L\rho)$ by subtracting
$(n_b/n_a)x_a$ if $n_a\ne0$. If $n_a=0$ then $n_b=0$ and the tube
itself gives the width. Wedging with $X$ gives
$|(x+A)\wedge Z|\lesssim LW$ by \eqref{e:TUBES:a}, hence three
widths $O(LW/\max(W,|Z|))$ at fixed $x_a,x_b$. Indeed each
$(a,b,k)$ component has coefficient $Z_{ab}$ on $x_k$ when
$|Z|>W$, and the diameter suffices otherwise. This gives \eqref{e:TUBES:b} by Fubini.
\end{proof}

\begin{lemma}[Inverse cube integral]\label{aux:inversecubeintegral}
For fixed $z\ne0,f=|z|,|z_i|\gtrsim f$ take measurable data with
$|v_i|\lesssim w,|z\wedge v|\lesssim S,w,S,W>0$. At fixed $v_i$
let $Z_{ik}$ for $k\ne i$ be affine in $v_k$ alone with absolute
slope $\gtrsim f$. Then
\begin{equation}
 \int \max(W,|Z|)^{-3}\,dv \lesssim w S/f^4.                    \label{e:TUBES:c}
\end{equation}
\end{lemma}
\begin{proof}
Proved by hand, not machine-checked.
Slice at fixed $v_i$. The entry $z_i v_k-z_k v_i$ bounds each
remaining width by $O(S/f)$. Thus $\max(W,|Z|)>S$ costs
$O(w(S/f)^4S^{-3})$. On dyadic levels
$j/2<\max(W,|Z|)\le j$, $j=S, S/2,\ldots$, each affine constraint
$|Z_{ik}|\le j$ gives width $O(j/f)$ by slope (\go{lean:24}{L24}). Sum $O(wj/f^4)$. For combined integration
with allowed residual and coordinate and slope floors see \go{lean:25}{L25}, \go{lean:26}{L26} and \go{lean:27}{L27}.
\go{lean:28}{L28} simplifies the rate before bounded corrections are restored.
\end{proof}

For $X=x,P=u=\rho=1,W=\epsilon,|K|\asymp1$ sum
$O(L\epsilon^7\max(\epsilon,|Z|)^{-3})$ down dyadic radii $L$.
A second independent unit-scale wedge costs $O(f^{-4})$ by
\eqref{e:TUBES:c}, canceled by $f^4\,df$.

\section{Selecting switches on a whole tail}\label{ch:TAIL}
Write $m_E,Q_E$ (also $G_E$), $J_E$ for mass, center and intrinsic
spin of a union $E$, and $M_{\rm tot}$ for the total mass. Spin is physical in this
appendix. Let $R_-$ be the initial radius of a switch, $W$ its peak speed and
$T$ its duration.

For positive constants $\epsilon,\alpha,\beta,K,\eta,c_*$ we consider
three types of switch.
\begin{enumerate}[label=(\roman*)]
\item A \emph{local} switch has $WT\le\epsilon R_-$.
\item A \emph{passive} switch is a shared switch $AB$ to $AC$ on which the relative speeds
  of $A$,$B$,$C$ are at most $\alpha W$ throughout and the diameter of $ABC$ is at
  most $\epsilon R$ at some time.
\item A \emph{truncated} switch is a shared switch $AB$ to $AC$, in either time orientation,
  for which $d=|C-A|(0)$ and $s=Kd/W$ satisfy
   \begin{equation}
    0<s\le T,\qquad Kd\le\epsilon R(0),\qquad
    |(A-B)'|\ge\beta W,\quad |(A-C)'|\le\eta W,\qquad
    |J_{AC}(s)|\le c_*.                                      \label{e:TAIL:1}
   \end{equation}
  The two speed bounds hold throughout the switch.
\end{enumerate}
A true end is an original endpoint of the switch. When we trim a
truncated switch at time $s=Kd/W$ measured in the chosen orientation,
we call the resulting artificial endpoint a virtual end.
\begin{proposition}[Selection on a whole tail]\label{aux:selectiononawholetail}
Outside a null set of initial states the following holds for every complete
exceptional trajectory. Fix the trajectory, its late switches and their scales. Take
$\epsilon,\alpha>0$ sufficiently small depending on these data, then
$\beta=\alpha/4$, then $K$ sufficiently large and $\eta>0$ sufficiently small,
and finally $0<c_*<\Delta/10$ sufficiently small for this choice. Then
infinitely many switches are of none of the types
\textup{(i)}, \textup{(ii)} and \textup{(iii)}.
\end{proposition}
\begin{proof}
Proved by hand, not machine-checked.
The selection uses \go{lean:29}{L29} under growth and \go{lean:30}{L30} under nonconvergence.
Suppose that every switch after some time is of one of the three types.
We keep local switches whole, passive on nondegenerate
intervals of diameter $\le2\epsilon R$, truncated through $s$. Local
disjoint contacts transport two small spins at cost $O(T/R_-)$,
contradicting nonsimplicity. Thus $ABC$ separates from $D$. Extend
three-group gaps by true mergers (omitted speeds $\le\alpha W$ or
$\eta W$). A fixed two-block split stays separated at scale $R$ by
interpolation, contradicting superlinear growth by integrable force.

Now $A$,$B$,$C$ partition all five bodies into three blocks, with successive
splits $(A\cup B,C)$ and $(A\cup C,B)$. Index changes as passages $[a_i,b_i]$, $AB$ near initially, $AC$ finally.
Write $D_i=R(a_i)$, $M_i$ for peak group speed. Put
$X=Q_C-Q_{AB}$, $Y=Q_A-Q_B$, $n=X(a_i)/|X(a_i)|$,
$l=|X(a_i)|/(b_i-a_i)$, $\lambda=m_B/m_{AB}$. Up to arbitrarily
small fixed errors of size $O(\xi M_i)$ in physical velocity, angular and endpoint relations
give $X'=un$, $Y'=(u+l)n/\lambda$, $u\ge0$, $u+l\asymp M_i$.
For reduced masses $\mu_0,\mu_1$ of successive splits, the leading
radius ratio is $\sqrt{\mu_1/\mu_0}(u+l)/(\lambda l)$, exit speed
$\sqrt{\mu_1}((u+l)/\lambda-m_C l/m_{AC})$. The gain
$\sqrt{\mu_1/\mu_0}/\lambda=\sqrt{m_{AB}m_{AC}/(m_Bm_C)}>1$
survives errors. From $g_i=a_i+cD_i/M_i$ for small $c>0$ until
$a_{i+1}$, $B$ separates at scale $D_i+M_i(t-g_i)$. Between passages
block speeds change by $o(1)$, so radii and speeds grow at least
geometrically. At the virtual end of a truncated switch, projection along the fast edge gives
length $\asymp_\beta Kd$ with positive outward product into the gap
and $AC$ width $O(d+\eta Kd+W^{-2})$ (\go{lean:31}{L31}
for a trimmed active shared switch).

\phantomsection\label{twoCuts}\emph{Two-cut count.}
Count the preceding original endpoint with relative speed comparable to the peak at peak $W_i$, $L_i=W_i^2|C-A|(0)$
in switch labels. Kinetic splitting excludes two slow local speeds.
At dyadic $D,V,L$ for $D_i,W_i,L_i$, cut on a small outward sphere
$|A-B|=\delta_0L$ or $BC$ minimum $j<c_0L$. In peak units $R_s=DV^2$. Active spin of size $J$
leaves remote cost $O(R_s^5(V/R_s)^4\min(1,(V/J)^3))$ by
\eqref{e:TUBES:b}. Binary volume is bounded by integrating
$r^4(1+r^{-1/2})^5$. On the sphere, spin $\le j$ ($V\le j\lesssim L$)
aligns the outgoing direction with the third displacement to $O(j/L)$
by taking the sphere small. Two aims of width $O(V/L)$ then cost
$O(L^9(V/L)^8(j/L)^4)$. At $BC$ minimum $j$, tangent intercepts instead
cost $O(L(V^2/L)^4)$ times $O(j^4)$ on the section. The signed impulse
and the $BC$ wedge project with the same sign (outgoing $AB$ displacement
has positive product with $BC$ velocity), giving spin $\gtrsim j$ for
$j\gg V$. Thus $j^4(V/j)^3$ sums to $O(V^3L)$. Sum either bound against the remote cost and multiply
by $V^{-17}$ (\go{lean:32}{L32}, \go{lean:33}{L33})
for $O(D/L^2)$ without counting the artificial endpoint separately (\go{lean:34}{L34}, \go{lean:35}{L35}
for the two charts with \go{lean:36}{L36} $=D/L^2$). Summing with $L_i\gtrsim W_i$ yields
$d_i=L_i/W_i^2\lesssim\sqrt{D_i}W_i^{-2}B_i^2$, $B_i=\log(2+D_i)$.

In passage labels let $U_i=1+|J_{AB}(a_i)|$,
$V_i=1+\sup_{[g_i,a_{i+1}]}|J_{AC}|$. Interpolate the diameter
to the next true end at elapsed time $h\asymp D_{i+1}/M_i$.
At the smaller end use the block estimate in the proof of Lemma~\ref{aux:spinafterescape} with $L=\min(D_i,d_{i+1})$,
$\tau=\min(L^{3/2},hL/\max(D_i,d_{i+1}))$. The torque integral costs
$O(1/M_i)$ before the remaining retained piece.
Thus
\[
 V_i+U_{i+1}\lesssim\sqrt{D_i}
 \left(1+\sqrt{D_i/D_{i+1}}\,W_{i+1}^{-1}B_{i+1}^2\right)
 \lesssim\sqrt{D_i}B_i^2.
\]

Call $i$ small if $U_iV_i<c_2D_iM_i$ for small fixed $c_2>0$.
At original ends of switches that are not passive, write $X=xe$, $|e|=1$, with $y,k,t$ the components
of $Y,X',Y'$ along $e$. For $|y|\lesssim x$, wedge the contractions
of the relative wedges with $e$. Nonsimplicity bounds the transverse
wedge of $Y,Y'$ below after removing individual spins, so
$|xt-yk|\lesssim(1+|J_{AB}|)(1+|J_{AC}|)$. For $M_i>0$ this determinant dominates $D_iM_i$ at $a_i$,
so \go{lean:37}{L37} gives $D_iM_i\lesssim(1+|J_{AB}|)(1+|J_{AC}|)$. Unless near-pair cosine is below $-1/2$, separation
controls torque back to $a_i$, giving $D_iM_i\lesssim U_iV_i+D_i$.
Thus small indices start inward at true ends.

If $i+1$ is small, run backwards to $b_i$. The outward speed
floor and a positive cosine exclude passive entry
($W\lesssim M_i+\alpha W$ and near speed $O(\alpha M_i)$)
and entry at a virtual truncated end. Indeed reverse virtual entry points inward. In a retained
interval of length $\tau$ put $X(0)=rn,u=X'(0),l=r/\tau$,
$\gamma=m_C/m_{AC}$, $P=Y+\gamma(X-\lambda Y)$.
To small relative scale error $P(\tau)/\tau=(u+ln)/\lambda$,
$P'(\tau)=(u+(1-\lambda\gamma)ln)/\lambda$.
Since $u\cdot n\ge0$, length gains $\kappa\tau|u|$ above $r$ and
speed weighted by $\sqrt\mu$ gains a fixed factor by the mass ratio.
This absorbs gap losses and resets the cosine (\mbox{\go{lean:38}{L38}}, consecutive changes with the retained intervals,
endpoint bounds and fixed margins). Thus $D_{i+1}\lesssim D_i$ and the same
determinant at $b_i$ with the unions exchanged, transporting the
other spin, gives $U_iV_i\ge c_2D_iM_i$. In particular consecutive
small indices are impossible. For any nonsmall $i$ the spin bounds
give $D_iM_i\lesssim\sqrt{D_{i-1}D_i}B_i^4$. Either way
$B_i-B_{i-1}\le C+8\log B_i$, so $\sqrt{B_i}$ has bounded increments.
Thus $B_i=O(i^2)$ and a late nonsmall $i$ would have $M_i=O(i^8)$,
contradicting geometric growth. This proves the selection claim.
Fix mass margins before geometric errors and use the angular exhaustion
for $c_*$. Choose $c_2$ last. See \go{lean:39}{L39}, \go{lean:40}{L40}, \go{lean:41}{L41}, \go{lean:42}{L42}.
\end{proof}

\section{A disjoint switch with one slow edge}\label{ch:SLOW-PAIR}
\begin{lemma}[Slow selected edge]\label{aux:slowselectededge}
Fix five positive masses in dimension five. Outside one Lebesgue
null set of initial position--momentum states take any classical
collision-free Newtonian solution on $[0,\infty)$ on which some $q_i(t)/t$
has no finite limit. For every $0<c\le C<\infty$ there is no
sequence of the following chronological switches $[s,s+T]$
with $s\to\infty$. Inside each bounded maximal weak interval merge the
fixed closest binary at its mass center. The second body
distance exceeds $w^{-3/2}$, where $w$ is the mass norm of the four
centered site velocities. Label sites so the second body edge,
counted with multiplicity, joins
$A,B$ at $s$ and $C,D$ at $s+T$. With $R$ the initial mass radius
and $W=\max_{[s,s+T]}w$, the forbidden conditions are
\[
 c\le WT/R\le C,\qquad
 \min\{|A'(s)-B'(s)|,|C'(s+T)-D'(s+T)|\}/W\longrightarrow0.
\]
Primes denote physical site velocities. We use the mass radius
of Definition~\ref{def:center} and the switch convention of
Definition~\ref{def:switch}.
\end{lemma}
\begin{proof}
Proved by hand, not machine-checked.
We use the order of the centers (Appendix~\ref{ch:ORDER}) and
Lemmas~\ref{aux:adjacentswitch} and~\ref{aux:directions} below.
\paragraph{Final separation.}\label{s:SLOW-PAIR:1} See \go{lean:43}{L43}, \go{lean:44}{L44}.

Orient $AB$ to $CD$ with $CD$ slow, allowing reversal. In dyadic $W$ units
both radii and duration $T$ are comparable to dyadic $Q\gtrsim W^2$.
Write $P=\log(2+Q),s=T-t,F=\sqrt W$. In fractional time put $AB$
start and $CD$ finish at zero by an affine frame change. The limiting
lines are $ta_*,tb_*,(1-t)c_*,(1-t)c_*$ with $c_*\ne0$.
The $AB$ mean points strictly opposite $c_*$ by zero centered wedge
and positive endpoint product (at least the initial squared radius
in chronology). Without cross contact, possibly at $CD$, transport both
short spins to one cut at cost $O(1)$, leaving total spin simple
to $O(F)$ against rank.

At a cross meeting the meeting line ends on the $c_*$ ray or at zero.
The opposite mean puts the other endpoint on the negative ray.
Thus, relabeling and choosing the axis $n$ toward \(c_*\), the signed
coordinates of \(a_*,b_*,c_*\) are \(a,-b,c\) with
\(a\ge0,\ b,c>0\). Write \(v=\beta b-\alpha a>0\), where
\(\alpha,\beta\) are the $AB$ mass fractions. Forward, the initial
radial sign gives \(v\ge c\), so \(b>c\). In reverse, the
nonpositive terminal derivative in the chosen direction gives
\[
 vc\ge v^2+\alpha\beta(1+m_{AB}/m_{CD})(a+b)^2>vb ,
\]
by the two Jacobi modes and \(v\le\beta(a+b)\),
\(b-v=\alpha(a+b)\). Here \(m_I\) denotes a mass sum.
If \(a>0\) the terminal groups $B$,$CD$,A are separated with
velocities \(c-b,0,c+a\) in the $CD$ frame. Forward these strictly
increase. In reverse the first $B$,$CD$ meeting has strictly positive
inertia derivative by A receding from both. Order excludes both.
Hence \(a=0\).

Let \(G=G_{CD}\), \(h=|A-G|(T)\). We claim
\begin{equation}
                W\lesssim h\lesssim H=Q^{1/2}\log^2(2+Q).     \label{e:SLOW-PAIR:1}
\end{equation}
Rank gives the lower bound. Apply \eqref{e:ADJACENT:9} at $CD$
in the A frame with nearby $CD$, distant $B$, axis $-n$ and speeds
$c,b$. Lemma~\ref{aux:directions}(ii) from $CD$ to $AB$
in slots $C$,$D$,$A$,$B$, where the unit of length is the limiting distance
$b$ of $A$ and $B$ at $T$ and the speeds are $c/b,c/b,1$, keeps the unit direction of
$A-G$ at $T$ more than $1/2$ from $-n$, as required for $G-A$ to
avoid $n$. We drop the extra $W^{-1}$ in the upper bound.

\paragraph{Common arc bound.}\label{s:SLOW-PAIR:2}

Use middle times \(T/3\le t\le T/2\), of scale \(M=Q\), and
late times \(5M/4\le s\le7M/4\), of scale \(M=Q^{44/45}\).
Write \(D_0=Q/M\) and
\[
  Y=A-B,\quad U=G-G_{AB},\quad r=C-D,\quad p=r',\quad
  f=|r|,\quad u=|p|,\quad J=|r\wedge p|.
\]
For $s\ge KH$ with $K$ large fixed, $AC$,$AD$,AG lengths are $\asymp s$
by velocity comparison. $BC$,$BD$ stay $\asymp Q$. Thus $|Y|,|U|\asymp Q$
on both arcs and $f\le O(F)+o(1)s$. Test $X=G-A,C-A,D-A$ by
\begin{equation}
 \begin{gathered}
 |X|\asymp M,\quad Y'=kY+e_1,\quad X'=-lX+e_2,\quad
         k\asymp Q^{-1},\quad l\asymp M^{-1},\\
 |e_1|\lesssim FD_0/Q,\qquad |e_2|\lesssim B_0/M,\\
 f\lesssim L\quad\text{or}\quad |r+p/l|\lesssim L,
        \qquad 1\le B_0\le L\lesssim Q,\quad B_0=o(M).
 \end{gathered}                                               \label{e:SLOW-PAIR:2}
\end{equation}
$AB$ torque costs $O(\int_s^T Q\sigma^{-2}\,d\sigma)=O(D_0)$,
giving the $Y$ row with sign by projection. For $X=G-A$ take
$B_0=H,l=1/s$. Extrapolation to $t_*=T-KH$ costs $O(P)$ by
integrating $C/\sigma$ and the last layer $O(H)$ by bounded speed.
For $J\le Z$ or $Ju\le Z$, $Z\ge1$, \eqref{e:SLOW-PAIR:2} has rate at most
\begin{equation}
                 C P W^{-8} D_0^{12} Q^{-3} B_0^4 L Z.         \label{e:SLOW-PAIR:3}
\end{equation}
Thicken $Qk,Ml$ by $FD_0/Q,B_0/M$. The latter moves $p/l$
by $O(B_0)$. Dividing out multiplicity leaves fourth powers of
the widths. Since $X=U-\beta Y+jr$ for fixed $j$,
$U'=-lU+\beta(k+l)Y+\beta e_1+e_2-j(p+lr)$ with unit error
Jacobian. Dropping binary and $Y$ spins leaves $U$ and $r$ wedges
canceling to $O(WD_0)$. For fixed errors, slopes and $U,r,p$,
$|U|\asymp Q,k+l\gtrsim1/M$ force four $Y$ widths $O(W)$.

Project both slots perpendicular to $U$. The $r$ wedge projects to $J$
times the distance of the $U$ direction from the $r,p$ plane, giving
cost $O(\min(1,(WD_0/J)^3))$, full at zero. Along nonzero $p$ the $r$
length costs $O(L)$ in either test, transverse measure $O(J^3dJ/u^4)$.
Against $O(u^4du)$ the total including direction is
$O(L(WD_0)^3PZ)$ since $\int_0^C\min(CQu,Z/u)\,du\lesssim PZ$
for the product test. The zero slice is null. Multiply by
$CW^{-17}Q^{10}(FD_0/Q)^4(B_0/M)^4(W/Q)^4/M$ without the shell gain.

\paragraph{Middle point with $Ju>P^2$.}\label{s:SLOW-PAIR:3}

From any middle $t$ to $t_*$, lever $O(s)$ and external distances
$\gtrsim s$ cost $O(P)$ in $CD$ wedge variation, so $P^2\lesssim J\lesssim H$.
Until $p$ changes by $u/2$, $f\gtrsim J/u$ and projection speed is
$\ge u/2$. Integrating the inverse square of the larger of this
floor and absolute projection costs $O(1/J)$. External impulse
costs $O(1/H)$, both $o(u)$, closing the bound. The final length
at $t_*$ gives $J\lesssim Hu$. Weighting by remaining time $\sigma$
costs $O(P/u^2+H/(uJ))$ by $f\gtrsim\sigma u$ for
$\sigma\ge CH/u$ from reverse projection and absolute impulse
otherwise. Since $Hu^2\gtrsim Ju>P^2$, adding $O(P)$ exterior
and $O(H)$ last-layer costs gives
\begin{equation}
                         |r+s p|\lesssim H.                 \label{e:SLOW-PAIR:4}
\end{equation}
If \(J\le R_0=Q^{2/5}\), use the middle test with \(X=G-A\),
\(B_0=L=H,\ Z=R_0\) and the wedge bound.

For $J>R_0$ take the first $AC$ or $AD$ hit $b$ of $R_0$ in $[t_*,T]$.
Both start at scale $H$ and until the hit $CD$ spin changes by
$O(H^2/R_0^2)=o(R_0)$, forcing a hit by terminal spin $O(F)$
and ensuring $f\gtrsim J$ up to $b$ on this layer. Extrapolate
the hitting edge $X$ from $t$ to $b$. Through $t_*$ this costs
$O(P+P/u^2+H/(uJ))=o(R_0)$ by $u\gtrsim J/H$, then
$O(H^2/R_0^2)$. Use $l=1/(b-t),B_0=R_0,L=H,Z=CH$.
The $CD$ intercept for this same $l$ stays $O(H)$ by
\eqref{e:SLOW-PAIR:4} and $T-b=O(H)$.

\paragraph{Reset after a CD approach.}\label{s:SLOW-PAIR:4} See \go{lean:45}{L45}, \go{lean:46}{L46}.

At a middle point with \(Ju\le P^2\) put \(M_1=Q^{44/45}\)
and \(R_1=Q^{2/3}\). If \(f\ge R_1\) from this point until
remaining time \(3M_1\), the weighted mutual impulse there
is \(O(Q^2/R_1^2)=O(R_1)\). The exterior part costs \(O(P)\)
and the remaining motion costs \(O(M_1)\) by bounded speed.
Thus \(|r+s p|\lesssim M_1\). Use the middle test with
\(X=G-A,\ B_0=H,\ L=M_1,\ Z=P^2\) and the product bound.

Otherwise reset at any such approach. From there to $t_*$
both end lengths are $O(R_1)$ and $f''\ge-C/f^2$ since
$f\lesssim s$. Above a large multiple of $R_1$, integrate to
the next stationary point to get $f'\lesssim f^{-1/2}$ on each
rise. Duration $O(Q)$ thus gives $f\lesssim R_1$ throughout,
including $M_1\le s\le2M_1$, regardless of repeated encounters.

On the late arc $Ju\le fu^2\lesssim Q^2/M_1^2$. Indeed for
$fu^2$ large take the direction with $r\cdot p\ge0$ for $M_1/4$.
Until velocity varies by $u/4$, tangent comparison gives
$|r|\gtrsim f+u\tau$ at elapsed time $\tau$. Impulse $O(1/(fu))$
closes the bound. Thus $M_1u\lesssim R_1$, and $R_1^3=Q^2$.
Use $X=G-A$ with the direct length test.

\paragraph{Occupation.}\label{s:SLOW-PAIR:5} See \go{lean:47}{L47}, \go{lean:48}{L48}.

For clarity, with \(M_1=Q^{1-\eta}\) the two product
tests have powers \(-\eta\) and \(-1/3+14\eta\).
Taking \(\eta=1/45\) makes them equal.
The four rates from \eqref{e:SLOW-PAIR:3} have the following powers of $Q$ up to
fixed powers of $P$ and a factor \(W^{-8}\).

\begin{center}\small
\begin{tabular}{@{}lcccc@{}}\toprule
Arc and test & \(B_0\) & L & Z up to constants & Power \\
\midrule
Middle wedge & H & H & \(R_0\) & \(-1/10\) \\
Middle first hit & \(R_0\) & H & H & \(-2/5\) \\
Middle product & H & \(M_1\) & \(P^2\) & \(-1/45\) \\
Late product & H & \(R_1\) & \(Q^2/M_1^2\) & \(-1/45\) \\
\bottomrule\end{tabular}
\end{center}

Use closed bounded boxes projected over compact slope intervals.
No ages, hit times or future data enter these measurable tests.
Sum over dyadic $W\lesssim\sqrt Q,Q$. Counting
\eqref{e:COUNTING:1} and \eqref{e:COUNTING:3} at forward ages
in either orientation with physical scales $W^{-3}Q,W^{-3}M_1$
gives a middle point outside the first three tests and a late point
outside the fourth. Reset from the former forces the whole late arc
into the fourth, a contradiction.
\end{proof}

\section{The contact patterns}\label{ch:COMPARABLE}
\begin{definition}[Contact codes]\label{aux:contactcodes}
At either end let $x,y$ be the limiting positions of the two outsiders
relative to the selected pair in end-radius units. In the tables $S$
denotes a shared switch and $D$ a disjoint switch. The outsiders in order
are $C,D$ initially and $B,D$ in the shared case or $A,B$ in the disjoint
case finally. Write $N$ when $0,x,y$ are distinct, $X$ when $x=0$, $Y$
when $y=0$ and $T$ when $x=y\ne0$. The radius excludes $x=y=0$.
The table symbol $R$ reverses velocity and swaps $B,C$ in the shared
case or uses the order $C,D,A,B$ in the disjoint case. The reversed
finish has nonpositive radial sign.
\end{definition}
\label{routes}
The $6\cdot5$ ordered pairs of distinct edges on four sites reduce by relabeling
to 24 shared ($S$) and six disjoint ($D$). Read rows by start, columns by finish. A star means reversal ($R$). See the \hyperref[tests]{finite checks}.

\begin{center}
\begin{tabular}{@{}c|cccc|cccc|cccc@{}}
&\multicolumn{4}{c|}{Finite S}&\multicolumn{4}{c|}{Finite D}&\multicolumn{4}{c}{Long S}\\
Start&N&X&Y&T&N&X&Y&T&N&X&Y&T\\ \hline
From N &s&a*&r*&p &s&o*&o*&u* &k&v&e&p\\
From X &a&v&AC&a &o&CD&CD&u* &k&v&e&a\\
From Y &r&AC*&AD&i &o&CD&CD&u* &k&v&e&i\\
From T &p&a*&i*&p &u&u&u&u &k&v&e&p\\
\multicolumn{9}{r|}{Long D (every row)}&k&e&e&m
\end{tabular}
\end{center}
The codes have these meanings, with the number of triples of each. Travel is finite unless marked long.
\begin{center}\small
\begin{tabular}[t]{@{}lrp{.315\linewidth}@{}}
\toprule
\multicolumn{3}{@{}l}{Shared switches}\\
\midrule
$s$ & 7 & separated ends (below)\\
a & 10 & slow arrival (Appendix~\ref{ch:ADJACENT})\\
r & 6 & two sites on a ray (Lemma~\ref{aux:commonray})\\
p & 13 & paired ends (Lemma~\ref{aux:crowding})\\
v & 2 & passive (Proposition~\ref{aux:selectiononawholetail})\\
i & 4 & equal outsiders, $d=0$ (below)\\
$AC$, $AD$ & 4, 2 & two rays (below)\\
\midrule
long k & 4 & separated finish (Lemma~\ref{aux:forwardcontact})\\
long v & 4 & passive, as above\\
long e & 4 & single escape, which survives\\
long p, a, i & 2, 1, 1 & as above\\
\bottomrule
\end{tabular}\hfill
\begin{tabular}[t]{@{}lrp{.295\linewidth}@{}}
\toprule
\multicolumn{3}{@{}l}{Disjoint switches}\\
\midrule
$s$ & 7 & separated ends (below)\\
o & 12 & one crowded end (Lemma~\ref{aux:onecrowdedend})\\
u & 16 & slow selected edge (Lemma~\ref{aux:slowselectededge})\\
$CD$ & 8 & two rays (below)\\
\midrule
long k & 4 & separated finish (Lemma~\ref{aux:forwardcontact})\\
long e & 8 & single escape, which survives\\
long m & 4 & two moving pairs (below)\\
\bottomrule
\end{tabular}
\end{center}
Up to reversal, i means $d=0$ and $b=f\ne0$, and a means that only $c=0$. The split by zero offsets
below uses Lemma~\ref{aux:commonray} for i and slow arrival for a.

In \texttt{contact-table.txt} the same entries spell out the routes. The script \texttt{check\_switch\_cover.py} partitions both endpoint triples
and the four slopes with zero in every way, excluding constant endpoint triples.
Use end minus start for finite slopes and end alone for long travel.
Each required nonzero difference must increase the rank of the equality rows,
else it vanishes in every coordinate. Conversely the forbidden kernels
cannot cover the real solution space if each is proper, since the field is infinite. Integer witnesses
with the four parameters in $[-4,4]$ reproduce exactly the $48+43+16+16=123$
triples and each satisfies its listed test. In $S$ the lines $0,2t,t-1,2t$ give
$(0,-1,0)$ then $(0,2,2)$, hence $Y$/$T$ and equal.

\paragraph{Finite travel.}\label{ch:ORDER-CHECK}
Keep chronology for two separated ends. In $S$ use the common axis
through $-c,d$ and in $D$ use the negative product and zero wedge of
the $AB$ and $CD$ offset means. Order $(p,-c,f-d),(q,b,f-d)$ with
$b>0$ in $S$ and $(p,-c,-d),(q,a,b)$ in $D$. Here $p,q$ are independent
strict means of the respective short-edge velocities. Apply the
weak outer inequality initially and one adjacent nonincrease finally.
Lean excludes the separated ends directly
(\go{lean:93}{L93}). Of $6(3+6)2=108$ systems, 92 have canceling nonnegative combinations
with a strict term. The other 16 leave no
interior contact in $D$, so transport the two small spins to one cut.
In $S$ cut after $CD$ while $AB$ is protected or use the isolated $AD$ or $BC$
test of Appendix~\ref{ch:ORDER}.
\paragraph{Axial orders.}
Write $x,u$ and $y,v$ for positions and velocities in increasing position
order at start and finish. The initial order permutes $AB$,$C$,$D$.
In $S$ there are three final orders of $AC$,$B$,$D$ since $AC$ precedes $B$.
In $D$ all six permutations of $CD$,$A$,$B$ occur. Either adjacent velocity test gives
$6(3+6)2=108$ systems. Let $(P_-,P_+),(Q_-,Q_+)$ sort the pairs
$(0,b),(0,-c)$ in $S$ and $(a,b),(-c,-d)$ in $D$.
The ten rows are $\Delta x_i,\Delta y_i$ for $i=1,2$
(forward differences), $p-P_-,P_+-p,q-Q_-,Q_+-q$, all positive,
and $u_3-u_1,v_j-v_{j+1}\ge0$ for one $j\in\{1,2\}$.
In \texttt{order-cases.txt} each nonnegative combination uses a strict
row and vanishes on the six coordinate vectors of $(f,b,c,d,p,q)$ ($f=a$ in $D$), hence identically by linearity.
For $S$ MCD NBD 0 ($M$,$N$ the merged pairs, first comparison),
$b,-q,q-b$ sum to zero. After 92 exclusions, strict order flips give
eight $D$ and four $S$ without crossings, then two $AD$, one $BC$ and one $CD$ in $S$.
In the $BC$ case MCD to NBD gives $0<c<d$ and $0<b<f$. $D$ stays strictly to the right of both $B$ and $C$ by linear interpolation.
The scripts \texttt{check\_order\_certificate.py} and
\texttt{check\_order\_alt.py} check these certificates and give witnesses for the remaining 16
linear systems. They make no claim of dynamical realizability.

In $D$ a zero $AB$ or $CD$ speed is exactly final or initial $T$. Use
Lemma~\ref{aux:slowselectededge}. With a single crowded end orient by $c=0$ and use
Lemma~\ref{aux:onecrowdedend}. In $S$ use the shared case of Lemma~\ref{aux:crowding} for nonzero coincident
outsiders when all offsets are nonzero. For $d=0$ the vector
$m_B b+m_D f$ is antiparallel to $c$ by the two endpoint tests.
Independent rays violate order and opposite rays fail by the
chronological radial sign or reversed outer order. Use Lemma~\ref{aux:commonray}
for a common ray. For $c=0$ outside the passive case $AB$ is fast
and truncation gives $AC$ spin $>c_*W$ at $KH=o(Q)$.
Use the argument for slow arrival in Appendix~\ref{ch:ADJACENT} to force $f=0$.

\paragraph{Ray geometry.} See \go{lean:94}{L94}.
Permute within pairs for $CD$ to make $c=a=0$ or exchange $C$,$D$ for $AD$.
Then $A=C=0,B=-tb_0n,D=(1-t)d_0 n$ by the two endpoint tests,
$b_0,d_0>0$. For $p=m_Bb_0/m_{AB}$ reverse continuation has
$m_Bb_0\ge m_{ABC}d_0$ so $p>d_0$, forward has
$m_Dd_0\ge m_{ACD}b_0$ so $p<b_0<d_0$. Thus Lemma~\ref{aux:adjacentswitch}
bounds $ABC$ spin. For $ACD$ reverse and exchange $B$,$D$ (also $A$,$C$
for $CD$), or for $AC$ use $G=AC,Z=D,Y=B$ on $-n$ at speeds
$d_0,b_0$. No choice of binary enters.

In speed units $W\lesssim H=|C-A|(0)=o(Q)$ by strong separation
and $AB$ width $O(\sqrt W)$. $AC$ speed is $o(1)$, $BD$ dominates $Q+t$
and both spins are $O(\sqrt Q\log^2(2+Q))$. For
$H>\sqrt Q\log^3(2+Q)$ a $BC$ minimum $o(H)$ would align $C$ relative
to $AB$ along $b$ by projection, giving $H\lesssim\sqrt Q\log^2(2+Q)$
by the length bound in \eqref{e:ADJACENT:9}. This supplies the hypotheses of
Proposition~\ref{aux:exclusionwithoneremoteoffset} without a double-end count.

\paragraph{Long travel.}
By Lemma~\ref{aux:forwardcontact} two terminal centers coincide in the limit
(Appendix~\ref{ch:ORDER}), so the final pattern is not $N$. In $S$, $b=0$ leaves passive diameter
$O(R_-)+o(WT)=o(R_+)$. For $b=f\ne0$ apply the shared case of Lemma~\ref{aux:crowding}
if $c,d\ne0$, Lemma~\ref{aux:commonray} if $d=0$, and the argument for slow arrival in Appendix~\ref{ch:ADJACENT} if $c=0$
($D$ recedes at $(1-m_B/m_{ABC})b$). In $D$ exclude $a=b\ne0$ below.
Then exactly one of $a,b$ survives in $D$, while $b\ne0,f=0$ in $S$.
Call the sole fast site $B$. $A$,$C$,$D$ co-move and contain the arrival pair.
For either flight outer order or parallelism and dot sign put
the $AB$ mean ahead of stationary outsiders.

\paragraph{Motion of both pairs.}\label{s:ESCAPING:2} See \go{lean:95}{L95}, \go{lean:96}{L96}, \go{lean:97}{L97}.
For a body pair $r\lesssim L+t$ isolated by $\gtrsim L+t$,
$L\gtrsim W$, $e=|u|^2/2-m/r$ satisfies
$|e'|\lesssim(r+\sqrt r)/(L+t)^3$ while $e^+\le1$. Integration
costs $O(L^{-1}+L^{-3/2})$, center impulse $O(1/L)$, preserving
small fractional widths for separating centers by last crossing.
With binary in $CD$ its diameter $O(Q+t^{2/3})$ transports spin
back for far starts. For $H=|C-G_{AB}|(0)=o(Q)$, alignment along
escape would continue the blocks backwards on scale~$Q$ along
$0,sv n,(-b+sv)n$ to any $s_0<b/v$ by the estimate with $L=H$.
Squared radius increases just before $b/v$, impossible. Otherwise
transport the $CD$ spin to age $Q$ and use Lemma~\ref{aux:projectedtorque}.
With the binary in $AB$ restart at terminal radius $S$ with $AB$ spin
$\gtrsim W$. Bootstrap cross separation $\gtrsim S+t$ and
$f=|B-A|\ge F$. $CD$ uses the pair estimate, energy binds the
binary and backward projection at first fixed $AB$ speed costs
$O(1/F)$. Up to a touch, $f''\ge-C/f^2$ gives $f\lesssim S+t^{2/3}$
by end sizes, so torque $O(1)$ prevents the touch. Linear growth
forever contradicts exceptionality.

\section{Selecting the surviving diagram}\label{ch:SWITCH-COVER}
\begin{proposition}[Single escape]\label{aux:singleescape}
Outside a null set, an exceptional trajectory has a subsequence of switches
with travel ratio $\ell\to\infty$ in the single-escape configuration of Section~\ref{outline}.
\end{proposition}
\begin{proof}
Proved by hand, not machine-checked.
For $AB$ to $AC$ ($S$) subtract $A$, for $AB$ to $CD$ ($D$) the line between
contacts. Start at $(0,0,c,d)$ in $R$ units and end at $(0,b,0,f)$
or $(a,b,0,0)$ respectively. Finite travel uses $R$ at both ends,
velocity the difference in fractional time. For long travel scale
arrival by $WT$ and hold A or $CD$ at rest, so final coordinates give
velocities in $W$ units. The centered wedge vanishes and mass product
is positive for finite travel, nonnegative for long travel.

On infinitely many switches outside the tail list fix labels and take
a travel limit in $(0,\infty]$ since $\ell>\epsilon$.

\begin{center}
\small
\begin{tabular}{@{}llrp{.59\linewidth}@{}}
\toprule
Travel & Edges & Cells & Alternatives and estimates \\
\midrule
Finite & Shared & 48 & Separated or paired ends, passive motion, two rays or slow arrival.\\
Finite & Disjoint & 43 & Separated, one or two crowded ends, or a slow selected edge (Lemma~\ref{aux:slowselectededge}).\\
Long & Shared & 16 & Order, passive, paired, tied and slow tests leave $b\ne0,f=0$.\\
Long & Disjoint & 16 & Order and the exclusion of two moving pairs (Appendix~\ref{ch:COMPARABLE}) leave one of $a,b$ nonzero.\\

\bottomrule
\end{tabular}
\end{center}
Appendix~\ref{ch:COMPARABLE} treats the patterns one by one. For comparison see \go{lean:49}{L49},
\go{lean:50}{L50} and \go{lean:51}{L51}.
Both finite orientations fail by Appendices~\ref{ch:CLUSTERING} and~\ref{ch:COMPARABLE}.
In chronological long travel call the sole fast site $B$. Outer order
(or angular and radial signs for clusters) directs each nonzero offset.
\end{proof}

\section{Spin of the four bodies left behind}\label{ch:ESCAPING}
\begin{lemma}[Spin after escape]\label{aux:spinafterescape}
Outside a Lebesgue null set of initial states, consider any sequence
of late switches in the single-escape configuration of
Section~\ref{outline} on a complete exceptional trajectory. For each sufficiently
large fixed $K$, with constants allowed to depend on $K$, put
$P=ACD$, $Q=RW^2$, $P_0=\log(2+Q)$. Eventually $B$ is a singleton and
$W|J_P|_{\rm phys}\lesssim\sqrt Q\,P_0^2$ throughout physical ages
$[KR/W,2KR/W]$.
\end{lemma}
\begin{proof}
Proved by hand, not machine-checked.
At arrival radius $S$, $B$ recedes radially at speed $\gtrsim W$ and $P$
has diameter $o(S)$ with relative site speeds $o(W)$. Until the first
true departure in $P$ at internal site speed $\ge\delta W$ for small
fixed $\delta$, projection gives error $O(1/(WS))$ on scale $S+Wt$.
Maximizing mass cuts above width $\delta(S+Wt)$ respect gap groups and
binaries, bounding width by $O(\delta(S+Wt))$. No split means linear
growth. For binary $B$ the drift $O(\sqrt r/(S+Wt)^3)$ at width
$r=O(W^{-2})$ preserves energy $\le-cW^2$. Splitting at peak $N$
requires $r\gtrsim N^{-3/2}$, hence $W^2+|\Delta v_B|^2\lesssim N^{3/2}$.
Kinetic splitting and velocity comparison give
$N\lesssim W+|\Delta v_B|\lesssim N^{3/4}$, impossible
(\go{lean:52}{L52}). Thus $B$ remains binary. At fast departure
weak separation keeps the three singles $\gtrsim N^{-3/2}$ apart.
Their intrinsic energy stays $o(W^2)$ by total energy and block drift,
so recession and kinetic splitting give $W\lesssim N\lesssim W+N^{3/4}$.
Their speeds relative to $P$ are $o(W)$, contradicting $\delta W$
(\go{lean:53}{L53}).

In new radius and peak units use the pair frame with velocities
$w,-jw$ ($j$ the mass ratio), third site data $O(\delta)$ and
spectator data $x,v$ with $x\cdot v\gtrsim W/N$. Contact with $B$
after normalized time $L\gtrsim1$ would identify $v+x/L$ with
$0,w$ or $-jw$ up to small errors. The merged radial products
would all be positive, so the free lines of the three centers would separate
linearly and the time would be coasting, contrary to
Lemma~\ref{aux:forwardcontact}.
Internal contact keeps $B$ separated. Unbounded $L$ would give three
distinct terminal velocities. The formal
\go{lean:54}{L54} applies the estimate. \go{lean:55}{L55} uses a solo flight with directions
and cleared cuts. From a fast end of radius $E$ bin internal diameter
times $N^2$ by $J$. Both true spins allow $O(\sqrt N)$ in scaled
units, so the two cuts cost $CE/J^2$.

Beyond time $CJ$ the departing site and spectator distances
dominate scaled time $t$, so arriving length $r$ satisfies
$r''\ge-C'/r^2$, $r\lesssim J+t^{2/3}$ by the two ends.
Thus $\int_{CJ}^\infty Cr/t^2\,dt=O(1)$ as a majorant. Sum above
$J=\sqrt E\log^2(2+EN)$, with $N\lesssim J$ by strong separation.
Outside a null set, eventually $N\le E$ and this end has diameter at most
a constant times $d=\sqrt E\,W^{-2}\log^2(2+E)$.

\paragraph{Transport.}
From any point of the claimed arc to that end, $h\asymp E/W$ and
the separation dominates $R+Wt$. Two-end interpolation
uses the largest normalized cut moment
$\|\sum_{i\in A}m_i(x_i-Q)\|/\sqrt{m_A(1-m_A/m)}$, $m$ the block mass.
Strict concavity of the denominator in $m_A$ separates opposite
sides by a fixed fraction of the maximum (move one body across
the maximizing cut). Thus the winning branch has $f''\ge-C/f^2$.
Comparing at a maximum of excess with a chord plus a large multiple
of $\min(t,h-t)^{2/3}$ (\go{lean:56}{L56}) gives diameter
$O(R(1-t/h)+dt/h+\min(t,h-t)^{2/3})$. Integrate its square
against $(R+Wt)^{-3}$ to get torque cost
$O(W^{-1}(1+(d/E)^2\log(2+E/R))+W^{-7/3}R^{-2/3})$.
\phantomsection\label{blockBound}\emph{Isolated block bound.}
At the smaller end use $L=\min(R,d)$ and a window of length
$\tau=\min(L^{3/2},hL/\max(R,d))$. Diameter is $O(L)$ and external
distances dominate $L$. The isolated block bound
$|J|\lesssim L^2/\tau+\sqrt L$ follows by maximizing a weighted
sum of projected inertias minus a quadratic time penalty
(\go{lean:57}{L57} for the weighted kinetic bounds). For interpolation and transport see \go{lean:58}{L58}, \go{lean:59}{L59}, \go{lean:60}{L60}. At resolution $r_j=La^{4j}$ maximize
$\|\pi_P x\|^2+A^{n-|P|}r_j^2$ over partitions of the $n$ bodies.
For large $A$, small $a$, merging shows separation at least $r_j$,
so winners refine. The force term in the second derivative of
half the projected inertia costs $O(1/r_j)$.
Weights $a^{6j}$ give a summable second derivative error at the
common interior maximum. Telescope the projected spins there,
using position increments $O(r_j)$ and the resulting weighted
velocity bound, then integrate exterior torque.
Thus $|J_P|_{\rm phys}\lesssim 1+\sqrt L+RWd/E$, which proves
the claim since $E\gtrsim R$. This controls the union even when
individual wedges cancel.
\end{proof}

\section{One remote offset}\label{ch:TERMINAL}
We use speed units and put $P=\log(2+Q)$, $M=\sqrt QP^3$. The two selected
edges of a switch are labeled in chronological order before a time orientation
is chosen. We then call the selected edge at the oriented start $AB$.
\begin{proposition}[Exclusion with one remote offset]\label{aux:exclusionwithoneremoteoffset}
Consider a sequence of switches on a complete exceptional trajectory, each in
either time orientation, with fixed site labels. Suppose that their chronologically earlier
endpoints and their peaks $W$ tend to infinity. The travel may stay finite.
Let $T$ be the duration. Assume the following.
\begin{enumerate}[label=(\alph*)]
\item At the oriented start $|B-A|(0)=O(F)$, $|C-A|(0)\asymp H$ with
  $W\lesssim H=o(Q)$, and $D$ is remote at scale $Q$.
\item Throughout, $|B'-A'|\gtrsim1$, $|C'-A'|=o(1)$ and $|D-B|\gtrsim Q+t$.
\item $T\gtrsim Q$, and some pair in $A$,$C$,$D$ has distance $O(F)$ at $T$.
\item The spin of $ABC$ at time $0$ is $O(M)$. The spin of $ACD$ is $O(M)$ at some
  time $t_m\in[0,T]$ with $t_m\asymp Q$.
\item If $H>M$, then $\min|B-C|\gtrsim H$ over the switch.
\end{enumerate}
Outside a null set of initial states there is no such sequence.
\end{proposition}
\begin{proof}
Proved by hand, not machine-checked.
In the single-escape configuration with $D$ the only remote site, these
assumptions follow from the ray condition, Lemma~\ref{aux:spinafterescape} and
Lemma~\ref{aux:adjacentswitch} backwards at $AB$ with zero slow speed. In particular
a $BC$ approach to $o(H)$ gives $H=O(\sqrt QP^2)$.
Indeed put $Z=G_{AB}$, $G=C$ and take $e$ towards $D$ in the
limiting picture. In physical units $y=|Z-G|(0)\asymp H/W^2$ and
$|B-Z|(0)=O(F/W^2)=o(y)$ since $W\lesssim H$ and $H\to\infty$.
The departing $B$ has strictly negative limiting velocity along $e$
relative to $C$. The velocity oscillation estimate keeps this
projection bounded above by $-cW$ up to any such pass. Thus the
direction test there applies to the actual initial offset.

\paragraph{Rate at an ordinary cut.}\label{s:TERMINAL:2} See \go{lean:61}{L61}.
Put $x=B-A$, $z=C-A$, $v=z'$, $a=m_C/m_{AC}$, $r=x-az$,
$y=D-G_{AC}$. At ages $[\kappa H,2\kappa H]$ for sufficiently small
fixed $\kappa$, projection and $AB$ torque give
$|x|,|z|\asymp H$, $|y|\asymp Q$, $x'=kx+d_1$,
$k\asymp1/H$, $|d_1|\lesssim F/H$. Suppose
\[
 y'=-ly+\mathcal B+e,\quad |l|\lesssim1/Q,\quad
 |\mathcal B|\lesssim1/H,\quad |e|\le E=o(1).
\]
Allow a finite list of corrections from local data including the
binary, independent of $y,y',k,l$ at the fixed state. With upper bounds
$w_*,S_*$ on $|v|,|z\wedge v|$ respectively, $S_*\gtrsim1$,
and $x$ restricted to an angular cap of radius $\rho\le1$ fixed by
$z,v$ (or unrestricted for $\rho=1$), the rate is at most
\[
                 C W^{-8}Q H E^4 w_* S_*\rho.
\]
Indeed thicken $Hk,Ql$ and the full error balls, dividing by the
available parameter widths $F/H,E$. Complete the exterior angular
wedge with the kinetic matrix $(\begin{smallmatrix}\alpha&\gamma\\
\gamma&\beta\end{smallmatrix})$ of $r,y$,
$\operatorname{diag}(m_B,m_D)-(m_B,m_D)^t(m_B,m_D)/M_{\rm tot}$.
Before restoring $\mathcal B$
the residual is
$\mu_{AC}z\wedge v+(\alpha\beta-\gamma^2)
(d_1+a(kz-v))\wedge e/(\gamma(k+l))$.
The correction moves translations and residual by $O(1)$, as
$k+l\asymp1/H$. The first translation is $o(H)$, the second $O(H)$,
and at fixed errors and $z,v$ their variations depend only on $x$.
The tube bound costs $O(W^7Q^{-4}\rho)$ times the inverse cube
with floor $W$. At $|z_i|\gtrsim H$ the four residual rows containing
$i$ have diagonal coefficients $\mu_{AC}z_i+O(H|e|)$ in the
remaining velocities. Integrating costs $O(w_* S_*/H^4)$.
Multiply by $W^{-17}H^9Q^5(F/H)^4 E^4$.
No derivative of the correction is used.

\paragraph{Large $H>M$.}\label{s:TERMINAL:3} See \go{lean:62}{L62}, \go{lean:63}{L63}, \go{lean:64}{L64}.
Transport both union bounds to the arc, paying $O(Q/H)$ for $B$.
With $S=|z\wedge v|$, the two unions and total angular equation give
\[
 |r\wedge r'|+|y\wedge y'|+|r\wedge y'+y\wedge r'|\lesssim M+S.
\]
Use $\mathcal B=0$, $E=C(M+S)/Q$. Normal to $y$ put
$\theta=|v_\perp|$, $w=|v|$. The cross row controls
$((k+l)x-a(v+lz))_\perp$ to $O(E+F/H)$. Expand the first wedge,
resolve $v$ along $y$ and absorb the $H|l|+w=o(1)$ terms. Then
\[
 |x_\perp|+|z_\perp|\lesssim M+S+H\theta,\qquad
 S\lesssim H\theta+o(1)(M+S).
\]
If $S/M\to\infty$, both distant wedges are $\gtrsim Q\theta$,
since their leading terms are nonzero fixed multiples of $y\wedge v$
with $O(H\theta)$ errors. Line integration costs
$O(1/S+1/(Q\theta)+1/H)=o(S/H)$ as $S^2/H\to\infty$.
Lemma~\ref{aux:clearanceinflight} keeps all three lengths above
the endpoint scale. Thus $S\lesssim M$ and resolving $v$ along $z$
gives $H\theta+|x_\perp|+|z_\perp|\lesssim M$.

Use the cap $CM/H$ about $\pm z$ to get rate
$O(P^{C}W^{-8}Q^{-1/2}w_* S_*)$ with floors $Q^{-2},1$.
Write $B_0=Q^{10^{-9}}$. Discard bins with the expression without
logs below $B_0^{-1}$. Then
$W\le B_0,\ w\ge B_0^{-2},\ S\ge\sqrt Q B_0^{-2}$ eventually.
If $H\le Q/B_0^{16}$, the same distance test excludes
$\theta\ge B_0^4/\sqrt Q$ since $S/H\ge B_0^{14}/\sqrt Q$.
In this range of $H$ we thus have $\theta<B_0^4/\sqrt Q$.
The cross row gives $|x_\perp|/H\lesssim B_0^4/\sqrt Q$,
hence a cap $CB_0^6/\sqrt Q$ about
$\pm v$ gaining $O(B_0^{-10})$, summable.

For $H>Q/B_0^{16}$ change axis to $Y=G_{CD}-G_{AB}$ at cost
$O(M/Q)$ in angle. With $X=x,Z=D-C$ the transverse positions
are $O(M)$, velocities $O(M/H)$, where
$M/H\lesssim B_0^{17}/\sqrt Q$. $AB$ aim and the four total angular
rows along $Y$ give errors $O(F/H)$ and $O(W/Q)$ respectively in
the final box \eqref{e:LONG-MINORS:1}, with $K=B_0^{1000}$.
The pivot holds because $|Y|\asymp Q$, $|X_\parallel|\asymp H$,
$X'_\parallel/X_\parallel\asymp1/H$ and $Q/H\to\infty$.
Here is the simultaneous choice for $H>M$. On the whole admitted
arc of ages $h\in[\kappa H,2\kappa H]$ the earlier summable tests
with time denominator of order $H$ remove a fraction $o(1)$ by
\eqref{e:COUNTING:3}. The preceding estimates apply to an arbitrary
sequence of remaining cuts. The small-$H$ alternative would put
these cuts in the discarded narrow cap. Thus $H>Q/B_0^{16}\ge Q/K$,
and \eqref{e:LONG-MINORS:1} holds uniformly on the remainder. Indeed failure of a
uniform bound would give a sequence violating it by unbounded
factors, to which the same subsequence argument applies.

From any such cut let $0\le t\le T-h$. Projection on the initial
relative velocity gives $|B-A|(h+t)\gtrsim h+t$ by the oscillation
bound and the $O(F)$ starting error. Since
$|C-A|(h+t)\le O(H)+o(1)(h+t)$, the same lower bound holds for
$|B-C|$ beyond a sufficiently large multiple of $H$, and before that
we have the assumed minimum. With the $D$ bound this gives clearance
$\gtrsim Q/K+t$ for all three distances. The last test has time
denominator $Q/K\le H$ on this very arc, so we can also avoid it
at the same cut, keeping $T-h$ as the remaining duration.
Compare \go{lean:65}{L65} for a complete series with $H=o(Q)$ and a wide arc above the envelope. For $H\le M$ the two counts
in Appendix~\ref{ch:POWERS} suffice without this box.
\end{proof}

\section{The two power estimates for one remote offset}\label{ch:POWERS}
We return to the case of one remote offset and use the notation in Appendix~\ref{ch:TERMINAL}.
The first estimate controls the rate at the initial passage. The
second uses a later observation. We compare their powers at the end
of this appendix, where all the alternatives are explicit.
\paragraph{Small and intermediate $H$.}\label{s:TERMINAL:4} See \go{lean:113}{L113}, \go{lean:114}{L114}, \go{lean:115}{L115}, \go{lean:116}{L116}.

For $H\le M,L=\sqrt Q$ take the ordinary cut of Appendix~\ref{ch:TERMINAL}
itself as reference with $G_0=H$ if $BC$ stays $\gtrsim H$ away.
Otherwise at a minimum of bin $G_0=o(H)$ use the right edge of
$[-cH,cH]$. On the doubled window A distances to $B$,$C$ are
$\asymp H$, $D$ remote and $BC$ distance $\asymp G_0+|t|$ by projection.
Either reference is before $KH$ with subsequent $B$ distances
dominating $H$ plus elapsed time. There set
\[
 U=\max(H^{-1/2},|v|),\qquad S_0=P+|z\wedge v|,\qquad
 B_*=\max\left(L^{-1/3},\, L^{-1}
                   \max_{0\le t\le K H+2L}|z(t)|\right),
\]
with the maximum measured from departure. Through $KH+4L$ the $AC$
wedge varies by $O(P)$ by torque, $ABC$ spin is $O(H)$ by isolation,
and at time $t$ from the reference $ACD$ spin is $O(M+Q/(H+t))$
by transport from $t_m$. Write $h,g,a,s,b$ for limiting logarithms
to base $Q$ of $H,G_0,U,S_0,B_*$ respectively. Then
\begin{equation}
 0\le g\le h\le1/2,\qquad -h/2\le a\le0,\qquad
          0\le s\le h+a,\qquad -1/6\le b\le0.                \label{e:TERMINAL:12}
\end{equation}
On the ordinary arc the first four powers are common by the
$O(1/H)$ velocity and $O(1)$ wedge variations. The fifth is fixed
by construction. At $h=0$ only the late count is needed.

\paragraph{Remote velocity.}
At age $L$ from reference the spins give $y'=-l_0 y+O(M/Q)$,
$|l_0|\lesssim1/Q$. For $t$ since cut, cancellation at the $AC$ center
and Prediction \eqref{e:PREDICTION:1}--\eqref{e:PREDICTION:2}
give $y(t)-ty'(t)=y(0)+O(P)$, hence replace $l_0,y$ by
$l=l_0/(1+l_0t),y(0)$. At $BC$ minimum take $u=C-B,p=u'$,
$\theta=m_C/m_{BC}$. Prediction
\eqref{e:PREDICTION:11}--\eqref{e:PREDICTION:12} with
$T=L,B_*$ gives $B$ increment $-\theta(p_+-p)$ (zero on ordinary
arc) plus $\mathcal C=O(1/H)$ and error of upper power (including $M/Q$)
\begin{equation}
 d=\begin{cases}
   \max(-1/2,-2h,2a-h-s),&s+a>0,\\
   \max(-1/2,-2h,5(a-h)/3,2b+a-h),&s+a\le0.
 \end{cases}                                                   \label{e:TERMINAL:13}
\end{equation}
In row one (\go{lean:117}{L117}) $US_0$ grows by a power, $U=|v|_{\rm ref}\gg H^{-1/2}$
and spin stays comparable to $S_0$ as required by
\eqref{e:PREDICTION:12}. Also
\begin{equation}
           s+a>0,\quad h<.35,\quad a>-.13\quad\Longrightarrow\quad b=a.    \label{e:TERMINAL:14}
\end{equation}
Indeed $LU\gg H,U\gg L^{-1/3}$ by powers and projection costs
$O(1/S_0)=o(U)$ through $KH+2L$. $D$ and $ABC$ impulses are
$O((H+L)/Q^2)$, so add $m_B/m_{AC}$ times the isolated increment
to cut $y'$ for $y'_*$ in the equation for $y'$ at an ordinary cut (Appendix~\ref{ch:TERMINAL}).
Take $\mathcal B=-m_B\mathcal C/m_{AC}$, $E=Q^{d+o(1)},d\le-h$.
Only the error bin uses future data.

\paragraph{High spin.}
At either reference project normally to $y$. If $s>h/2,h>0$,
\begin{equation}
 |v_\perp|+|x'_\perp|+|(C-B)'_\perp|\lesssim H^{-1/2}.          \label{e:TERMINAL:15}
\end{equation}
Indeed the cap test at the end of Appendix~\ref{ch:FLIGHT} excludes $|v_\perp|\ge H^{-1/2}$
since $S=|z\wedge v|\gg\sqrt H$ by powers.

For the remaining terms expand the $O(H)$ wedge of
$D-G_{ABC}=y-(m_B/m_{ABC})r$. Since $|r|=O(H)$ and
$|y\wedge y'|\lesssim M+Q/H$, we get $|r'_\perp|\lesssim M/Q+1/H$.
Use $x'=r'+(m_C/m_{AC})v$.

\paragraph{Early rate.}
Put \(\bar s=\min(s,h/2)\). At \(h>0\) the upper rate is
\begin{equation}
             W^{-8}Q^{\,1+g+\bar s+a+4d+o(1)}.                \label{e:TERMINAL:16}
\end{equation}
Apply the rate at an ordinary cut with $w_*=U,\ S_*=S_0$
up to constants, without a cap for $s\le h/2$. Otherwise
\eqref{e:TERMINAL:15} places $x$ in a double cone about $v$
of width $\rho=O(1/(\sqrt H U))$ so $\rho S_0\lesssim\sqrt H$.
At a $BC$ minimum coarea costs $O(G_0^4)$ since $u\cdot p/|p|$
has unit position gradient and flow derivative $|p|+O(1/G_0)\asymp1$.
Fix $u,p$ and the binary data. Put
\[
 X=A-G_{BC},\qquad Y=D-G_{BC},\qquad
 \xi=m_A/m_{AC},\qquad \zeta=(1-\xi)(1-\theta).
\]
Then \(z=(1-\theta)u-X,\ y=Y-\xi X-\zeta u\).
The initial short edge gives
\[
 X'=kX+d_1,\qquad d_1=\theta(ku-p_-)+d_{10},
 \qquad k\asymp1/H,\quad |d_{10}|\lesssim (F+P)/H.
\]
Transport the $O(F)$ $AB$ wedge to the left edge and transfer its
positive radial slope by Prediction with $k=k_0/(1+bk_0)$.

The other velocity equation is
\[
 Y'=-lY+\xi(k+l)X+\xi d_1+e_1,\qquad
 e_1=\zeta(p_++l u)+\mathcal B+e,\qquad |e|\lesssim E.
\]
Since $y'_*=Y'-\xi X'-\zeta p_+$, triangular averaging in $Hk,Ql$
at actual $X'$ fixes the correction, costing $O_P((F/H)^4 E^4)$.
For $v_*=(1-\theta)p_+-X'$ velocity and intercept errors $O(1/H),O(P)$
give $|v_*|\lesssim U,|z\wedge v_*|\lesssim S_0$.
Require $|p_\pm-p|\lesssim1/G_0,|v_*|=o(1)$ on trials. At fixed
$k,d_{10}$ the $X$ diameter is $O(HU)$ and radius $O(R_*)$,
$R_*=Q^{\bar s+o(1)}$. Indeed $v_*-kz=p+o(1)$ is fixed, giving
radius $O(S_0)$, and above $s=h/2$ \eqref{e:TERMINAL:15}
gives radius $O(\sqrt H)$ about the translated $p_+$ line.

In the wedge at an ordinary cut replace $B$ by $A$ and write
$g_1=\gamma+\xi\beta=m_Dm_A m_B/(M_{\rm tot} m_{AC})>0$. Complete to
$-g_1(k+l)\widetilde X\wedge\widetilde Y+Z$ with
\begin{equation}
 \begin{aligned}
 \widetilde X&=X+(g_1d_1+\beta e_1)/(g_1(k+l)),\\
 \widetilde Y&=Y-\frac{(\alpha+\xi\gamma)d_1+\gamma e_1}{g_1(k+l)},\\
 Z&=\frac{m_Bm_C}{m_{BC}}u\wedge p+
        \frac{\alpha\beta-\gamma^2}{g_1(k+l)}d_1\wedge e_1.
 \end{aligned}                                                   \label{e:TERMINAL:17}
\end{equation}
Here $(\alpha\beta-\gamma^2)/g_1=m_{BC}m_{AC}/m_B$.
Since $kX=p+o(1)$ we have $k\widetilde X=(1+m_C/m_A)p+o(1)$.
The correction affects all three entries by $O(1)$ independently of $Y$.
Integrating $Y$ first saves $(W/Q)^4$. For $g>h/2$ substitution gives
uncorrected residual $m_C u\wedge p+O(1+H/G_0+F+P+HE)$ with
error $o(G_0)$. Apply \eqref{e:TUBES:b}
for relative $X$ cost $O(U(R_*/H)(W/G_0)^3)$. Otherwise take
the whole tube $O(U(R_*/H)^4)$. Multiply either by
\[
          C_P W^{-17}G_0^4 H^5 Q^5(F/H)^4 E^4 (W/Q)^4.
\]
The first product gives \eqref{e:TERMINAL:16}. The second has extra factor
\((G_0 R_*/(WH))^3\), of nonpositive limiting power since
\(g+\bar s\le h\) in that case.

At $j=|u|\asymp H^{1/2}$ the signed jump of Prediction
\eqref{e:PREDICTION:2a} gives coefficient
$m_C-2m_C^2/((k+l)|p|j^2)$ on $u\wedge p$ in
\eqref{e:TERMINAL:17} up to additive wedge error $O(1+F+P+HE)$.
Thus even algebraically one cannot count on avoiding cancellation.

\paragraph{Second comparison.}\label{s:TERMINAL:5} See \go{lean:118}{L118}, \go{lean:119}{L119}.
If $h<.2$ or $h<.35,b>-.14$, another arc of duration comparable
to $L$ has rate power at most
\begin{equation}
          \min(-1+4h+s-b,\ -5/2+4h+4s-10b).                    \label{e:TERMINAL:18}
\end{equation}
At $b=-1/6$ take ages $[L/3,2L/3]$ from reference.
Then $f=|z|\le Q^{1/3+o(1)}$, $|f'|\lesssim f^{-1/2}+Q^{-1/6+o(1)}$
since by $f''\ge-C/f^2$ larger speed retains half in the increasing
direction for order $L$. Otherwise $H+L^{2/3}=o(LB_*)$. After the
last half-maximum crossing $f'$ reaches $cB_*$ and loses at most
$O(1/(LB_*^2))=o(B_*)$ since $B$ distances dominate $f$. Thus the
maximum is at $t_0=KH+2L$ from departure. Write
$U_*=|v(t_0)|\gtrsim B_*$ of power $b'\ge b$. Velocity changes
by $o(B_*)$ through $t_0+2L$, giving $f\asymp LU_*,f'\asymp U_*$
on the last $L$. The angle of $v$ to the unoriented $y$ axis is at most
\begin{equation}
                         Q^{-1/2-3b'+o(1)}                    \label{e:TERMINAL:19}
\end{equation}
Indeed $|y'_\perp|\lesssim M/Q$, $|z_\perp|\lesssim L\vartheta+(H+P)/U_*$
for $\vartheta=|v_\perp|$. At $\vartheta\ge Q^\delta/(LU_*^2)$,
$\delta>0$ fixed, both wedges involving $D$ dominate $Q\vartheta\gg M+|z_\perp|$.
The outward case of Lemma~\ref{aux:clearanceinflight} costs
$O(1/(Q\vartheta)+1/(LU_*^2)+1/L)=o(\vartheta)$,
with floors $Q\vartheta,LU_*\gg F$ by powers.

On either arc $X=B-G_{AC},y$ have lengths of orders $L$,$Q$ and
wedges $O(H+P),O(M)$ by $ABC$ and $ACD$ spin minus $AC$ spin. Put
\[
     X'=kX+d_2,\qquad y'=-ly+e_2,\qquad
     k\asymp L^{-1},\quad |l|\lesssim Q^{-1},\qquad
     |d_2|\lesssim (H+P)/L,\quad |e_2|\lesssim M/Q.
\]
Fast projection gives positivity since $H=o(L)$.
The completion at an ordinary cut translates $y,X$ by
$o(Q),o(L)$, leaving $AC$ spin plus $O(L|d_2||e_2|)=O(1)$.
Take $y$ first in \eqref{e:TUBES:b}. $X$ costs $(W/Q)^4$, residual
$O(W^3/\max(W,|z\wedge v|)^3)$. Outward, intersect with
\eqref{e:TERMINAL:19} or use the cap alone, gaining power
$\min(r_*,4r_*+3s)$ for $r_*=-1/2-3b'$ since $|z\wedge v|\lesssim S_0$.
In \eqref{e:TUBES:c} transverse velocities with inverse cube
cost $O(S_0/f^4)$ canceling the Jacobian. The $f,f'$ integral
costs $Q^{1/6+o(1)}$ at the boundary (no cap) or
$Q^{1/2+2b'+o(1)}$ outward. Before $AC$ integration and cap the rate is
\[
  C W^{-17} L^4 Q^5
     \left(\frac{(H+P)M}{LQ}\right)^4 W^7 Q^{-4}
           \lesssim_P W^{-10} Q^{-1} H^4.
\]
Thus at \(b=-1/6\) the upper power is at most
\(-5/6+4h+s\), the smaller entry of \eqref{e:TERMINAL:18} there. In the
outward case it is at most
\(-1/2+4h+s+2b'+\min(r_*,4r_*+3s)\), which implies \eqref{e:TERMINAL:18}
since \(b'\ge b\).

\paragraph{Closing the powers.}\label{s:TERMINAL:6} See \go{lean:120}{L120}, \go{lean:121}{L121}.
Allow $\epsilon=.001$ in each upper bound of
\eqref{e:TERMINAL:12} on $h,g,s,a,b$, with $s\ge-\epsilon$,
$b\ge-1/6-\epsilon$. Allow $\epsilon$ each on $\bar s$, the chosen
term $d_0$ of \eqref{e:TERMINAL:13} and each rate
\eqref{e:TERMINAL:16}, \eqref{e:TERMINAL:18}.
For the last two low-product terms require $s+a\le\epsilon$,
for $2a-h-s$ require $b\ge a-\epsilon$ when $h<.35,a>-.13$
by \eqref{e:TERMINAL:14}. At $h\le.1$ the first late bound
is below $-.01$. Otherwise failure to beat $-.01$ gives
with $I=1.01+7\epsilon=1.017$
\begin{equation}
            0\le I+h+\min(s,h/2)+a+4d_0.                    \label{e:TERMINAL:20}
\end{equation}
Where \eqref{e:TERMINAL:18} applies, failure gives
\begin{equation}
         4h+s\ge.989+b,\qquad 4h+4s\ge 2.489+10b.            \label{e:TERMINAL:21}
\end{equation}

Here is the elimination in the order of the five errors.
For $-1/2$ the right side of \eqref{e:TERMINAL:20} is at most $I-2+3h/2+a<0$.
For $-2h$, $6.5h\le I+a$ gives $h<.157$, hence
$4h+s\le5h+.002<.989+b$.
For $2a-h-s$, $3h+3s\le I+9a$ forces $h<.35$, $a>-.13$,
$b\ge a-\epsilon>-.14$. Thus \eqref{e:TERMINAL:21} yields
$2.479+10a\le4h+4s\le4I/3+12a$, impossible.
For $5(a-h)/3$, $17h\le3I+3s+23a\le3I+.023-20s$ gives
$h<.2$ and $4h+s<.73$, contradicting \eqref{e:TERMINAL:21}.
Finally $2b+a-h$ gives $3h\le I+.005-4s+8b$, hence $h<.35$ and
$b>-.14$. Then $2.489+10b\le4h+4s\le4(I+.006)/3+(32/3)b$,
again impossible.

The 22 \hyperref[tests]{finite checks} in \texttt{check\_terminal\_cover.py} contradict
\eqref{e:TERMINAL:20}--\eqref{e:TERMINAL:21} by nonnegative
combinations yielding a negative constant.
One low-$h$ test and three late options (split error three by
\eqref{e:TERMINAL:14}) give $1+3(1+1+3+1+1)$ tests.

\paragraph{The 22 systems.}
The script pairs all lower and upper bounds
exactly until a negative constant is required nonnegative in each of
the 22 systems (slack $1/1000$, margin $1/100$). For instance $h\le.1$
gives $s\le.102$, $b\ge-1/6-.001$, so $4h+s-b<.67$ contradicts
the required $.989$ lower bound.

Discard null sets first for each rational saving and enlargement,
then select on separate arcs with common powers or fixed minima.
At $s+a=0$ use row two, at $b=-1/6$ test late only for $h<.2$,
at $g=h/2$ take the whole tube and at $s=h/2$ omit the cap.
Fixed slack absorbs narrow-bin losses (Appendix~\ref{ch:COUNTING}).
Lean uses separate slack. See \go{lean:122}{L122},
\go{lean:123}{L123}, \go{lean:124}{L124},
\go{lean:125}{L125}.

\section{Two remote offsets}\label{ch:LONG-SEPARATED}
Use speed units with $P=\log(2+Q)$, $M=\sqrt QP^3$ and $B_0=Q^{10^{-9}}$. Put $M_-=\sqrt QW^{-1}P^2$.
\begin{proposition}[Exclusion with two remote offsets]\label{aux:exclusionwithtworemoteoffsets}
Outside a null set of initial states no complete exceptional trajectory has a
sequence of chronological switches, with starting times tending to infinity and
$\ell\to\infty$, in the single-escape configuration of Section~\ref{outline} with both
$C$ and $D$ remote from $AB$. The limiting positions of $C$ and $D$ may coincide.
\end{proposition}
\begin{proof}
Proved by hand, not machine-checked.
We obtain the bounds \eqref{e:LONG-MINORS:1} from the preceding contact and then
apply Proposition~\ref{aux:fourrowexclusion}.
Use \go{lean:66}{L66} for the fast singleton with clearance,
then \go{lean:67}{L67} and \go{lean:68}{L68} with compatible
bins and arrival. See \go{lean:69}{L69}, \go{lean:70}{L70}.

\paragraph{Contact before departure.}
Trace $G$ ($AB$) back over the $O(Q)$ gap to formation from $U$,$V$ at
peak $N\gtrsim W$. A triple must be $G$ since $B$ is single. For two
singles the positive energy test costs
$O(1/h+1/(Wh^{3/2}))=o(W^2)$ to $\delta h/W$ at minimum physical
center distance $h\gtrsim1/W$. Curvature $\gtrsim W^2$ of half squared
length and width $o(h)$ force duration $o(h/W)$, reverse splitting
and $N\lesssim W+N^{3/4}$. $CD$ co-move. Local, slow or
two-pair tests (Appendix~\ref{ch:COMPARABLE}) exclude $CD$ to $UV$
(long travel forces slow $UV$). The initial edge cannot be $UV$ itself,
so it is $UC$, $UD$, $VC$ or $VD$. By exchanging the labels within
$UV$ and within $CD$ we may take $UC$ to $UV$. Let $a$ be the true end
at $UV$ if that edge is fast and at $UC$ otherwise.
We claim that on a further subsequence $W,\operatorname{diam}(G\cup C)(a)\lesssim M_-$.
We prove this next.
For local travel use the two cuts in Appendix~\ref{ch:TAIL}. Otherwise in predecessor units
the limiting positions are $0,tb,(1-t/\tau)c,d+tb$ in order
$U,C,V,D$, allowing $1/\tau=0$. Their limiting velocities are
$0,b,-c/\tau,b$. If $b=0$ and $c/\tau=0$, all four agree, hence vanish by
centering, contrary to peak normalization and the switch velocity bound.
This excludes $b=c=0$ and also, for long travel ($1/\tau=0$), $b=0$ with
$c\ne0$. So $b\ne0$ or $c/\tau\ne0$. For $b,c\ne0$,
$d=0$ gives the configuration of Lemma~\ref{aux:commonray} by angular and radial signs.
If $d=c$ then $b+c/\tau=0$ violates the radial sign. The only possible
interior meetings are CV along $b$ or UD on the opposite ray.
For distinct $0,c,d$ strict outer order with $b=1$ gives $d>c$
if $c>0$, $-c/\tau<1$ if $c<0<d$, and $c<d$, $-c/\tau<m_C/m_{UC}$
if both negative. Thus $D-V>0$. In the count before
\eqref{e:ORDER:5} in Appendix~\ref{ch:ORDER}, substitute $U,C,V,D$
for $A,B,C,D$. The initial pair $UC$ stays separated from $V,D$ and
the final pair $UV$ from $C,D$ on their respective intervals up to an
overlap or an isolated $UD$ or $CV$ pass.
If $b=0$, then $c/\tau\ne0$, so $UV$ is fast and we count backwards from $UV$.
If $c=0$, then $b\ne0$, so $UC$ is fast and we count forwards from $UC$. Beyond
a large multiple of initial active length, linear separation of the
departing site and $D$ from the arriving pair transports aim at cost
$O(1)$ by the fast split radial bound. Third distance $J$ in predecessor
units satisfies $N\lesssim J\lesssim\sqrt{S_*}\log^2(2+S_*)$ at
physical radius $S_*\lesssim Q/W^2$. Convert by $(W/N)^2$.
Two singles now contradict separation from $C$ across the short gap.

Departure occurs a time $\asymp Q$ after $a$. If $a$ is at $UC$,
the $UV$ relative speed is $o(N)$ in physical units by the choice of
$a$ on the subsequence. Here $N=O(W)$. Indeed the three centers
$G,C,D$ have mass speed at most $W$ at departure. On the intervening
gap their peak $S$ satisfies $S\le W+O(S^{5/6})$ by
Lemma~\ref{aux:velocitycontrolandrecurrence}(iii). At formation of $G$
the four-site speed differs from this three-center speed by at most
a constant times the $UV$ relative speed, by the mass norm identity.
Thus $N\le S+o(N)+O(N^{5/6})$ by part (ii), proving the comparison.
Consequently $UV$ is slow also in $W$ units in this case.
Using the switch and gap width estimates gives $G$ width
$O(M_-)+o(1)t$. Distances to $C$,$D$ dominate $t$ for $t\ge C_0M_-$
by fast projection. For $D$ project $Q_{GC}-D$ along its derivative of
norm bounded below. Wedge and negative radial product cost $O(M_-)$
since even for large $N/W$ the short UV internal term is $O(W/\sqrt N)$.

\paragraph{Joint count.}
At ages $b\in[\kappa Q,2\kappa Q]$ from the $AB$ departure,
with $\kappa$ fixed sufficiently small, set $X=B-A=rn$, $X'=sn+e$, $e\perp n$, $t_0=r/s$,
$Y=G_{CD}-G$, $g=Y'$, $Z=D-C$, $p=Z'$,
$y=Y-t_0g$, $u=g+\beta X'$, $\beta=m_B/m_{AB}$.
Here $r,|y|\asymp Q$, $s\asymp1$, $|e|\lesssim F/Q$, $u,p=o(1)$.
Project normal to $y$ and bin
$L,E,S,w$ for $|Z|,|Z_\perp|,|Z\wedge p|,|p|$. Total and active
spin give
\[
 |Z_\perp\wedge p_\perp|\asymp W,\quad S\gtrsim W,\quad
 Q(|g_\perp|+|u_\perp|)\lesssim M+S.
\]
Indeed the rows are $\mu_Y y\wedge g+\nu Z\wedge p=O(W)$ and
$\mu_x y\wedge u+\nu Z\wedge p=O(M)$ with reduced masses for $Y$,
$G_{CD}-A$ and $CD$. Terms omitted from the first cost $O(F)$,
so projection loses only a simple tensor from the rank test.
At fixed $y,Z,p,u,r,s$ the first restricts $n$ to caps $CW/Q$.
The $e$ and $u$ disks have radii $CF/Q,CM/Q$. Imposing a wedge bound
$J\ge F$ for $AC$ or $AD$ allows radius $CJ/Q$ in $u$ by using
$(y+d(Z-t_0p)-\beta t_0 e)\wedge(u+dp)$ with
$d=-\gamma,1-\gamma$, $\gamma=m_D/m_{CD}$.
The $Z$ box costs $O(LE^4)$ and $p$ costs $O(w(S/L)(W/E)^3)$.
Multiplying by the radial and $y$ volume $O(Q^{10})$ and
$CW^{-17}/Q$ gives rate
\[
             CP^{12}\frac{ESw}{QW^8}\min(1,(J/M)^4).
\]
Use this whole admitted arc. Require $ESw/(QW^8)\ge B_0^{-1}$
both alone and after multiplication by $\min(1,(J/M)^4)$ separately
for the $AC$ and $AD$ wedges, each binned with floor $F$.
Failure of any of the three tests has summable rate: the dyadic
bins cost only powers of $P$, absorbed by $B_0^{-1}$ over dyadic
$Q$. With denominator $Q$ and arc length $\kappa Q$,
\eqref{e:COUNTING:3} therefore removes a fraction $o(1)$ in total.
Consider any sequence of cuts remaining after all three tests.

\paragraph{Using the meeting.}
Now $T$ denotes time from $a$ to the cut, including the age $b$
and the preceding interval up to departure, so $T\asymp Q$.
Projecting the tangent
of $C-G$ back to $a+h$, $C_0M_-\le h=o(Q)$, gives
\[
 |(T-t_0)g_\perp+\gamma(Z_\perp-Tp_\perp)|
 \lesssim h+P+Q I_h,\quad
 I_h=\int_{a+h}^{a+T}|D-C|^{-2}\,dt.
\]
The time weight on all other accelerations is at most elapsed
time from $a$, giving the log. If $wS\to\infty$, take
$h=C_*(M_-+Q/S)$ when admissible. Wedge drift $O(Q/h)$ leaves
half the wedge. Projection with floor $\gtrsim S/w$ costs
$O(1/S)$ in impulse and $C/S+C/h<w/2$ closes the estimate.
If $Z\cdot p\le0$ or $Qw/L\le c_0$ small, take $h=C_0M_-$
and use backward free length $\gtrsim L+wt$ to get
$I_h\lesssim1/(Lw)$ when $P+Q/(Lw)=o(L)$.

Protect two edges of length $\asymp Q$ by wedges $\gtrsim D_0$
with $D_0/\sqrt Q$ growing by a power. Put $\sigma=D_0/Q$.
For third speed $v\ge\epsilon\sigma$ a wedge exceeding $F+1/\sigma$
by a power survives torque $O(1/\sigma)$ up to twice length over
speed. Wedge and monotone projection control impulse, then projection
suffices. Outgoing length $L_0\gg F$ needs only $1/(L_0v)=o(\sigma)$.
For $v<\epsilon\sigma$, $L_0\asymp Q$, protect via the pair mean to
speed $2\epsilon\sigma$ or arrival. The last quarter-speed segment
forces length $\le C_1/\sigma^2$ before speed stop. There or at earlier
arrival the wedge is $O(F+1/\sigma)$. Transport costs $O(1/\sigma)$
using lever $O(Q)$ to $Q/\sigma$, then $O(Q+t^{2/3})$ against
$(\sigma t)^{-2}$, excluding a large initial wedge.

For either $d$ the corresponding wedge dominates
$cQ|u_\perp+dp_\perp|-o(1)(M+S+E)$ by longitudinal separation.
If $S\ge\sqrt Q B_0^4$, the meeting gives $|Z_\perp-Tp_\perp|\lesssim S$.
For $E$ a sufficiently large multiple of $S$ both wedges dominate $E$,
so all impulses cost $O(1/S)=o(S/Q)$ and exclude arrival.
Otherwise $E\lesssim S$ and the meeting gives $|p_\perp|\lesssim S/Q$, so $S\lesssim L|p_\perp|+Ew$ gives $L\gtrsim Q$,
$|p_\perp|\gtrsim S/Q$. Protect $CD$ and one other edge with
$D_0=S$. The remaining $J\le B_0(F+Q/S)$ makes the retained
expression $O(B_0^{-4})$, impossible.

If $S<\sqrt Q B_0^4$ and $E\ge\sqrt Q B_0^8$, then
$Ew\ge\sqrt Q/B_0^5$, $Q/(Lw)\lesssim\sqrt Q B_0^5$.
The second backward test when applicable gives
$|Z_\perp-Tp_\perp|=o(E)$ and $Ew\lesssim S$ by writing
$p=kZ+O(S/L)$, $1-Tk\gtrsim1+T|k|$.
Otherwise $CD$ is outgoing with $Qw/L>c_0$, so
$w\gtrsim L/Q\ge E/Q\ge B_0^8/\sqrt Q$. For $Ew$ a sufficiently large multiple
of $S$ the same decomposition gives $|p_\perp|\gtrsim Ew/L\gtrsim E/Q$.
For $Ew\lesssim S$, $S\gtrsim\sqrt{Q/B_0}$ and $wS\gtrsim B_0^{7.5}$
give the first backward test. In every case $|p_\perp|\gtrsim E/Q$.
Both other wedges dominate $E$, and $CD$ meets the fast forward test
by its wedge or outgoing sign.

The retained bounds now give $E\gtrsim\sqrt Q/B_0^5$,
$S\gtrsim\sqrt Q/B_0^9$, $w\gtrsim B_0^{-13}$ and $W\lesssim B_0^2$.
The first backward test gives $|p_\perp|\lesssim B_0^9/\sqrt Q$.
Changing axis to $Y$ costs $O(B_0^4/\sqrt Q)$. $AB$ aim and the
total row give the following box with $K=B_0^{1000}$.
The positive ratio $X'_\parallel/X_\parallel\gtrsim1/(\kappa Q)$
ensures the pivot for small $\kappa$. These deductions give \eqref{e:LONG-MINORS:1}
at every remaining cut with uniform constants. Otherwise choose
violating cuts with unbounded losses and apply the preceding
alternatives on a subsequence. No new choice of arc is involved.

Write $T_*$ for the switch duration from departure. At age $b+t$,
$0\le t\le T_*-b$, projection along the departing ray separates
$B$ from $A$ by $\gtrsim b+t$. The two remote sites start on the
opposite limiting ray at distances comparable to $Q$ and co-move
with $A$ up to $o(1)$ in velocity. Thus their projected separations
from $B$ are $\gtrsim Q+b+t$, even if their limiting offsets agree.
This gives clearance $\gtrsim Q/K+t$ at each remaining cut.
The final denominator $Q/K$ is at most $Q$. We avoid the last
test together with both wedge tests and the unweighted test, using
$T_*-b$ from that very cut, not the backward duration $T$.

\paragraph{Conclusion.}
Apply Proposition~\ref{aux:fourrowexclusion} to these switches. The interval
$I=[\kappa Q,2\kappa Q]$ has length at least $cQ/K$. Let $S$ be the set of cuts in $I$ that
remain after the three tests. It has measure at least $|I|/2$ for late
switches. At every $b\in S$ we have shown \eqref{e:LONG-MINORS:1} and the clearance
$\gtrsim Q/K+t$ up to the common time $e=T_*$. At $e$ the terminal short edge
lies inside $A$,$C$,$D$ and has length $O(\sqrt W)$. So all hypotheses of that proposition hold,
and outside its null set there is no such sequence.
\end{proof}

\section{A four-row test for the last two cases}\label{ch:LONG-MINORS}
\begin{proposition}[Four-row exclusion]\label{aux:fourrowexclusion}
Fix five positive masses in dimension five. Outside a Lebesgue
null set of initial position--momentum states, consider any classical
collision-free Newtonian solution on $[0,\infty)$ with some $q_i(t)/t$ lacking
a finite limit. Consider a sequence of weak switches
whose physical starting times tend to infinity. Subtract the motion of the
mass center and let $R^2$ be the sum of squared body radii
weighted by mass.
\emph{(a) Restart.} After a common integer restart with radius bounded by a fixed integer,
require $R'\ge1$ in physical forward time through the switches.

\emph{(b) Switches and units.} On each bounded maximal weak interval merge its fixed closest binary at
its mass center, label the four sites $A,B,C,D$ and choose either
time orientation. The second interbody distance exceeds $w^{-3/2}$
inside, for $w$ the mass norm of site velocities, and the second
edge, joining sites of the two bodies at the second distance,
gives different three-group partitions at the ends.
Take dyadic $W\ge1$
with peak $w$ in $[W,2W)$ and dyadic $Q\to\infty$ along the sequence.
Multiply lengths by $W^2$ and elapsed times by $W^3$, taking primes
in this oriented scaled time. Throughout each closed switch require
site speeds $\le C$, site distances $\ge c\sqrt W$ and binary
length $r\le C$ with internal relative speed squared $\le C(1+1/r)$.
Quantify over all fixed $0<c\le1\le C<\infty$, using $c,C$ also
for the lower and upper constants in the bounds below. Set
\[
 X=B-A,\quad Y=G_{CD}-G_{AB},\quad Z=D-C,\quad n=Y/|Y|,
 \qquad a=m_B/m_{AB},\quad \beta=\mu_Z/\mu_Y .
\]
Here $G$ with a subscript denotes a site mass center, $m_{\rm tot}$ the total mass,
$\mu_Z=m_Cm_D/m_{CD}$ and $\mu_Y=m_{AB}m_{CD}/m_{\rm tot}$,
with subscripts on masses denoting sums. Put
$\delta=10^{-6},K=Q^\delta,\rho=10^{-4}$. Fix $0<\sigma\le1$.
\emph{(c) Common cuts.} In each switch take a time interval $I$ of scaled length at least
$cQ/K$ and a single time $e\ge\sup I$ in the same closed
switch. Require a measurable $S\subset I$ of
length at least $\sigma|I|$. At every $b\in S$ take the actual
offsets at $b$, even when limiting sites coincide. Use the signed
component along $n(b)$ and orthogonal projection off it, fixing
this axis for the subsequent motion from $b$. Require at $b$
\begin{equation}
\begin{aligned}
 &W\lesssim K,\quad |Y|\asymp Q,\quad
       |X|+|Z|\lesssim Q,\quad |X_\parallel|\gtrsim Q/K,\\
 &|X_\perp|+|Z_\perp|\lesssim K\sqrt Q,\qquad
                               |Z'_\perp|\lesssim K/\sqrt Q,\\
 &X'_\perp=\frac{X'_\parallel}{X_\parallel}X_\perp+O(K/Q),\\
 &Y'_\perp=-\frac{\beta}{|Y|}
       (Z_\parallel Z'_\perp-Z'_\parallel Z_\perp)+O(K/Q),\\
 &\left|Y'_\parallel-\frac{X'_\parallel}{X_\parallel}|Y|\right|
                                                      \gtrsim 1.
\end{aligned}                                                       \label{e:LONG-MINORS:1}
\end{equation}
For every $b\in S$ and every $0\le t\le e-b$ require
$\min(BA,BC,BD)(b+t)\ge c(Q/K+t)$. At the same endpoint $e$ require
$\min(AC,AD,CD)(e)\le C\sqrt W$. Thus box, clearance and remaining
time concern the same cuts. No lower bound on the $CD$ gap beyond
site separation, or spacing between switches, is required.
Outside the stated null set there is no such sequence.
\end{proposition}
\begin{proof}
Proved by hand, not machine-checked.
For the volume estimates see \go{lean:71}{L71} and \go{lean:72}{L72}.
\paragraph{Occupation.}\label{s:LONG-MINORS:2}
Discard any longitudinal relative speed inside $A$,$C$,$D$ below $Q^{-\rho}$
in magnitude. Put
\[
 x=X_\perp/\sqrt Q,\qquad z=Z_\perp/\sqrt Q,\qquad
 u=\sqrt Q\, Z'_\perp
\]
and discard points where
\begin{equation}
                    |x\wedge z\wedge u|< Q^{-.001}.             \label{e:LONG-MINORS:2}
\end{equation}
Integrate the enlarged instantaneous box in order $Y$, $X$,$Z$,
longitudinal velocities, $Z'_\perp$, then the two remaining disks
of radius $O(K/Q)$ centered by earlier variables. Use constant
Jacobi Jacobian, bounded binary volume and $W^{-17}\le1$, giving rate
\[
   C(K/Q)\, Q^5 (Q^3 K^4)^2\,Q^{-2}K^4\,(K/Q)^8=C K^{21}.
\]
By linearity a small speed saves $O(Q^{-\rho})$. For
\eqref{e:LONG-MINORS:2} one successive distance from the preceding
span is below $Q^{-.001/3}$. Codimension at least two in the four-ball
of radius $CK\ge1$ saves $O(Q^{-.002/3})$. Both savings beat
$K^{21}$ by a fixed power of $Q$, even summing $O(\log Q)$ bins
of $W\lesssim K$ and both signs of momenta. Count just the measurable
instantaneous failures in the enlarged box. The physical denominator
$Q/(KW^3)$ is at most $1/c$ times the physical arc length
$|I|/W^3$. Reading the arc backwards leaves that length unchanged.
Thus \eqref{e:COUNTING:3} removes $o(|I|)$ in scaled time,
also in union with earlier summable tests with comparable or shorter
time scales relative to the arc. This cannot cover the specified
fraction $\sigma$. In the two applications that fraction can be
taken as $1/2$ after the earlier deletions. Only now fix a surviving
cut, keeping its box, its clearance and the time from it to the
endpoint. We have imposed no measurability requirement on the
choice of arc or cut.

\paragraph{Changes in the rows.}\label{s:LONG-MINORS:3}
We hold $n$ fixed. For $p=G_{CD}-A=Y+aX$ form the four rows
\[
  \widehat p,\quad\widehat Z,\quad
  \dot{\widehat p},\quad\dot{\widehat Z},
  \qquad
  \widehat q=(q_\parallel/Q,q_\perp/\sqrt Q),\qquad
  \dot{\widehat q}=(q'_\parallel,\sqrt Q q'_\perp).
\]
A dot is derivative in normalized time \(t/Q\). Let \(\Omega\)
be their exterior product. Initially each row is \(O(K^2)\)
by \eqref{e:LONG-MINORS:1}. Set \(\gamma=Q X'_\parallel/X_\parallel\).
Replace the third row by
\[
 \dot{\widehat p}-\gamma\widehat p+
     \beta\frac{Z_\parallel}{|Y|}\dot{\widehat Z}
       -\beta\frac{Q Z'_\parallel}{|Y|}\widehat Z.
\]
The product is unchanged. By \eqref{e:LONG-MINORS:1} the new row
has transverse part $O(K/\sqrt Q)$ and longitudinal entry the signed
pivot. Expanding against transverse rows $ax,z,u$ gives
\begin{equation}
       |\Omega(0)|\ge c Q^{-.001}-C K^7/\sqrt Q
                                 \gtrsim Q^{-.001}.            \label{e:LONG-MINORS:3}
\end{equation}
A pair of length $\le Q^{.4}$ initially would give a position
row of norm $\le Q^{-.1}$ after a fixed invertible row change,
impossible with the other three bounds. Point-mass accelerations
internal to $A$,$C$,$D$ lie in the position span even after scaling,
so all internal terms in $\dot\Omega$ vanish. Until first length
$Q^{.4}$ the integrated acceleration errors cost at most
\begin{equation}
 C\sqrt Q\int\left((Q/K+t)^{-2}
             +\sum_{i<j\ {\rm in}\ A,C,D}r_{ij}^{-4}\right)\,dt ,
                                                                  \label{e:LONG-MINORS:4}
\end{equation}
for actual site distances $r_{ij}$. Binary first moments vanish
and kernel second derivatives cost $O(r^{-4})$ for both receiving
and exerting forces. Use raw inverse squares for $B$ and $\sqrt Q$
to convert velocity increments.

\paragraph{Propagation.}\label{s:LONG-MINORS:4}
Stop at first length $\le Q^{.474}$ at $t_*$, possibly zero.
Through this time each longitudinal relative speed retains sign and
magnitude $\ge Q^{-\rho}/2$. Indeed until first failure on any
subinterval with $r_{ij}\ge d$, $k>1$,
\begin{equation}
                    \int r_{ij}^{-k}\,dt
                         \lesssim Q^\rho d^{1-k}.               \label{e:LONG-MINORS:5}
\end{equation}
Use signed displacement and the larger of $d$ and absolute projection.
For $d=Q^{.4}$ total velocity change
$O(Q^{-.4+\rho}+K/Q)=o(Q^{-\rho})$ closes the bound. Projection
gives $t_*\lesssim Q^{1+\rho}$, and times with the same pair
within $\sqrt Q$ differ by at most $4Q^{.5+\rho}<L=Q^{.60012}$.
For $t\in[0,t_*]$, $\lambda=0,.002,.008$, we claim
\begin{equation}
 \begin{array}{ll}
 \text{If} &\text{a pair at }t\text{ has length }
               \le Q^{1/2-(.002+3\lambda)},\\
 \text{then} &\text{some pair at an earlier }s<t-L
                 \text{ has length }\le Q^{1/2-\lambda}.
 \end{array}                                                     \label{e:LONG-MINORS:6}
\end{equation}

Suppose all pairs exceed $Q^{1/2-\lambda}$ on $[0,b)$ with
$b=\max(0,t-L)$. By \eqref{e:LONG-MINORS:5} at $k=2$ velocity
rows cost $O(Q^{\lambda+\rho})$ through $b$, all rows
$O(Q^{\lambda+2\rho})$ by normalized time. At $k=4$,
\eqref{e:LONG-MINORS:4} costs $O(Q^{-1/2+\delta}+Q^{-1+3\lambda+\rho})$,
still $o(Q^{-.001})$ after three row factors. Thus
\eqref{e:LONG-MINORS:3} persists. Free extrapolation from $b$ to $t$
preserves product and bounds. Using any pair as a position row
forces normalized length $\ge cQ^{-.001-3\lambda-6\rho}$. The
position error is $\le C(L/Q)\sqrt Q(Q^{-.4+\rho}+K/Q)
=O(Q^{-.3+3\rho})$. Since $.001+6\rho<.002$ and $.3-3\rho>.026$,
rescaling by at least $\sqrt Q$ proves \eqref{e:LONG-MINORS:6}
even for $b=0$.

From $t_*$ use $\lambda=.008,.002,0$ successively. The four times
of exponents $.474,.492,.498,.5$ in reverse order are separated by
more than $L$. Some pair repeats, contradicting projection. Thus
$W\lesssim Q^\delta$ precludes the short endpoint.
\end{proof}

\section{Contacts and order of the three centers}\label{ch:ORDER}
At strong times take a separated limit of three centers in radius $R$
and mass speed $\nu$ units, where $\nu$ is the mass norm of the three center velocities
(in $W$ units velocities may coincide).
For $AB$ to $AC$ set $A=0,B=tb,C=(1-t/\tau)c$ in starting radius and
peak speed units, $b,c\ne0$, possibly $1/\tau=0$. Protect $AB$ initially
and $AC$ finally by radius separation, linear on unbounded extensions.
To a fixed overlap or isolated transverse $AD$ or $BC$ pass both $O(F)$
end spins lose $O(1)$ by the arriving length barrier $O(Q+t^{2/3})$.

At a pass take the interior minimum, bin the scaled distance by
$j=o(Q)$, $j\gtrsim F$, and normalize lengths and times by $Q$.
The relative data satisfy $u\perp p$, $|p|\asymp1$,
$|u|\asymp j/Q$. The section $u\cdot p/|p|=0$ has speed
$|p|+O(1/j)$ and transverse volume $O((j/Q)^4)$. At fixed
$u,p$ and binary data, Proposition~\ref{aux:predictionacrossafastpassage} gives
for small fixed $a>0$ and $P=\log(2+Q)$
\begin{equation}
 u'(\pm a)=p_\pm+O(1/Q),\quad p_\pm=p+O(1/j),\quad
 u(\pm a)=u\pm a p_\pm+O(P/Q). \label{e:ORDER:5}
\end{equation}
Back in speed units the two aims have slopes $k/Q,-l/Q$.
With $D_0=W(1+P)$ the two velocity balls including multiplicities
cost $O((D_0/Q)^8)$. Completing the wedge (integrate the unused
mode first for $BC$) gives combined cost
$O(Q^{-2}D_0^{15}\max(D_0,|Z|)^{-3})$.
On an overlap $Z=\nu u\wedge p$ in the remaining mode and the
inverse cube integrates to $O(Q^2)$. On a pass
$Z=c_*u\wedge p+O(Q/j)$ where $c_*=m_D$ for $AD$ and $m_Bm_C/m_{ABC}$
for $BC$. The affine numerator $(k+l)Z$ has slope $c_*u\wedge p+O(1)$
in $k$. Above $C_1\sqrt Q$ use $O(j^{-3})$, below use
$O(1/(j D_0^2))$ after integration in $k$. With section cost $j^4$
and $W^{-17}$ this gives $O(W^{-2}(1+P)^{16}/\sqrt Q)$ after
summation. For an overlap divide by arc length to get
$O(W^{-2}(1+P)^{15}/Q)$. See \go{lean:73}{L73}, \go{lean:74}{L74}, \go{lean:75}{L75}, \go{lean:76}{L76}, \go{lean:77}{L77}.

\paragraph{Forward contacts.}\label{s:ORDER:forward}
Compactify by dividing time and lengths by $1+t$. Meetings of both
daughters with one outsider at $u,v>0$ give a mean meeting at
$m_{UV}/(m_U/u+m_V/v)$. Thus without unsplit meeting only one pass
needs protection for finite nonzero travel (necessarily shared),
also for infinite travel with unsplit separations $\gtrsim1+t$.
By the preceding counts, outside a null set no exceptional trajectory has a sequence
of late shared switches of either kind whose three unsplit centers have no
limiting meeting. We call this the pass test. It applies with one null set for
all margins, by exhausting countably many of them.

At a strong time $t$ let $X_i,V_i$ be the positions and velocities of the
three group centers and let $\nu(t)$ be the mass norm of the $V_i$. For
$\varepsilon>0$ we say that $t$ has a forward $\varepsilon$-contact if
\[
 |X_i-X_j+\tau(V_i-V_j)|\le\varepsilon(R(t)+\nu(t)\tau)
\]
for two different groups $i,j$ and some $\tau\ge0$. Otherwise we say that $t$
is $\varepsilon$-coasting: the free lines of all three centers then stay
apart, on the scale $R+\nu\tau$, for all later times.

\begin{lemma}[Forward contact]\label{aux:forwardcontact}
Outside a null set of initial states the following holds on every complete
exceptional trajectory. For every $\varepsilon>0$ there is $t_\varepsilon$ such that
every strong time $t\ge t_\varepsilon$ has a forward $\varepsilon$-contact.
\end{lemma}
\begin{proof}
Proved by hand, not machine-checked.
Remove the null sets of Lemma~\ref{aux:detectionbytheradius} and of the pass
test. Let $[A_n,B_n]$ be the successive switches, $W_n$ their peak speeds and
$S_n$ the peak of $\nu$ on the gap $[B_n,A_{n+1}]$. There are infinitely many
by Lemma~\ref{aux:velocitycontrolandrecurrence}, and $W_n,S_n\to\infty$.

\emph{1. A coasting start gives a long disjoint switch.}
Suppose $A_n$ is $\varepsilon$-coasting for infinitely many $n$ and a fixed
$\varepsilon>0$. Put $R=R(A_n)$, $W=W_n$, $T=B_n-A_n$. Pass to a subsequence
with fixed labels and selected edge $AB$ at $A_n$, for which the site positions
divided by $R$ converge to $x_i$, the site velocities divided by $W$ to $u_i$,
$WT/(R+WT)$ to $T_0\in[0,1]$ and $\nu(A_n)/W$ to $\lambda\in[0,1]$. Put
$s=Wt/(R+Wt)$ for $t$ measured from $A_n$. The velocities oscillate by
$O(W^{5/6})$, so the site positions divided by $R+Wt$ are
$(1-s)x_i+su_i+o(1)$ uniformly on the switch. Dividing the coasting
inequality by $R+W\tau$ shows that the limiting lines of the three centers of
$AB$, $C$ and $D$ satisfy
\begin{equation}
 \text{mutual distance at }s\ \ge\ \varepsilon\big((1-s)+\lambda s\big)
 \qquad(0\le s\le1).                                        \label{e:ORDER:coast}
\end{equation}
The selected edge at $B_n$ has length $o(R+WT)$, so its two sites coincide in
the limit at $s=T_0$.

Suppose the switch is shared, say $AB$ to $AC$. If $T_0=0$, then $x_A=x_C$.
Since $x_A=x_B$, the centers of $AB$ and $C$ coincide at $s=0$, contrary to
\eqref{e:ORDER:coast}. If $T_0=1$ and $\lambda=0$, then $u_C=0$ and
$m_Au_A+m_Bu_B=0$, while the meeting at $s=1$ gives $u_A=u_C=0$. So every $u_i$
vanishes, which is impossible because the speed at $A_n$ is
$W-O(W^{5/6})$. In the remaining cases $(1-s)+\lambda s$ is bounded below on
$[0,T_0]$. The travel is then finite and nonzero, or infinite with unsplit
separations $\gtrsim R+Wt$, and the three unsplit centers do not meet. The
pass test excludes this.

So the switch is disjoint for all large $n$, from $AB$ to $CD$. Here $C$ and
$D$ are unsplit centers that coincide at $s=T_0$. By \eqref{e:ORDER:coast}
this forces $(1-T_0)+\lambda T_0=0$, that is, $T_0=1$ and $\lambda=0$. Thus
$WT/R\to\infty$ and $\nu(A_n)/W\to0$.

\emph{2. The group sizes at the two ends.}
Since $\lambda=0$, we have $u_C=u_D=0$ and $m_Au_A+m_Bu_B=0$. Not all $u_i$
vanish, so $u_A$, $u_B$ and $0$ are distinct. At $B_n$ the
positions divided by $R+WT$ and the velocities divided by $W$ have the same
limits $u_i$, and the groups are $A$, $B$ and $CD$. Hence after a further time
$\tau\ge0$ the free lines of these centers are at
$(R+WT+W\tau)(u_i+o(1))$. As $R(B_n)\le2(R+WT)$, there is $\kappa>0$ such that
for all large $n$ and all $\tau\ge0$ these lines are separated by more than
\begin{equation}
 \kappa\,(R(B_n)+W_n\tau).                                 \label{e:ORDER:apart}
\end{equation}
Since $\nu(B_n)\le W_n$, the time $B_n$ is $\kappa$-coasting. Moreover the
relative velocity of $C$ and $D$ at $B_n$ is $o(W_n)$.

One of the four sites is the closest pair. If it is $A$ or $B$, then the groups at
$B_n$ have sizes $(2,2,1)$. Part 3 excludes this. So it is $C$ or $D$, and the
sizes change from $(2,2,1)$ at $A_n$ to $(3,1,1)$ at $B_n$. A disjoint switch
that starts with sizes $(3,1,1)$ has the closest pair in $AB$ and ends with sizes
$(2,2,1)$. Consequently, for every $\varepsilon>0$,
\begin{equation}
 \text{every sufficiently late }A_n\text{ with sizes }(3,1,1)
 \text{ has a forward }\varepsilon\text{-contact}.          \label{e:ORDER:triple}
\end{equation}

\emph{3. Two separating pairs and a single body.}
Suppose the groups at $B_n$ are the closest pair, the pair $CD$ of single
bodies and a single body. Both pairs have internal energy per reduced mass at
most $o(W_n^2)$, since the closest pair is bound and $C$ and $D$ have relative speed
$o(W_n)$. By \eqref{e:ORDER:apart} there are $D\asymp R(B_n)$ and
$U\asymp W_n$ such that the free lines of the centers are at distance
$\ge4(D+Ut)$ at time $t$ after $B_n$. We claim that this separation persists.
Bootstrap deviations from the lines $\le D+Ut$ and energies
$\le U^2/64$. The relative force on a pair of length $|r|$ from the other bodies is
$\le4M_{\rm tot}|r|/(D+Ut)^3$ and gives energy rate
$\le16M_{\rm tot}U/(D+Ut)^2$. So the tidal work is at most $16M_{\rm tot}$ for
each pair. After its last crossing of length one a pair
has length $\le1+Ut/4$. The velocities of the centers change by less
than $U/4$. These bounds close the bootstrap for all $t\ge0$. Every distance
is then $O(D+Ut)$, so $R(t)=O(t)$, contrary to
Lemma~\ref{aux:detectionbytheradius}.

\emph{4. Transfer across a gap.}
Let $t\in[B_n,A_{n+1}]$ be strong and put $t'=A_{n+1}$. We show that, for
large $n$, a forward $\varepsilon/20$-contact at $t'$ gives a forward
$\varepsilon$-contact at $t$. The groups are the same at $t$ and $t'$. Let
the contact occur at time $u\ge t'$. By
Lemma~\ref{aux:velocitycontrolandrecurrence} the center velocities vary by at
most $H=O(S_n^{5/6})$ on the gap. The free lines issued at $t$ and at
$t'$ therefore differ by at most $H(t'-t)+H(u-t)\le2H(u-t)$ at time $u$, and
the distance between two of them by at most $4H(u-t)$. For large $n$ that
lemma and its proof also give
\[
 S_n\le2\nu(t),\qquad R(t')\le10R(t)+2S_n(t'-t).
\]
Hence $R(t')+\nu(t')(u-t')\le10\big(R(t)+\nu(t)(u-t)\big)$. At time $u$ the two
lines issued at $t$ are thus at distance at most
\[
 \Big(\frac{\varepsilon}{2}+\frac{8H}{S_n}\Big)\big(R(t)+\nu(t)(u-t)\big),
 \qquad \frac{H}{S_n}=O(S_n^{-1/6}),
\]
which is at most $\varepsilon(R(t)+\nu(t)(u-t))$ for large $n$.

\emph{5. Conclusion.}
Suppose $A_n$ is $\varepsilon$-coasting for infinitely many $n$. By parts 1--3,
along a subsequence $B_n$ is $\kappa$-coasting with sizes $(3,1,1)$. The
groups persist across the gap, so $A_{n+1}$ has sizes $(3,1,1)$. By
\eqref{e:ORDER:triple} it has a forward $\kappa/20$-contact for large $n$, and
by part 4 so does $B_n$ with $\kappa$ in place of $\kappa/20$. This is a
contradiction. So for each $\varepsilon>0$ every sufficiently late $A_n$ has a
forward $\varepsilon/20$-contact. Every late strong time lies in a gap
$[B_n,A_{n+1}]$, and part 4 gives the lemma. Compare \go{lean:126}{L126},
\go{lean:127}{L127}, \go{lean:128}{L128}.
\end{proof}

\paragraph{Long travel leaves no separated finish.}\label{s:ORDER:long}
Suppose $\ell\to\infty$ along a sequence of switches. The terminal positions
in units $R+WT$ and the terminal velocities in units $W$ have the same limits.
If the three terminal centers had distinct limiting positions, their free
lines would satisfy \eqref{e:ORDER:apart} for some $\kappa>0$, and the
terminal times would be $\kappa$-coasting. This contradicts
Lemma~\ref{aux:forwardcontact}. So two terminal centers coincide in the limit.

\paragraph{Reverse meetings and order.} For a meeting with the center see \go{lean:78}{L78} and \go{lean:79}{L79}. For order see \go{lean:80}{L80}.
For $t$ in the gap of peak $V$ after $[A,B]$, the three-center radial
product satisfies $P_3(t)\ge \nu^2(t-A)-O(RV^{5/6})$ by virial gain
$W^2(B-A)/16$ for $W\ge4V$, otherwise by $O(W^{5/6})$ velocity error
and $W(B-A)\le5R(B), V(t-B)\le5R$. Reversed unsplit lines from $B$
approach within $o(R(B))$ on $[A,B]$ by the pass test.
Transfer to $t$ costs $O(RV^{-1/6})$, giving reverse meeting by minimum
free inertia even with a tie. See \go{lean:81}{L81}, \go{lean:82}{L82}, \go{lean:83}{L83}.

For ordered scalars, the auxiliary \go{lean:84}{L84} gives strict outer order at earlier contact with nonpositive reverse inertia derivative. Distinct reverse and forward pairs with common label at zero give
positions $0,x,y$ and velocities $0,ax,by$, $a>0\ge b$. The wedge
forces $(a-b)x\wedge y=0$. If 12 meets first backwards then
$v_3\ge(m_1v_1+m_2v_2)/(m_1+m_2)>v_1$ by derivative sign, likewise
for 23. The proof uses \go{lean:85}{L85}, \go{lean:86}{L86}.

\section{Crowding at a contact}\label{ch:CLUSTERING}
\begin{lemma}[Crowding]\label{aux:crowding}
Outside a Lebesgue null set of initial states, take all consecutive
switches of any complete exceptional trajectory in chronological order.
For every $\varepsilon,\lambda>0$, eventually
every switch with $WT\ge\varepsilon R$ has an outsider within
$\lambda$ end radii of the pair at some end.
\end{lemma}
\begin{proof}
Proved by hand, not machine-checked.
Suppose this fails for some $\varepsilon,\lambda>0$. On a subsequence of
failing switches with fixed labels and convergent limits put
$T_0=\lim\ell/(1+\ell)>0$, $g=1-T_0$. In initial and $R+WT$
units the final array minus $g$ times the initial gives $T_0$
times velocity, with all four offsets nonzero (Appendix~\ref{ch:SWITCH-COVER}).

\paragraph{Shared.}\label{ch:PAIRED-ENDS}
Keep the chronological labels $AB$ to $AC$ on a subsequence. Write
$h=T_0\in(0,1]$, let $X,V$ be the centered site limits in $R,W$ units
and put $Y=gX+hV$. The short end edges give $X_A=X_B$, $Y_A=Y_C$.
The four nonzero offsets are
\[
 c=X_C-X_A,\quad d=X_D-X_A,\quad b=Y_B-Y_A,\quad f=Y_D-Y_A .
\]
The final radius is comparable to $R+WT$ by the radius bounds.
The positive site masses satisfy $\sum m_iV_i=0$ in the center frame and
$\sum m_i X_i\cdot V_i\ge0$ by the late radial sign. Indeed, passing to
site centers subtracts only the internal radial product of the binary,
bounded before division by $RW$.

Merge $AB$ initially and $AC$ finally, taking mass means. At either end
with three distinct resulting positions the positions and velocities
lie on one axis by Appendix~\ref{ch:ORDER}. In increasing order of position
the first velocity is strictly below the last unless all are equal,
and the two adjacent increases cannot both be strict. Both tests use chronological velocities.
At either strong endpoint the reverse and forward meetings give the
outer order and exclude strictly increasing velocities, respectively.
Indeed, three strictly increasing velocities separate all three
positions forward. Passing from center speed to $W$
multiplies velocities by a nonnegative limiting ratio, possibly zero.
These are the two endpoint tests in the shared setting of
\go{lean:87}{L87}. The four nonvanishings exclude crowding.

Here is the precise alternative of \go{lean:87}{L87}. At elapsed time $\tau$ the
radius scale is $R+W\tau$. With $s=W\tau/(R+W\tau)$ the limiting
path in these units is $(1-s)X+sV$ by the switch velocity bound.
Set $t=s/h$. Relative to $A$ the four paths are
\[
 0,\qquad tb,\qquad (1-t)c,\qquad (1-t)d+tf,\qquad 0\le t\le1 .
\]
Write $L$ for separation of each of $AC,AD,BC,BD$ and $J$ for separation
of each of $AB,AD,BC,CD$ (distinct positions in each named pair).
One of the following holds.
\begin{itemize}
\item \emph{Overlap.} For some $0<u<v<1$, $L$ holds on $[0,v]$
and $J$ on $[u,1]$.
\item \emph{OnePass.} At some $0<u<1$, $A=D$ with $V_A\ne V_D$.
We have $L$ on $[0,u)$ and $J$ on $(u,1]$. Every other pair stays
distinct throughout $(0,1)$.
\item \emph{Crossing.OneBC.} At some $0<u<1$, $B=C$ with $D$ distinct
from both $A$ and $B$ there. Again $L$ holds on $[0,u)$ and $J$ on
$(u,1]$. This allows a later $BD$ meeting.
\end{itemize}

To prove this, multiply velocities relative to $A$ by $h$. The initial
positions $(0,c,d)$ have velocities $(p,r,v)$ and the final positions
$(0,b,f)$ have velocities $(q,b,v)$, where
\[
 p=m_B b/m_{AB},\quad r=-gc,\quad v=f-gd,\quad q=m_C r/m_{AC}.
\]
If $g=0$, then $Y=V$ so a separated final triple would have two strict
increases. Thus $b=f$. If $c\ne d$, the initial axis contains $c,d$
and the differences $p-r,v-r$, hence also $b,f$. If $b\ne f$, then
$g>0$ and the final axis contains $b,f,q-b,v-b$, hence $c,d$.
There remains $c=d,b=f$. If $b,c$ are independent, $D=B+C$ in the
relative frame and all pairs are distinct in the interior. Since $L$
holds at zero and $J$ at one, this gives Overlap.

Otherwise all offsets are axial. Orient the line so $b>0$, hence
$0<p<b$. We use only weak outer order and the ban on two strict increases
at separated ends.
\begin{itemize}
\item If $c>0$, then $0<d<c$ would give $p\le r\le0$.
For $d<0$ we get $v\le r$, hence $f=v+gd<0$ by nonvanishing.
For $d\ge c$ and $f<0$ we also have $v\le r$. In either negative
finish $g>0$ since $f\ne b$. Thus $f<0<b$ has $v\le r<q<b$,
impossible. We are left with $d\ge c>0,f>0$. Then $D>C$ for
$t>0$ and $D>0$ throughout. Before $u=c/(b+c)$ we have $B<C$,
afterwards $C<B$, giving Crossing.OneBC.
\item If $c<0$, then $q\le r$. For $d>0$ the order $c<0<d$
gives $r\le v$, hence $f>0$. When $d,f>0$, $D>0$ and
$C<0<B$ in the interior, so $J$ holds on $(0,1]$. Use $L$ near
zero for Overlap. When $d,f<0$, $D<0$ gives $L$ on $[0,1)$.
Use $J$ near one for Overlap.
\item It remains that $c<0,d<0<f$. If $d<c$, then $v\le p$,
so $0<f\le v\le p<b$ and $q\le r<v$. This gives two strict
increases $q<v<b$ at $0<f<b$. If $c<d$, then $r\le p$.
For $c=d$, grouping the initial radial product into $AB$ and $CD$
and dividing by their positive reduced mass gives
$c(r+m_D f/m_{CD}-p)\ge0$, again $r\le p$. Now $f>b$ would give
$q\le r\le p<b<f\le v$ at $0<b<f$. Thus $c\le d<0<f\le b$.
In the interior $C<D<B$ and $C<0<B$, even with either endpoint tie.
Only $AD$ meets, at $u=-d/(f-d)$, with $h(V_D-V_A)=f-gd>0$.
Together with $L$ at zero and $J$ at one this gives OnePass.
\end{itemize}

On closed protected intervals the normalized distances have positive
minima, giving uniform margins in units $R+W\tau$ at elapsed time $\tau$.
For a pass first remove a small fixed neighborhood of the crossing. Inside it the other pairs
are separated and the crossing is transverse (for $BC$ the relative
slope is $b+c>0$ and $h(V_B-V_C)=b+gc>0$). The crossing is interior even when $h=1$.
Thus the overlap and isolated-pass counts at the start of
Appendix~\ref{ch:ORDER} apply with rational margins. The union of the null
sets over all rational margins is null and is fixed before the trajectory,
$\varepsilon$ and $\lambda$ are chosen. Off it each alternative is excluded. In Appendix~\ref{ch:COMPARABLE}
this includes all 13 finite $p$ triples (five $N/T$, five $T/N$,
three $T/T$) and both long $p$ triples (one $N/T$, one $T/T$).
Indeed, at each end the two outsiders must both miss the merged
position, allowing exactly the codes $N,T$. The $N/N$ cells use
$s$ for finite travel and $k$ for long travel. Long $T/N$ also uses $k$. The 108 strict-order systems are unnecessary here.

\paragraph{Disjoint.}
For cross distances $\ge k(Q+t)$ in speed units, $0<k\le1$,
$CD$ length satisfies $f''\ge-Ck^{-2}/f^2$, hence
$f\le C_0Q+Dk^{-2/3}t^{2/3}$ by comparison at maximum excess.
Rank gives $W\lesssim|\Delta J_{CD}|\lesssim k^{-2}+3k^{-8/3}Q^{-1/3}$,
impossible for $k=K/\sqrt W$, $K$ large. Yet order (two-block radial products for $c=d$ or, at $g=0$, $a=b\ne0$) gives $c,d>0$,
$p=(m_Aa+m_Bb)/m_{AB}<0,\ p\le-g\max(c,d)$ orienting by $c$.
Straddling at arrival would give increasing velocities, so
$a,b<0$ and interpolation keeps all cross distances separated.
\end{proof}

\section{Two sites on a common ray}\label{ch:SAME-RAY}
\begin{lemma}[Common ray]\label{aux:commonray}
On a complete exceptional trajectory take selected shared switches
$AB$ to $AC$. In the frame of $A$, normalize positions by the
initial physical radius $R$ and velocities by $W$. Suppose the
\emph{limiting} lines in time $s=Wt/R$ are
$A=0,B=sb,D=sf,C=(1-s/\tau)c$ with $b,f$ on one open ray,
$c$ opposite, allowing $b=f$. Take $0<\tau<\infty$ in either
orientation, also $\tau=\infty$ forward with $1/\tau=0$.
For each actual switch in that orientation put $Q=RW^2$, $P=\log(2+Q)$, $F=\sqrt W$
and assume $W\lesssim H=W^2|D-A|_{\rm phys}(0)=o(Q)$.
Thus $H/Q$ vanishes in the limit but $H$ need not vanish.
Outside a null set no such sequence exists.
\end{lemma}
\begin{proof}
Proved by hand, not machine-checked.
We return to speed units on the actual switches.
Read the $O(F)$ $AC$ wedge at arrival or at a large multiple of $Q$
for infinite travel ($r''\ge-C/r^2$ gives $r\lesssim Q+t^{2/3}$
and remaining torque $O(1)$). For $H\le Q^{.395}$ cut mid-arc,
$L=Q,z=D-B,r=G_{BD}-A,y=C-A$. The $O(H+P)$ internal wedge and
errors $O((H+P)/Q),O(F/Q)$ give rate $\lesssim_P W^{-8}Q^{-2}H^5$
by the translated tube at the end of Appendix~\ref{ch:PREDICTION}.

Otherwise use $L=H$, initially $E=U=(F+P)/H$. On the ordinary
arc keep $z=D-B,r=G_{BD}-A,y=C-A$ with $p=z'$,
$Z=\mu z\wedge p+O(F+P)$ and $k\widetilde r\to(m_B b+m_D f)/m_{BD}$.
At $AD$ minimum $J=o(H)$ with $B$ clear take instead
$z=D-A,r=B-G_{AD},y=C-G_{AD},h=m_D/m_{AD}$, giving $d=h(kz-p_-)+O(U)$,
$e=-h(lz+p_+)+O(E)$ and $k\widetilde r\to{}$ $b+(m_D/m_B)f\ne0$.
For $BD$ spin $S>H^{3/8}$ and $H\le Q^{.68}$ improve $E$ by
$H^{-3/10}$, adding the $B$,$D$ attractions on A along rays through
$H^{13/10}$ (omit $D$ inside the pass). Spin changes by $O(P)$,
so above speed $cH^{-3/10}$ use floor $\gtrsim S/u$ and impulse
$O(1/S)=o(u)$, below use displacement.

Take $(S_*,\sigma)=(H^{3/8},H^{-5/8})$ for $S\le H^{3/8}$ by
subtracting $k$ times position in the $BD$ wedge, else $(CH,1)$.
With $R_*=(E/U)^4$ the ordinary rate is
$\lesssim_P W^{-6}QH^{-3}S_*R_*$. Above $C_0\sqrt H$ use residual
$|Z|\gtrsim J$, below use slope $\gtrsim J$ of $(Hk+Hl)Z$ in $Hk$.
Including $J^4$ gives respectively $\lesssim_P W^{-6}QH^{-2}\sigma R_*$
and $\lesssim_P W^{-8}QH^{-3/2}\sigma^3 R_*$. Thus use $QH^{-3/2}$
above $Q^{.68}$, $QH^{-21/8}$ or $QH^{-27/10}$ otherwise
(\go{lean:98}{L98}).
\end{proof}

\section{Spin from the adjacent switch}\label{ch:ADJACENT}
\begin{lemma}[Adjacent switch]\label{aux:adjacentswitch}
Outside the null sets of Lemmas~\ref{aux:forwardcontact}
and~\ref{aux:commonray} and the
\go{twoCuts}{two-cut count} in Appendix~\ref{ch:TAIL}, consider any
sequence of late switches in chronological order on a complete
exceptional trajectory satisfying the following hypotheses.
At the selected end merge the chosen pair into one group, one of the
near groups $G,Z$. Let $Y$ be the far group. From this end into the
adjacent gap, in the frame of $G$, normalize by physical radius $S$
and speed $W$. Assume the \emph{limiting} lines are
$G=0,Z=\alpha s e,Y=(a+\beta s)e$, $a>0$, $|e|=1$, $s=Wt/S$,
with $0<\alpha<\beta$ forward from the terminal end or
$0\le\beta<\alpha$ backwards from the initial end.
For the actual groups set $E=G\cup Z$,
$0<y=|Z-G|_{\rm phys}(0)=o(S)$ and $Q_S=SW^2$. In $W$ units
\begin{equation}
 |J_E|\lesssim \sqrt{Q_S}W^{-1}\log^2(2+Q_S),\qquad
 W^2 y\lesssim \sqrt{Q_S}W^{-1}\log^2(2+Q_S)
 \label{e:ADJACENT:9}
\end{equation}
with the second assertion conditional on the actual initial unit
direction $(Z-G)/|Z-G|$ staying a fixed positive distance from $-e$.
It also holds when $Z$ combines two singles with distinct limiting
velocities. For the fast $AB$ end put $G=C$, $Z=G_{AB},Y=D$.
A $BC$ pass within $o(y)$ in physical distance implies the direction
condition if $|B-Z|(0)=o(y)$ and $(B'-C')\cdot e\le-cW$ in physical
units into the given switch up to the pass, for fixed $c>0$.
\end{lemma}
\begin{proof}
Proved by hand, not machine-checked.
Indeed if the initial direction approached $-e$ along a subsequence,
$(B-C)\cdot e$ would start at $-y+o(y)$ and decrease to the pass,
contradicting its distance bound.

At adjacent speed $N\gtrsim W$, gap time $g$ has $Wg=o(S)$ by first
contact or forward order (reverse inertia stops before ZY meet).
Then $X=|Z-G|\in[c/W,o(S)]$ at splitting, $X\gtrsim y+Wg$
under the direction condition. Negative energy protects a remote
binary. Fast singles $Z$ split with $N\asymp W$, since squared-width
curvature $\gtrsim W^2$ forces $g=o(y/W)$. If $Z$ splits into $U$,$V$,
GY fails by displacement, recession or three terminal limits.
UY fails by Lemma~\ref{aux:commonray}, whose hypotheses we now check.

Exchange $U$ and $V$ if necessary so that $U$ joins $Y$. Keep the chosen
time direction and the frame of $G$, and normalize the adjacent switch by its
starting radius $R_1\asymp S$ and its peak speed $N$. Since $Wg$ and $X$ are
$o(S)$, the sites $U,V,G$ start at the limiting position $0$ and $Y$ at
$\kappa e$ with $\kappa>0$. Put $\theta=\lim W/N<\infty$ on a subsequence. The
limiting velocities of $Z$ and $Y$ are $pe$ and $qe$ with $p=\theta\alpha$,
$q=\theta\beta$. If $U$ meets $Y$ at the normalized time $\tau\in(0,\infty]$,
then $U$ has velocity $ue$ with $u=q+\kappa/\tau$, and the mean of $U,V$ gives
$V$ a velocity $ve$ with $m_Uu+m_Vv=(m_U+m_V)p$. Backwards $\tau<\infty$,
since $R_1$ is then the chronological final radius and is $\gtrsim NT_1$ for
the duration $T_1$ of the adjacent switch
(proof of Lemma~\ref{aux:velocitycontrolandrecurrence}).

We claim $v<p<u$. If $\theta=0$, then $p=q=0\le u$, and $u=0$ would give
$v=0$, so all four site velocities would agree, contrary to centering and the
peak normalization. If $\theta>0$ forward, then $u\ge q>p$. If $\theta>0$
backwards and $u\le p$, then $p\tau\ge\kappa+q\tau$, so the free lines of $Z$
and $Y$ meet by time $\tau$. There the chronological radial product of the
three centers $G,Z,Y$ is negative, since the center of $ZY$ lies on the
positive $e$ side of $G$ and approaches it chronologically. But by the reverse
inertia bound in Appendix~\ref{ch:ORDER} this product, continued along the
free lines back to the start of the adjacent switch, has a nonnegative limit.
This proves $u>p$, and the mean gives $v<p$.

In the frame of $U$ the velocities of $V$ and $G$ are therefore $(v-u)e$ and
$-ue$, both negative multiples of $e$ as $u>p\ge0$, while $Y$ follows
$(1-s/\tau)\kappa e$. These are the lines of Lemma~\ref{aux:commonray} with
$U,V,Y,G$ in place of $A,B,C,D$, in the same orientation, including the case
$v=0$ of equal velocities. At the start $U$ and $G$ lie in different strong
groups, so $|G-U|_{\rm phys}(0)\gtrsim1/N$, and
$|G-U|_{\rm phys}(0)\le X+O(N^{-3/2})=o(S)$. Hence
$H=N^2|G-U|_{\rm phys}(0)$ satisfies $N\lesssim H=o(R_1N^2)$, as required.

For $G$ splitting into $U,V$, positive duration on scale $S/N$ is impossible.
Here the null set of Lemma~\ref{aux:forwardcontact} is the one removed in its
proof, which contains that of the pass test in Appendix~\ref{ch:ORDER}. Use the
same normalization, now with $m_Uu+m_Vv=0$, and let the far end be at
$\tau\in(0,\infty]$, with $\tau<\infty$ backwards as before.

Suppose first that $Z$ joins $Y$. Since $\kappa>0$ and by the reverse inertia
bound, this can only happen forward with $\tau=\infty$ and $\theta=0$. Then $Z$
and $Y$ have limiting velocity $0$, while $U$ and $V$ have opposite nonzero ones.
The three terminal centers separate, so the terminal time is coasting, contrary
to Lemma~\ref{aux:forwardcontact}.

Otherwise let $U$ join $Z$ or $Y$. Then $u=p$ or, as above,
$u=q+\kappa/\tau>p$. Moreover $u>0$, since $u=0$ would again make all four site
velocities agree. Hence $v<0$, and $V$ lies on the $-e$ side of the other two
centers, which are distinct because $Z$ and $Y$ have not met. Forward the
velocities of the three centers strictly increase along $e$, so the terminal
time is again coasting. Backwards the chronological velocity of $V$ along $e$ is
positive, while that of the outermost center on the other side is at most $0$.
This violates the strict outer order of Appendix~\ref{ch:ORDER}. Thus a daughter
joins the other near group. One selected speed is fast, the split
under the direction condition.

Bin fast-end diameter $J$ in $N$ units, preferring the split.
The two-cut test in Appendix~\ref{ch:TAIL} costs $CS/J^2$ even for long duration since the
other daughter leaves after $KJ$ and $O(J+t^{2/3})$ bounds torque
loss by $O(1)$. Above $\sqrt S\log^2(2+SN^2)$ sum at cost
$O(\log^{-4}(2+SN^2))$ per dyadic $SN^2,N$. Transport costs
$O(1/N+1/W)$ physically. Thus spin is $O(1+WJ/N)$ in $W$ units.
For length use $J\asymp XN^2$, $X\gtrsim y$ (\go{lean:99}{L99} on selected lines with clearance).
\end{proof}

\paragraph{Slow arrival.}\label{ch:SLOW-ARRIVAL}
At $c=0$ speeds $AB$,$AC$ are respectively $\ge\alpha/2,\le\alpha/16$.
From $s=KH,K\alpha\ge64$, $B$ distances dominate $\alpha t/8$
by projection (error $\le12H$). If $D$ distances dominate $t$ too,
$AC$ diameter $O(H+t^{2/3})$ gives torque integral $O(1)$ against
$|J_{AC}(s)|>c_*W$. Thus $D$ meets $A$ in the compactification.

Restore chronological labels, $h=T_0$, $Y=gX+hV,U=hV$ as
in the proof of Lemma~\ref{aux:crowding}, offsets $C_0,D_0$ from the site $A$ in $X$ and $b_1,f_1$
in $Y$. For $D_0\ne0$ the meeting gives $f_1=-rD_0$, $r\ge0$.
Forward, $C_0=0$, so centered products give $U_D=aD_0$,
$a\ge0$. Hence $b_1=-B_*D_0$, $m_BB_*=M_{\rm tot}a+m_{ABC}(g+r)$.
If $r>0$ then $B_*>g+r$ and $B$,$D$,$AC$ are strictly increasing
in both rows. Thus $r=0$. In reverse $b_1=0$, $g>0$,
$C_0\ne0$. If $D_0\ne0$ the initial velocities relative to A
are $0,-gC_0,-(g+r)D_0$. Distinct positions force collinearity
and strictly decreasing outer velocities. Coincidence gives
negative radial sign. Hence $D_0=0$, $U_C=aC_0$, $a\ge0$,
$m_D(U_D-U_A)=-(M_{\rm tot}a+m_{ABD}g)C_0$.
Thus \mbox{\go{lean:100}{L100}}
with coincident initial limits for $A,C$ gives $f=0$ and $D$ to $B$ velocity ratio relative to $A$
in $[0,m_B/m_{ABC}]$, zero exactly for long travel. For $b_1=0$, \go{lean:101}{L101}
gives finite travel and $D$ to $C$ ratio relative to $A$ $\ge1+m_{AB}/m_D$, $D$ to $B$ $\ge1+m_{AC}/m_D$ after $B\leftrightarrow C$.

\section{A disjoint switch with one crowded end}\label{ch:MIDDLE}

We treat a disjoint switch $AB$ to $CD$, in speed units and in either time
orientation. Put $u=C-G_{AB}$ and $z=D-C$.

\begin{lemma}[Projected torque]\label{aux:projectedtorque}
On a complete exceptional trajectory whose total spin stays a positive distance from
the simple wedges there is no sequence of late switches with the following
properties. At time $0$ the edge $AB$ has length $O(F)$ and
$h=|u(0)|\gtrsim W$. There is a time $T\asymp Q$ in the switch such that on $[0,T]$ the
distances $AC$ and $BC$ are $\gtrsim h+t$ and the distances from $D$ to the
other sites are $\gtrsim Q$. Moreover
$|J_{CD}(T)|\lesssim F$ and $|1-cT|\gtrsim1$ for
$c=z(T)\cdot z'(T)/|z(T)|^2$.
\end{lemma}
\begin{proof}
Proved by hand, not machine-checked.
Project normally to $u'(T)-cu(T)$. This leaves exterior spin $O(F)$. Integrating
$|u''|\lesssim(h+t)^{-2}$ against $\min(t,s)$ first at $T$ gives
$|\pi u(t)|\lesssim h+\log(1+t/h)$, where $\pi$ is the projection. The projected $AB$ torque costs
$O((1+h+\log(1+t/h))/(h+t)^2+1/Q)$ per unit time, hence $O(1)$ in total. The
$AB$ spin at time $0$ is $O(F)$. So the total spin is within
$O(F)=o(W)$ of the removed term, which is simple. In speed units the total spin
stays at distance $\gtrsim W$ from the simple wedges, a contradiction.
\end{proof}

\begin{lemma}[Directions]\label{aux:directions}
Outside a null set the following holds for every sequence of late disjoint
switches on a complete exceptional trajectory, in either time orientation, with finite
limiting travel. Take $t=0$ at the $AB$ end. In the frame of $C$, with positions
divided by the distance $|D-C|$ at $t=0$ and time by the duration, suppose the
limiting lines are
\[
 A=ta,\qquad B=tb,\qquad C=0,\qquad D=(1-t)n,\qquad |n|=1.
\]
At $t=0$ the sites $A,B,C$ coincide in the limit, so the mass radius there is
$(\sqrt\mu+o(1))|D-C|$ with $\mu=m_Dm_{ABC}/(m_{ABC}+m_D)$.
\begin{enumerate}[label=(\roman*)]
\item If $a$, $b$ and $0$ are distinct, then $a$ and $b$ are negative multiples of $n$, and one of
  $|a|,|b|$ is at most $\delta=m_D/m_{CD}$. The mean velocity of $AB$ is $-vn$,
  where $v\ge m_{ABC}/m_{AB}$ in chronological orientation and $0<v<\delta$ in
  reversed orientation.
\item If $a$ and $b$ are negative multiples of $n$, possibly equal, then the unit
  direction of $u(0)$ is eventually at distance more than $1/2$ from $n$.
\item In case \textup{(i)}, $|u(0)|\lesssim\sqrt Q\,W^{-1}\log^2(2+Q)$ in speed
  units.
\end{enumerate}
\end{lemma}
\begin{proof}\phantomsection\label{s:GEOMETRY:direction}
Proved by hand, not machine-checked.
See \go{lean:102}{L102} and \go{lean:104}{L104}.
For (i), the $AB$ mean velocity
is $-vn$ by both products. Radial signs give $v\ge m_{ABC}/m_{AB}$
forward or $0<v<\delta$ reversed. Order gives an axis,
continuation from $CD$ gives one speed in $(0,\delta]$ along $-n$, and
the mean or reverse inertia test puts the other on the same ray.
For (ii), suppose the initial $u$ direction stays within $1/2$ of $n$ along a
subsequence. Then $AC$ and $BC$ dominate $h+t$, and
Lemma~\ref{aux:projectedtorque} applies halfway through the switch, where
$c<0$, after transporting the $CD$ spin back at bounded cost.
This is a contradiction. For (iii) apply \eqref{e:ADJACENT:9} with $G=C$,
$Z=G_{AB}$, $Y=D$, $e=n$ and speeds $v,1$ times one common factor, the limit of
$|D-C|(0)$ over $W$ times the duration. This factor is positive because the
travel limit is finite and $|D-C|(0)$ is comparable to the radius. It is finite
because $D-C$ closes during the switch at speed $O(W)$.
The direction condition holds by (ii).
\end{proof}

\begin{lemma}[One crowded end]\label{aux:onecrowdedend}
Outside a null set no complete exceptional trajectory has a sequence of late disjoint
switches with finite nonzero limiting travel for which exactly one end is crowded,
that is, has an outsider at the limiting position of the selected pair,
and for which both selected edges have relative speeds $\gtrsim W$.
\end{lemma}
\begin{proof}
Proved by hand, not machine-checked.
See \go{lean:103}{L103}.
Reverse time if necessary so that the crowded end is the initial one, and
exchange $C$ and $D$ if necessary so that $C$ is the outsider there. We are
then in case (i) of Lemma~\ref{aux:directions}, which bounds $h=|u(0)|$. Its
unit of length $|D-C|(0)$ is a fixed positive multiple of the radius in the
limit, so passing to radius units below changes only constants.

\paragraph{Middle count.} See \go{lean:105}{L105}, \go{lean:106}{L106}, \go{lean:107}{L107}, \go{lean:108}{L108}.
In radius units put $\varepsilon=1/(RW),\lambda=1/Q$,
$\rho=\varepsilon\log(2/\varepsilon)$, now
$h\lesssim Q^{-1/2}W^{-1}\log^2(2+Q)=o(\varepsilon^{9/20})$.
Order $AC$,$BC$ minima $E_i$ of lengths $j_i$ by time. Times and
lengths are $O(h)$. First moments give $AB$,$E_1,E_2$ intercept
widths of orders $\rho+h\lambda/j_1+h\lambda/j_2$,
$j_1+\rho+h\lambda/j_2$, $j_2+\rho$. Take $AB$,$E_2$ if
$j_2\le j_1$, else both $E_i$ if $j_1j_2\le h\lambda$, else
$AB$,$E_1$. Product $O((h+\rho)\rho)$ and slope difference
$O(h+\rho)$ suffice. $CD$ has opposite slope, width $\varepsilon$.
Completing with the first edge costs $O(\varepsilon^4)$ since
the coupling is a signed outer mass product over total mass.
Total $O(\varepsilon^8(h+\rho)^5\rho^4)$ sums against
$W^{-3}\varepsilon^{-14}$.

In speed units use $P=1+\log(2+Q),L=\sqrt QP^2$ and
$U=2^jWP\le L,V=2^{-j}L$, $j\ge0$, up to constants.
Scaled phase volume is $O(L(UV)^4W^8/Q^2)$ per bin.
Multiply by $W^{-17}/Q$ and sum over $O(P)$ bins $j$ to get
$O(P^{15}/(W^5\sqrt Q))$, taking the union before occupation. This is
summable, so by \eqref{e:COUNTING:3} late switches leave such a configuration
at most times, a contradiction.
\end{proof}

\section{A test for the absence of a short return}\label{ch:FLIGHT}
Here $|a\wedge b|$ is the Euclidean area of the parallelogram spanned by $a$ and $b$.
\begin{lemma}[Clearance in flight]\label{aux:clearanceinflight}
Fix $R,D>0$ and a partition into disjoint sites throughout a
classical collision-free flight to $T$. Choose site pairs
with center differences $q_i$, initial data $x_i,u_i$.
Assume every intersite body distance dominates some
positive $|q_i|/D$ or $(R+t)/D$ until $T$. For $0<d\le1/2$,
$|u_i|\ge2d$, $J_i>0$, require for each pair
\[
 2d|x_i|\le J_i\le |x_i\wedge u_i|\quad\text{or}\quad
 x_i\cdot u_i\ge0,\quad J_i\le |x_i||u_i|.
\]
If $16\pi M_{\rm tot}D^2(1/R+\sum 1/J_i)<d$, then
$|q_i'-u_i|<d$ and $|q_i|\ge\max(J_i/(2|u_i|),dt)$ through $T$.
\end{lemma}
\begin{proof}
Proved by hand, not machine-checked.
We include the line $(R+t)n$ with $J_0=R$. Relative
accelerations are bounded by $2M_{\rm tot}D^2\sum_{i\ge0}|q_i|^{-2}$.
Free lengths dominate $J_i/|u_i|,2dt$ by wedging or expansion.
Through first velocity deviation $d$ retain half these lengths
and project along $u_i$ with speed $\ge|u_i|/2$. Thus the
inverse square integrates to at most $8\pi/J_i$, a contradiction.
\end{proof}

For $AC$,$AD$,$CD$, bounded binary width and departing $B$ justify comparison.
With $y'=-ly+e$ by projection and $c=m_C/m_{AC},-m_A/m_{AC}$,
the distant wedges differ from $c\,y\wedge v$ by at most
$|y\wedge y'|+|c||z||e|+|cl||y||z_\perp|+c^2S$.
When $o(Q\theta)$ take $J_i=c_0Q\theta$, $J_{AC}=S$ unless outward.
For large $H$ take $R=H$ and $d$ a small multiple of $S/H$ or
$B_0^4/\sqrt Q$ (latter error $O(M+H\theta)$, impulse
$O(B_0^2/\sqrt Q)$).

\paragraph{The observable cap.}\label{s:FLIGHT:4} See \go{lean:109}{L109}, \go{lean:110}{L110}, \go{lean:111}{L111}, \go{lean:112}{L112}.
For \eqref{e:TERMINAL:15} use $R=H,d\asymp H^{-1/2}$.
For \eqref{e:TERMINAL:19} use $R=L=\sqrt Q,d\asymp\theta$
with small constants and outward $J_{AC}=|z||v|\asymp LU_*^2$.
At $BC$ test \eqref{e:TERMINAL:15} at the cut of
\eqref{e:TERMINAL:17} since
\[
 k|p_+|\operatorname{dist}(X+d_1/k,\mathbb R p_+)
 =|p_+\wedge v_*|\lesssim H^{-1/2}
\]
by replacing the two velocities with their reference values
at cost $O(1/H)$ and expanding along $y$. The line uses only
frozen data. The ordinary cap follows in the same way from
$kx=x'-d_1$ and $|d_1|\lesssim F/H$.

\end{appendices}

\phantomsection\section*{Lean index and reproduction instructions}\label{leanindex}
\begin{sloppypar}
Both theorems are proved in Lean in the
\href{https://github.com/6/clank-lab/tree/nbody-asymptotic-velocities-v2/results/nbody-asymptotic-velocities}{versioned archive}.
Theorem~\ref{thm:five} is
\texttt{Five.almost\_every\_motion\_\allowbreak has\_\allowbreak asymptotic\_velocities} in
\texttt{Five/Main.lean}. Theorem~\ref{thm:rank} is
\texttt{Five.Rank.almost\_every\_motion\_\allowbreak has\_\allowbreak asymptotic\_velocities} in
\texttt{Five/RankMain.lean}. The file \texttt{Challenge.lean} restates them
as \texttt{Challenge.five} and \texttt{Challenge.general} in standard Mathlib
notation.
\end{sloppypar}

\texttt{Challenge.five} fixes five positive masses and writes out the
Hamiltonian above. It says that for almost every initial position and momentum
in $(\mathbb R^5)^{10}$, with respect to volume, there is a solution of Hamilton's
equations for all real times with distinct positions, that every other such
solution with the same initial state equals it, and that each $q_i(t)/t$ has
a limit as $t\to\infty$ and as $t\to-\infty$. \texttt{Challenge.general} says
the same for $N$ bodies in $\mathbb R^d$, with the force written out,
when $d\ge2$ and $2N\le d+4$ (equivalently $d\ge2N-4$ for the second inequality).
This includes $N=1,2$. Positions are distinct for
almost every initial state, so this restriction changes nothing.

The formal proof of
Theorem~\ref{thm:rank} bounds the binding energy of pairs instead of the speed
$w$. The formal proof of Theorem~\ref{thm:five} organizes the exclusion of
contact patterns differently from the printed proof.

\phantomsection\label{tests}
To check the two theorems, run \texttt{lake exe cache get} and then
\texttt{lake build} in the folder \texttt{lean}.

\paragraph{Finite checks.}
The printed five-body proof also uses three finite calculations, described in
Appendices~\ref{ch:POWERS} and~\ref{ch:COMPARABLE}. From the result directory
run \texttt{python3 -B checks/check.py} with Python 3.12. The Lean proofs do not use them.

\paragraph{Guide to the appendices.}
\noindent Names are in the namespace \texttt{Five} unless they begin with
\texttt{NBody}, \texttt{Challenge} or \texttt{RankThreshold}. A link marked L
leads to a Lean theorem about a calculation or estimate. The formal proof of
Theorem~\ref{thm:five} does not follow the printed proof statement by statement.

\medskip\noindent\textbf{Proved in Lean as stated.}
Theorems~\ref{thm:rank} and~\ref{thm:five} (Section~\ref{coverage}),
Lemma~\ref{lem:witness} (\texttt{RankThreshold.generic} in \texttt{Five/RTGeneric.lean})
and Lemma~\ref{aux:occupationbound} (L12, in \texttt{Five/RegularActual.lean}).

\medskip\noindent\textbf{Proved by hand, with a closely related Lean theorem.}
The printed statement is not itself a Lean theorem, and the text supplies the
argument that connects them.
Lemma~\ref{lem:growth} (\go{lean:129}{L129}, which implies it at once),
Lemma~\ref{aux:detectionbytheradius} (\go{lean:1}{L1}, \go{lean:130}{L130}),
Lemma~\ref{aux:velocitycontrolandrecurrence} (\go{lean:7}{L7}, \go{lean:8}{L8}),
Lemma~\ref{aux:angulartubevolume} (\go{lean:25}{L25}),
Lemma~\ref{aux:inversecubeintegral} (\go{lean:24}{L24}),
Proposition~\ref{aux:selectiononawholetail} (\go{lean:29}{L29}),
Proposition~\ref{aux:singleescape} (\go{lean:91}{L91}, \go{lean:92}{L92}),
Lemma~\ref{aux:spinafterescape} (\go{lean:54}{L54}),
Proposition~\ref{aux:exclusionwithoneremoteoffset} (\go{lean:122}{L122}, \go{lean:123}{L123}),
Proposition~\ref{aux:exclusionwithtworemoteoffsets} (\go{lean:131}{L131}),
Lemma~\ref{aux:forwardcontact} (\go{lean:80}{L80}, \go{lean:128}{L128}),
Lemma~\ref{aux:crowding} (\go{lean:93}{L93}),
Lemma~\ref{aux:commonray} (\go{lean:98}{L98}),
Lemma~\ref{aux:adjacentswitch} (\go{lean:99}{L99}),
Lemmas~\ref{aux:projectedtorque} and~\ref{aux:directions} (\go{lean:102}{L102}, \go{lean:132}{L132}),
Lemma~\ref{aux:onecrowdedend} (\go{lean:103}{L103}, \go{lean:108}{L108})
and Lemma~\ref{aux:clearanceinflight} (\go{lean:133}{L133}, \go{lean:134}{L134}).

\medskip\noindent\textbf{Proved by hand, without such a theorem.}
Lemma~\ref{aux:fluxbound}, Proposition~\ref{aux:predictionacrossafastpassage},
Lemma~\ref{aux:slowselectededge} and Proposition~\ref{aux:fourrowexclusion}.

\begin{sloppypar}\medskip\noindent\textbf{The two formal proofs.}
\texttt{Ordinary.global} gives global existence for five bodies, using the
finite-time library \texttt{NBody/}, which adapts Tanaka's stopping,
occupation and collision arguments and Lean files \cite{T}.
\texttt{Ordinary.forward} intersects \texttt{Entry.separated},
\texttt{Levies.loss} and \texttt{LastBox.physical\_fractions} before a
trajectory is chosen, and \texttt{Distant.reject} excludes the remaining
sequence. \texttt{Ordinary.assemble}, \texttt{Ordinary.both} and
\texttt{Ordinary.to\_momenta} reverse time and pass to momenta. For
Theorem~\ref{thm:rank}, \texttt{Rank.existence} uses ports of the modules of
\cite{R}. For $N\ge3$, \texttt{NBody.confined\_null}, adapted from \cite{T},
replaces the collision theorem of \cite{FK}. \texttt{Rank.control},
\texttt{Rank.bands}, \texttt{Rank.impulse} and \texttt{Rank.record} bound the
maximum of $1$ and the numbers $m_im_j/|q_i-q_j|-m_im_j|v_i-v_j|^2/(2(m_i+m_j))$
for $i\ne j$ instead of $w$, and \texttt{Rank.limit} gives convergence.
\end{sloppypar}\medskip

\begingroup\small\raggedright
\noindent\textbf{Appendix~\ref{ch:GEOMETRY}.} \phantomsection\label{lean:129}\textbf{L129}~\texttt{Shape.Orbit.alternative} (Section~\ref{rank}).
\phantomsection\label{lean:1}\textbf{L1}~\texttt{Regular.Newton.Complete.grows\_iff}.
\phantomsection\label{lean:2}\textbf{L2}~\texttt{projected\_impulse}.
\phantomsection\label{lean:3}\textbf{L3}~\texttt{impulse\_small}.
\phantomsection\label{lean:4}\textbf{L4}~\texttt{no\_first\_hit}.
\phantomsection\label{lean:5}\textbf{L5}~\texttt{single\_motion}.
\phantomsection\label{lean:6}\textbf{L6}~\texttt{Correction.bound}.
\phantomsection\label{lean:7}\textbf{L7}~\texttt{Returns.Track.switches}.
\phantomsection\label{lean:8}\textbf{L8}~\texttt{Returns.Late.chain}.
\phantomsection\label{lean:9}\textbf{L9}~\texttt{returning\_width}.
\phantomsection\label{lean:10}\textbf{L10}~\texttt{Groups.Choice.arm\_width}.
\phantomsection\label{lean:11}\textbf{L11}~\texttt{Groups.System.max\_radius}.
\phantomsection\label{lean:130}\textbf{L130}~\texttt{Generic.ae\_away}.

\noindent\textbf{Appendix~\ref{ch:COUNTING}.} \phantomsection\label{lean:12}\textbf{L12}~\texttt{Regular.Newton.counting}.
\phantomsection\label{lean:13}\textbf{L13}~\texttt{Regular.Newton.avoid}.
For Lemma~\ref{aux:fluxbound}, \texttt{Regular.Field.flux}
bounds the integral of visits to one chart. \texttt{Flux.total\_bound}
bounds the integrated hit count for a countable family. The text
explains the reduction to charts.

\noindent\textbf{Appendix~\ref{ch:PREDICTION}.} \phantomsection\label{lean:14}\textbf{L14}~\texttt{Vantage.binary\_oracle}.
\phantomsection\label{lean:15}\textbf{L15}~\texttt{Vantage.single\_oracle}.
\phantomsection\label{lean:16}\textbf{L16}~\texttt{Vantage.exists\_predictor}.
\phantomsection\label{lean:17}\textbf{L17}~\texttt{Continuation.PhysicalData.regularize}.
\phantomsection\label{lean:18}\textbf{L18}~\texttt{Continuation.Live.predict}.
\phantomsection\label{lean:19}\textbf{L19}~\texttt{Continuation.output\_measurable}.
\phantomsection\label{lean:20}\textbf{L20}~\texttt{Extend.Slow.eleven}.
\phantomsection\label{lean:21}\textbf{L21}~\texttt{Extend.Slow.twelve}.
\phantomsection\label{lean:22}\textbf{L22}~\texttt{Extend.Input.options}.
\phantomsection\label{lean:23}\textbf{L23}~\texttt{Applied.options}.

\noindent\textbf{Appendix~\ref{ch:TUBES}.} \phantomsection\label{lean:24}\textbf{L24}~\texttt{Tube.inverse\_cube}.
\phantomsection\label{lean:25}\textbf{L25}~\texttt{Tube.joint}.
\phantomsection\label{lean:26}\textbf{L26}~\texttt{Tube.translated}.
\phantomsection\label{lean:27}\textbf{L27}~\texttt{Tube.combined}.
\phantomsection\label{lean:28}\textbf{L28}~\texttt{Tube.ordinary\_rate}.

\noindent\textbf{Appendix~\ref{ch:TAIL}.} \phantomsection\label{lean:29}\textbf{L29}~\texttt{Tail.finish}.
\phantomsection\label{lean:30}\textbf{L30}~\texttt{Diagram.selection}.
\phantomsection\label{lean:31}\textbf{L31}~\texttt{Tail.Trim.virtual}.
\phantomsection\label{lean:32}\textbf{L32}~\texttt{Counted.scaled\_volume}.
\phantomsection\label{lean:33}\textbf{L33}~\texttt{Counted.scaled\_flux}.
\phantomsection\label{lean:34}\textbf{L34}~\texttt{Counted.Outer.bound}.
\phantomsection\label{lean:35}\textbf{L35}~\texttt{Counted.Minimum.bound}.
\phantomsection\label{lean:36}\textbf{L36}~\texttt{Counted.cost}.
\phantomsection\label{lean:37}\textbf{L37}~\texttt{Endpoint.Data.det}.
\phantomsection\label{lean:38}\textbf{L38}~\texttt{Tail.Deck.back}.
\phantomsection\label{lean:39}\textbf{L39}~\texttt{Tail.Kept.radius\_fit}.
\phantomsection\label{lean:40}\textbf{L40}~\texttt{Passage.Frame.gain}.
\phantomsection\label{lean:41}\textbf{L41}~\texttt{Passage.Virtual.inward}.
\phantomsection\label{lean:42}\textbf{L42}~\texttt{Passage.impossible}.

\noindent\textbf{Appendix~\ref{ch:SLOW-PAIR}.} \phantomsection\label{lean:43}\textbf{L43}~\texttt{Dyad.passage}.
\phantomsection\label{lean:44}\textbf{L44}~\texttt{Dyad.cover}.
\phantomsection\label{lean:45}\textbf{L45}~\texttt{Sluggish.Drift.slow\_signed}.
\phantomsection\label{lean:46}\textbf{L46}~\texttt{Sluggish.Drift.reset}.
\phantomsection\label{lean:47}\textbf{L47}~\texttt{Sluggish.Test.Valid.count}.
\phantomsection\label{lean:48}\textbf{L48}~\texttt{Sluggish.reject}.
Lean excludes a slow selected edge by another route. Outside a null set an
exceptional trajectory satisfies \texttt{Fold.Good}, a list of clearance and exclusion
properties (\texttt{Fold.sample}), and has a convergent sequence of switches
(\texttt{Diagram.often}). Let $T$ be the limit of $\ell/(1+\ell)$. For disjoint
switches with $0<T<1$, \texttt{Relay.actual} gives the alternatives.
With the neighbor estimates and clearance from \texttt{Sluggish.clearance},
\texttt{Fold.isolated} uses L48 to rule out the slow alternative.
L92 excludes the remaining case, a finite twin
(\texttt{Fold.twin}), in which two sites coincide in the limit at each end of a
switch of finite travel.

\noindent\textbf{Appendix~\ref{ch:SWITCH-COVER}.} \phantomsection\label{lean:49}\textbf{L49}~\texttt{Diagram.Pick.common\_long}.
\phantomsection\label{lean:50}\textbf{L50}~\texttt{Relay.Row.one\_start}.
\phantomsection\label{lean:51}\textbf{L51}~\texttt{Relay.Row.one\_end}.

\noindent\textbf{Appendix~\ref{ch:ESCAPING}.} \phantomsection\label{lean:52}\textbf{L52}~\texttt{Away.Series.intact}.
\phantomsection\label{lean:53}\textbf{L53}~\texttt{Away.Flight.singleton}.
\phantomsection\label{lean:54}\textbf{L54}~\texttt{Away.arrival}.
\phantomsection\label{lean:55}\textbf{L55}~\texttt{Away.Flight.escaping}.
\phantomsection\label{lean:56}\textbf{L56}~\texttt{mass\_cut\_interpolation}.
\phantomsection\label{lean:57}\textbf{L57}~\texttt{BlockSpin.Jets.spin}.
\phantomsection\label{lean:58}\textbf{L58}~\texttt{BlockSpin.Body.interpolation}.
\phantomsection\label{lean:59}\textbf{L59}~\texttt{BlockSpin.ten}.
\phantomsection\label{lean:60}\textbf{L60}~\texttt{BlockSpin.Transit.all\_times}.

\noindent\textbf{Appendix~\ref{ch:TERMINAL}.} \phantomsection\label{lean:61}\textbf{L61}~\texttt{Finish.Ordinary.bound}.
\phantomsection\label{lean:62}\textbf{L62}~\texttt{Finish.Design.Series.large}.
\phantomsection\label{lean:63}\textbf{L63}~\texttt{Finish.Design.last\_power}.
\phantomsection\label{lean:64}\textbf{L64}~\texttt{Finish.Design.cone\_power}.
\phantomsection\label{lean:65}\textbf{L65}~\texttt{Finish.Design.Series.impossible}.

\noindent\textbf{Appendix~\ref{ch:LONG-SEPARATED}.} \phantomsection\label{lean:66}\textbf{L66}~\texttt{Previously.passage}.
\phantomsection\label{lean:67}\textbf{L67}~\texttt{Transit.prior}.
\phantomsection\label{lean:68}\textbf{L68}~\texttt{Signal.marker}.
\phantomsection\label{lean:69}\textbf{L69}~\texttt{Distant.Route.fail}.
\phantomsection\label{lean:70}\textbf{L70}~\texttt{Distant.exhausted}.
\phantomsection\label{lean:131}\textbf{L131}~\texttt{Distant.reject}, with its
hypotheses supplied in \texttt{Ordinary.forward}.

\noindent\textbf{Appendix~\ref{ch:LONG-MINORS}.} \phantomsection\label{lean:71}\textbf{L71}~\texttt{LastBox.joint\_fractions}.
\phantomsection\label{lean:72}\textbf{L72}~\texttt{LastBox.physical\_fractions}.
L71 and L72 show that the fraction of sampled cuts tends to zero
under their respective scenario and curve hypotheses.
\texttt{LastBox.joint\_exclusion} requires the selector in
\texttt{LastBox.Surviving}. In Proposition~\ref{aux:fourrowexclusion}
the written argument uses a positive fraction of the admitted arc
and measures elapsed time and $B$ clearance from the same cut.

\noindent\textbf{Appendix~\ref{ch:ORDER}.} \phantomsection\label{lean:73}\textbf{L73}~\texttt{Aperture.clean\_integral}.
\phantomsection\label{lean:74}\textbf{L74}~\texttt{Aperture.Metric.pass}.
\phantomsection\label{lean:75}\textbf{L75}~\texttt{Vantage.BC.together}.
\phantomsection\label{lean:76}\textbf{L76}~\texttt{Vantage.conclusion}.
\phantomsection\label{lean:77}\textbf{L77}~\texttt{Vantage.cleared}.
\phantomsection\label{lean:78}\textbf{L78}~\texttt{Returns.meet\_center}.
\phantomsection\label{lean:79}\textbf{L79}~\texttt{Returns.Turn.center\_entry}.
\phantomsection\label{lean:80}\textbf{L80}~\texttt{Returns.five\_order}.
\phantomsection\label{lean:81}\textbf{L81}~\texttt{Returns.Chain.backward}.
\phantomsection\label{lean:82}\textbf{L82}~\texttt{Returns.Chain.back}.
\phantomsection\label{lean:83}\textbf{L83}~\texttt{Returns.Chain.reversed}.
\phantomsection\label{lean:84}\textbf{L84}~\texttt{Order.outer\_of\_reverse\_contact}.
\phantomsection\label{lean:85}\textbf{L85}~\texttt{Order.order\_test}.
\phantomsection\label{lean:86}\textbf{L86}~\texttt{Order.checked}.
\phantomsection\label{lean:126}\textbf{L126}~\texttt{Returns.View.disjoint\_failure}.
\phantomsection\label{lean:127}\textbf{L127}~\texttt{Returns.Chain.outgoing}.
\phantomsection\label{lean:128}\textbf{L128}~\texttt{Returns.Chain.ahead}.
L126--L128 assume a sequence of switches on which the pass test holds,
as L80 supplies for almost every initial state.

\noindent\textbf{Appendix~\ref{ch:CLUSTERING}.} \phantomsection\label{lean:87}\textbf{L87}~\texttt{Diagram.Setting.cover}.

\noindent\textbf{Appendix~\ref{ch:COMPARABLE}.} \phantomsection\label{lean:88}\textbf{L88}~\texttt{Diagram.Pick.common\_cover}.
\phantomsection\label{lean:89}\textbf{L89}~\texttt{Diagram.Series.ruler}.
\phantomsection\label{lean:90}\textbf{L90}~\texttt{Relay.classify}.
\phantomsection\label{lean:91}\textbf{L91}~\texttt{Fold.alternatives}.
\phantomsection\label{lean:92}\textbf{L92}~\texttt{Entry.comparable}.
\phantomsection\label{lean:93}\textbf{L93}~\texttt{Diagram.Domain.clustered}.
\phantomsection\label{lean:94}\textbf{L94}~\texttt{Relay.Row.mixed}.
\phantomsection\label{lean:95}\textbf{L95}~\texttt{Away.Flight.excludePairs}.
\phantomsection\label{lean:96}\textbf{L96}~\texttt{Away.Flight.noCD}.
\phantomsection\label{lean:97}\textbf{L97}~\texttt{Away.disjoint}.
L88--L90 cover shared and disjoint switches. By L91 some sequence has infinite travel
and one fast body or is a finite twin, which L92 excludes.

\noindent\textbf{Appendix~\ref{ch:SAME-RAY}.} \phantomsection\label{lean:98}\textbf{L98}~\texttt{Parallel.almost\_noSame}.

\noindent\textbf{Appendix~\ref{ch:ADJACENT}.} \phantomsection\label{lean:99}\textbf{L99}~\texttt{Neighbor.estimate}.
\phantomsection\label{lean:100}\textbf{L100}~\texttt{Diagram.Pick.slow\_arrival}.
\phantomsection\label{lean:101}\textbf{L101}~\texttt{Diagram.Pick.slow\_departure}.

\noindent\textbf{Appendix~\ref{ch:MIDDLE}.} \phantomsection\label{lean:102}\textbf{L102}~\texttt{Dyad.avoid}.
\phantomsection\label{lean:103}\textbf{L103}~\texttt{Dyad.exclude}.
\phantomsection\label{lean:104}\textbf{L104}~\texttt{Dyad.Fast.result}.
\phantomsection\label{lean:105}\textbf{L105}~\texttt{Prism.complete}.
\phantomsection\label{lean:106}\textbf{L106}~\texttt{Prism.average}.
\phantomsection\label{lean:107}\textbf{L107}~\texttt{Prism.occupation}.
\phantomsection\label{lean:108}\textbf{L108}~\texttt{Prism.clearance}.
\phantomsection\label{lean:132}\textbf{L132}~\texttt{Dyad.Pass.avoid}.

\noindent\textbf{Appendix~\ref{ch:FLIGHT}.} \phantomsection\label{lean:109}\textbf{L109}~\texttt{Finish.Design.Advance.escape}.
\phantomsection\label{lean:110}\textbf{L110}~\texttt{Finish.Design.Cut.transverse}.
\phantomsection\label{lean:111}\textbf{L111}~\texttt{Finish.Cross.lowTube}.
\phantomsection\label{lean:112}\textbf{L112}~\texttt{Finish.Cross.highTube}.
\phantomsection\label{lean:133}\textbf{L133}~\texttt{Escape.Flight.bootstrap}.
\phantomsection\label{lean:134}\textbf{L134}~\texttt{Escape.Flight.separation}.

\noindent\textbf{Appendix~\ref{ch:POWERS}.} \phantomsection\label{lean:113}\textbf{L113}~\texttt{Finish.Pass.bound}.
\phantomsection\label{lean:114}\textbf{L114}~\texttt{Finish.View.pass\_hit}.
\phantomsection\label{lean:115}\textbf{L115}~\texttt{Finish.Design.direct}.
\phantomsection\label{lean:116}\textbf{L116}~\texttt{Finish.Design.passing}.
\phantomsection\label{lean:117}\textbf{L117}~\texttt{Finish.Design.fast\_cap}.
\phantomsection\label{lean:118}\textbf{L118}~\texttt{Finish.Late.bound}.
\phantomsection\label{lean:119}\textbf{L119}~\texttt{Finish.Design.outward}.
\phantomsection\label{lean:120}\textbf{L120}~\texttt{Finish.Design.forbidden}.
\phantomsection\label{lean:121}\textbf{L121}~\texttt{Finish.Design.against}.
\phantomsection\label{lean:122}\textbf{L122}~\texttt{Finish.Design.terminal\_ae}.
\phantomsection\label{lean:123}\textbf{L123}~\texttt{Finish.Design.Natural.Safe.noSeries}.
\phantomsection\label{lean:124}\textbf{L124}~\texttt{Entry.Course.exclude}.
\phantomsection\label{lean:125}\textbf{L125}~\texttt{Entry.long\_near}.

\endgroup

\end{document}